\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{graphblue}{HTML}{193D60}
\definecolor{graphteal}{HTML}{00685F}
\definecolor{graphochre}{HTML}{874015}
\tikzset{
 box/.style={draw=graphblue!72,fill=graphblue!4,rounded corners=2pt,
 text=graphblue,align=center,inner sep=4pt,minimum height=10mm,font=\small\sffamily},
 route/.style={box,draw=graphteal!80,fill=graphteal!5,text=graphteal},
 keybox/.style={box,draw=graphblue,fill=graphblue,text=white},
 extra/.style={box,draw=graphochre!75,fill=graphochre!5,text=graphochre},
 flow/.style={-{Stealth[length=1.9mm]},draw=graphblue!85,line width=.65pt}}
\newcommand{\nav}[2]{\hyperref[#1]{#2}}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}\newtheorem*{transmission}{Theorem 1A}\newtheorem*{probe}{Theorem 1B}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\ext}{\operatorname{ext}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\LT}{\mathsf{L}}

\newcommand{\lin}{\operatorname{span}}
\newcommand{\Herm}{\operatorname{Herm}}

\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Quantum State Spaces from a Single Reversible Orbit on Two Copies},pdfsubject={Reversible dynamics, covariance and operational quantum theory},pdfdisplaydoctitle=true}
\newcommand{\CP}{\operatorname{CP}}
\title{\vspace{-1.6em}\bfseries Quantum State Spaces from a Single\\[.15em] Reversible Orbit on Two Copies}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small Correspondence\enspace\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
Can the correlations attainable from one pure product determine the
state space of a system of unknown finite dimension? We give a
sufficient criterion in finite-dimensional causal operational theories with local
equivalence. On two copies, suppose the orbit of that product under
the closure of the reversible group is infinite and contains every
pure product. For each pair of nonconstant local binary tests, some
state in the same orbit must correlate their outcomes. We prove that
all tensor powers have complex quantum state spaces with compatible
tensor products. The closed cones generated by physical events between
these powers are precisely the completely positive cones. These
conclusions extend to all system types if each occurs as a tensor
factor of a power. The key step is to derive a nonlocal infinitesimal
filter without assuming a continuous reversible path to a correlated
state. We exclude a residual finite action by proving incompatible
growth bounds for the orbit of a single linear functional.
An example shows why the closed cones alone cannot guarantee exact
implementation of all quantum instruments.
\end{abstract}

\section{What can two copies reveal?}
Prepare two copies independently in fixed pure states. Choose a
binary test on each copy and allow a reversible transformation
before the tests. Can the probability of two positive outcomes
differ from the product of the two marginal probabilities?
We allow a different transformation for each pair of tests.
The preparation stays fixed throughout.

Even a gate that entangles the copies can leave whole families of
tests uncorrelated. For instance, let each copy contain two quantum
sectors that evolve separately. The first sectors can entangle
across copies, as can the second sectors. Yet a test on the first
sector of one copy and a test on the second sector of the other
remain independent. Conversely, a finite stabilizer
orbit can correlate every pair of nonconstant tests
(Section~\ref{sec:limits}).

Theorem~\ref{general} combines this test with two requirements on
the orbit in the reversible closure. It must be infinite and must
contain every pure product. The experiment concerns two copies,
but the proof uses the possibility of composing systems at arbitrary
lengths. Neither the shape of the local state space nor the existence
of purifications is assumed.

\paragraph{Scope.}
We call $A^m$ a register. The orbit criterion applies to every register.
Theorem~\ref{general} reaches other systems by identifying them
as tensor factors of registers. Sections~\ref{reach6} and~\ref{probe6}
give alternatives. In each case the process conclusion concerns
the closed cone generated by individual outcomes of tests.
\clearpage
\subsection{Operational assumptions}
We use finite-dimensional causal operational theories as in \cite[App.~A]{nakahira}. We assume compact convex normalized bases $\Omega_X$ of closed pointed generating state cones $C_X\subset V_X$, separating states and effects, a trivial system, reversible swaps, sequential and parallel composition, classical randomization, conditioning and coarse-graining. An event is a branch of a finite test. Summing the branches gives a deterministic channel. An effect is an event with trivial output and is part of a binary test after coarse-graining the remaining outcomes. Events are identified by their statistics in all circuits with arbitrary references. A reversible channel has a two-sided channel inverse. Write $u_X$ for the unique deterministic effect, $u_{XY}=u_X\otimes u_Y$, and $P_X=\ext\Omega_X$. Some system admits two perfectly distinguishable states. We call $A$ a \emph{generator} if each system $X$ is a tensor factor of some $A^m$, up to reversible identification. Set $n=\dim_{\R} V_A>1$.

\paragraph{Tensor coordinates.}
Local equivalence $\LT$ means that channels agreeing on all
standalone state--effect pairs agree in every circuit.
Following \cite[App.~B.1]{nakahira} and
\cite[Lemmas~3--4]{qr3}, mix finitely many separating binary tests,
retaining their labels, to obtain a spanning measurement $(f_i)$.
For an interior state $\omega$ in the normalized base write
$I-\omega u_X=\sum_i y_i f_i$ with $y_i\in\ker u_X$.
For small $t>0$, measuring and preparing $\omega+t y_i$ agrees
locally with $tI+(1-t)\omega u_X$. Apply $\LT$ to a joint input
$z$ and cancel to get $z=\omega\otimes z_Y+\sum_i y_i\otimes
(f_i\otimes I)z$. Products thus span, and product effects separate
the abstract tensor product. Hence $V_{XY}=V_X\otimes V_Y$ and
each branch acts with a reference by tensoring with the identity.
If one marginal is pure, every nonzero conditional state on that
side normalizes to it. Spanning then forces a product. This also
proves purity of pure products by taking marginals in any decomposition.

\paragraph{Two closures.}
In finite-dimensional map coordinates let $R_X$ be the closure of
the reversible channels and $\mathcal Q(X,Y)$ the closed cone
generated by events. Base automorphisms form a compact group
(both maps and inverses are bounded on a basis of states), so
$R_X$ is compact and preserves purity. Composition and tensoring
preserve $\mathcal Q$ by continuity. Randomization realizes each
positive combination up to scale. Success probabilities may tend
to zero along approximating sequences.

\subsection{The orbit criterion}
For $z\in\Omega_{A^2}$ with marginals $z_1,z_2$ the covariance of
two scores $f,g\in V_A^*$ is $C_z(f,g)=(f\otimes g)z-f(z_1)g(z_2)$.
Scores are linear combinations of outcome probabilities and are
nonconstant outside $\R u_A$. Write $\CP(\mathcal H_X,\mathcal H_Y)$
for the cone of completely positive maps between the matrix algebras,
restricted to Hermitian inputs.

\begin{theorem}[Reconstruction in arbitrary finite dimension]\label{general}
In the operational setting above assume $\LT$ and let $A$ be a nontrivial generator with $n=\dim_{\R}V_A$. Suppose that for some $p,q\in P_A$ the orbit $\mathcal O=R_{A^2}(p\otimes q)$ is infinite, contains every pure product, and satisfies
\[
 \forall f,g\in V_A^*\setminus\R u_A\quad \exists z\in\mathcal O\quad C_z(f,g)\ne0 .
\]
Then $n=d^2$ for an integer $d\ge2$. Each system $X$ has a real linear isomorphism onto the Hermitian matrices on a complex Hilbert space $\mathcal H_X$, taking $C_X$ onto the positive semidefinite cone and $u_X$ to trace. These isomorphisms can be chosen simultaneously so that products are ordinary tensor products up to a unitary choice of output basis. For every pair of systems,
\[
 \mathcal Q(X,Y)=\CP(\mathcal H_X,\mathcal H_Y).
\]
Every normalized state on $X$ has a pure extension on $XX$.
\end{theorem}

\paragraph{Testing the quantifiers.}
In complex quantum theory choose two eigenvectors with distinct
eigenvalues for each nonconstant score. An equal superposition
of the two paired products has covariance equal to one quarter
of the product of the signed eigenvalue gaps. The state may
depend on both scores.

Let $W=V_A^*/\R u_A$. Covariance descends to a bilinear form on $W$. Choose $s$ states $w_i$ in the orbit whose forms are a basis of the span of all $C_z$. Then $s\le(n-1)^2$ and the test is equivalent to
\begin{equation}\label{eq:certificate}
 \operatorname{span}\{C_{w_i}(f,\cdot):1\le i\le s\}=W^*
 \qquad (0\ne f\in W).
\end{equation}
Indeed a deficient span has a nonzero annihilator $g$, giving zero covariance on the entire orbit. Conversely any violating pair annihilates the selected forms. This bounds the size of a witnessing family when the test holds. Infinitude and coverage of all pure products remain separate hypotheses.

For example, when $\dim W=2$ the forms with matrices $I$ and $\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ pass this span test, although they span only two of the four matrix directions. The invertible matrix $I$ alone fails on an orthogonal pair. This illustrates the linear algebra without assuming that a particular orbit realizes these matrices.

Binary outcomes suffice as scores. If $f=\sum_i a_i f_i$ in a spanning measurement, use classical post-processing with acceptance probabilities $1/2+\epsilon a_i$ for sufficiently small $\epsilon>0$. Its effect is $u_A/2+\epsilon f$. Shifts by the unit and nonzero rescalings preserve the vanishing of covariance.

\paragraph{The qubit case.}
Only in the following four-dimensional case do we identify the entire reversible closure on two copies.
\begin{theorem}[One infinite orbit suffices in dimension four]\label{thm:infinite37}
Assume $\LT$ and let $A$ be a generator with $\dim_{\R}V_A=4$. The following are equivalent.
\begin{enumerate}
\item The matrix and operation-cone conclusions of Theorem~\ref{general} hold, and $R_{A^2}$ is the full group of unitary conjugations.
\item One infinite orbit of $R_{A^2}$ contains all pure products and at least one nonproduct.
\end{enumerate}

Equivalently the group can be required to be infinite in (2).
\end{theorem}
Indeed an orbit containing all pure products spans, so a finite such orbit would give a faithful action on a finite set. The implication (1) to (2) follows by unitary transitivity.

\paragraph{Which systems are covered?}
The proof first treats the registers $A^m$. To reach a type $X$
by generation we require a complementary type $Y$ and a reversible
identification $XY\simeq A^m$. Qubit registers satisfy this condition.
The family of all finite-dimensional quantum systems does not, since
the prime divisors of the dimension of $A^m$ already divide the
dimension of $A$. Thus arbitrary finite dimension refers to the
unknown dimension of the starting system.

There are two further routes beyond registers. Theorem~\nav{reach6}{1A}
characterizes extension by a transmission condition and extremality
of the identity ray, imposed also on composites. Theorem~\nav{probe6}{1B}
derives both conditions using further orbits on $AX$. It fixes the
probe $A$ and prescribes only the score on $X$. No orbit on a pair of different peripheral types is required.

\subsection{Relation to earlier work}

\paragraph{What is known about one copy?}
Hardy \cite{hardy} and Masanes and M\"uller \cite{masanes}
relate systems of different capacities. An information unit permits
reversible encoding under additional assumptions on the unit and its
dynamics \cite{unit}. Given local qubits or ball state spaces,
reversibility can constrain the composite
\cite{torre,ball,krumm}. Here the local geometry is itself unknown.
Other approaches constrain probabilities through a specified action
on pure states or a rule for composites \cite{galley,alsafi}, or
derive Jordan structure from cone symmetries \cite{jordan,homog}.

\paragraph{Which processes are recovered?}
Purification with reversible comparison \cite{cdp2} and local
equivalence yield a reconstruction including actual processes
\cite[Theorem~1]{nakahira}. Bayesian retrodiction gives a
characterization allowing superselection sectors \cite{ono}
and constraints on state spaces \cite{surace}. For a different
route to superselection see \cite{nakss}. Our criterion requires
no comparison of purifications. It determines the closed cone of
events, leaving open both the attainable probability of a branch
and which branches can be realized together in a single test.

\paragraph{Relation to earlier work by the author.}
Theorem~1 of \cite{qr3} obtains the same matrix geometry, pure
extensions and closed cones from dense purifiable marginals and
transitivity of the reversible closure on every pure set.
On the common domain, that geometry and transitivity on $A^2$
imply the present orbit test. The converse comparison is open
because the closed cones do not specify the reversible closure.
We adapt the local filter analysis of \cite{qr3}. The change in
the finite action is crucial. At higher powers we have only a
spanning orbit of extreme points where the previous proof used
transitive polytopes. Appendices~\ref{sec:cubic25}
and~\ref{sec:contraction-orbit} address this loss by counting
invariants and bounding orbit sizes. Section~\ref{sec:limits}
tests the criterion on the disk models of \cite{qr4}.
\subsection{From correlations to an infinitesimal interaction}\label{sec:road}
A reversible group can have disconnected components. Why must any
interaction be visible near the identity? Proposition~\ref{interact}
answers this question for invertible filters, which need not be
physical channels. If every infinitesimal filter on two copies
were local, slicing would force local connected dynamics on every
power. Averaging would leave a fixed space $F$ with a finite group
acting on each $F^{\otimes j}$. For $\dim F=1$ a spectral
projection contradicts the correlation test.

For $\dim F>1$, finiteness at each length gives no uniform bound
on the group orders. The proof instead follows one linear
functional as unit factors are appended. In the absence of a
suitable product row, Lemma~\ref{grow} forces its orbit to grow
faster than exponentially, while Theorem~\ref{thm:response-orbit}
gives an exponential upper bound. The product row leads to
simultaneous repetition of projected labels in Lemma~\ref{rep}.
Returning to the original orbit then yields a symmetry incompatible
with the spectrum of a local generator.
\paragraph{Reading guide.}
Figure~\ref{fig:main} separates the two routes. For the physical reconstruction, take Lemma~\nav{rep}{4}
(p.~\pageref{rep}) as given and read the lift immediately below it.
Proposition~\nav{interact}{3} supplies the interaction for
Section~\ref{sec:link}. The register argument ends on
p.~\pageref{stage:power}. For other types see p.~\pageref{stage:padding}
or Theorems~\nav{reach6}{1A} and~\nav{probe6}{1B}.
Section~\ref{sec:limits} gives counterexamples.

For the finite action, start in Section~\ref{sec:finite} and use
Figure~\ref{fig:finite} (p.~\pageref{fig:finite}) and the input
table in Appendix~\ref{app:guide}. Compare the bounds on
pp.~\pageref{grow} and~\pageref{thm:response-orbit} before
Appendix~\ref{app:labels}. The matrix factor in
Theorem~\nav{thm:factor25}{20} is auxiliary to this contradiction.

\clearpage
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node[keybox,text width=11.9cm] (a) at (0,0)
 {Local equivalence and a common infinite orbit containing all pure products};
\node[box,text width=6.2cm] (b) at (-3.55,-1.62)
 {\textbf{Arbitrary dimension}\\Every pair of scores can correlate\\Lemma 10 and the fixed-space split};
\node[route,text width=6.2cm] (c) at (3.55,-1.62)
 {\textbf{Four real dimensions}\\One nonproduct suffices\\Lemma 10 and the rotation action};
\node[box,text width=6.2cm] (d) at (-3.55,-3.35)
 {Spectral argument or Lemma 4\\Finite action detailed in Fig.~\ref{fig:finite}};
\node[route,text width=6.2cm] (e) at (3.55,-3.35)
 {Ball or cylinder\\Lemma 5 in the cylinder case};
\node[keybox,text width=10cm] (f) at (0,-4.94)
 {\textbf{Proposition 3}\quad A nonlocal filter generator};
\node[box,text width=11.9cm] (g) at (0,-6.52)
 {\textbf{Section 3}\quad Local structure (6), links (7) and real form (8)\\
 Covariance or dimension removes the multiplicity};
\node[keybox,text width=11.9cm] (h) at (0,-8.15)
 {\textbf{Section 4}\quad Compatible matrix cones and closed CP cones on powers};
\node[box,text width=4.12cm] (i) at (-4.75,-10.02)
 {\textbf{Theorem 1}\\Tensor factors\\of registers};
\node[route,text width=4.12cm] (j) at (0,-10.02)
 {\textbf{Theorem 2}\\Generation and Lemma 9\\Reversible control};
\node[extra,text width=4.12cm] (k) at (4.75,-10.02)
 {\textbf{Theorems 1A and 1B}\\1A characterizes extension\\1B verifies its conditions};
\foreach \x/\y in {b/d,c/e,f/g,g/h,h/j}
 \draw[flow] (\x.south)--(\y.north);
\foreach \x in {b,c} \draw[flow] (a.south -| \x.north)--(\x.north);
\foreach \x in {d,e} \draw[flow] (\x.south)--(f.north -| \x.south);
\foreach \x in {i,k} \draw[flow] (h.south -| \x.north)--(\x.north);
\end{tikzpicture}
\caption{Main proof routes. The middle steps apply separately to the
two inputs. The four-dimensional route bypasses Appendices B--F.
The extensions on the right start from the arbitrary-dimensional
register result. Arrows indicate proof order.}\label{fig:main}
\end{figure}

\section{Detecting an interaction}\label{sec:interact}
A filter here is an invertible element of the closed event cone with inverse in that cone. No deterministic realization is implicit. Write
\[
 G_X=\{T\in\mathrm{GL}(V_X): T,T^{-1}\in\mathcal Q(X,X)\},
 \qquad K_X=\{T\in G_X:u_XT=u_X\}.
\]
These groups are closed in $\mathrm{GL}(V_X)$ by continuity of inversion. Both directions of each filter preserve the state cone. We have $R_X\subseteq K_X$, and $K_X$ is compact. Use $\mathfrak g_X=\operatorname{Lie}G_X$ and $\mathfrak l_X=(\mathfrak g_X)_{\C}$. A nonlocal generator is one outside the local sum in
\begin{equation}\label{slice}
 \mathfrak g_X\otimes I+I\otimes\mathfrak g_Y
 \subseteq\mathfrak g_{XY}\subseteq \mathfrak g_X\otimes\mathfrak g_Y .
\end{equation}
For the right inclusion, prepare $q$ on $Y$ and apply an effect $b$ with $b(q)>0$ after $\exp(tZ/k)$, for $Z\in\mathfrak g_{XY}$. Divide by $b(q)$ and take the $k$th power. The limit is $\exp(tD)$ for $D=(I\otimes b)Z(I\otimes q)/b(q)$. Indeed the rescaled slice is $I+tD/k+O(k^{-2})$ and all its powers lie in $\mathcal Q(X,X)$. Both signs of $t$ are allowed, so $D\in\mathfrak g_X$. For $b(q)=0$ first recover the unscaled slice for $b_\epsilon=(1-\epsilon)b+\epsilon u_Y$ by multiplying by $b_\epsilon(q)$, then let $\epsilon\downarrow0$ in the closed linear space $\mathfrak g_X$. Slicing with spanning preparations and effects on each side gives the two subspace inclusions whose intersection gives the right side. Placement gives the left side.

In this section the phrase \emph{infinite orbit} in Proposition~\ref{interact} includes coverage of all pure products by that orbit. References to the hypotheses
of Theorems~\ref{general} and~\ref{thm:infinite37} specify the
inputs to the two arguments.
\begin{proposition}[A nonlocal filter generator]\label{interact}
Assume $\LT$. For a nontrivial $A$, the infinite orbit and covariance hypotheses of Theorem~\ref{general} imply
\[
 \mathfrak g_{A^2}\supsetneq \mathfrak g_A\otimes I+I\otimes \mathfrak g_A.
\]
The same holds in dimension four under the orbit hypothesis of Theorem~\ref{thm:infinite37}. Neither assertion needs the generator assumption.
\end{proposition}
We prove this proposition in the rest of this section. Suppose there is no nonlocal generator on $A^2$. Then
\begin{equation}\label{local}
 K_{A^2}^0=K_A^0\otimes K_A^0 .
\end{equation}
Indeed $u_A X\otimes u_A+u_A\otimes u_A Y=0$ implies $u_A X=c u_A$, $u_A Y=-c u_A$, and opposite scalar shifts give normalized generators. Equality follows by exponentiation. Since $R_{A^2}$ is infinite, the compact Lie group $H=K_A^0$ is nontrivial.

In fact $K_{A^j}^0=H^{\otimes j}$ for every $j$. Slice a generator down to any two positions by preparations and effects on the rest, as in \eqref{slice}. In a basis of endomorphisms beginning with $I$, every coefficient having two nonscalar indices must vanish by the two-position result and spanning. More explicitly, for each pair of nonscalar indices the coefficient tensor on the remaining positions has zero contraction against every prepared product and every product outcome. Those contractions separate endomorphisms. The surviving one-position terms belong to $\mathfrak g_A$ by slicing, since scalars belong to it. The normalization equation makes the unit rows of these terms scalar multiples of the unit with coefficients summing to zero. Subtract those scalars and exponentiate.
Let $P$ be Haar averaging over $H$, $F=PV_A$ and $\Delta_j=P^{\otimes j}\Omega_{A^j}$. The projection belongs to $\mathcal Q$ and preserves normalization. By normality in \eqref{local}, $P\otimes P$ commutes with $R_{A^2}$. The projected orbit is finite because the identity component acts trivially there. In particular $P(P_A)$ is finite by fixing one pure product factor.

Write $\Gamma_j$ for the image of $R_{A^j}$ on $F^{\otimes j}$. Normality gives commutation with $P^{\otimes j}$ and finiteness of $\Gamma_j$ at each length, since a compact matrix group has finitely many components. The groups admit permutations and placement. Each projected preparation, effect and transformation is used with $P$ on the relevant inputs and outputs, so all circuit contractions are valid in $\mathcal Q$ even with spectators. In particular products of tests span and conditioning is positive. This construction never subtracts two arbitrary elements of $\mathcal Q$.

Choose the invariant product metric of Appendix~\ref{metric}, with the vector $m_0$ dual to $u_A$ normalized to length one. It is fixed by $K_A$ and belongs to $F$. Its square is fixed by $R_{A^2}$. The average of the spanning orbit is $m_0\otimes m_0$, since averaging all orbit elements gives the same vector and hence the averaging operator has rank one. The average is interior by spanning (a supporting functional would vanish on the entire orbit). Thus $m_0$ lies in the local interior. On the projected spaces the unit is $u=m_0^{\mathsf T}$.
\subsection{A unique fixed direction}
Under the covariance hypothesis suppose $F=\R m$, $u_A(m)=1$. On $\operatorname{Lie} H$ use the invariant inner product $-\Tr(XY)$, positive definite in orthogonal coordinates. For an orthonormal basis $X_i$ put $D=-\sum_i X_i^2$. This positive semidefinite operator has kernel $F$. Its smallest positive eigenvalue has eigenspace $E$. The analogous trace metric on the square restricts to $n$ times this metric on each of the two orthogonal copies. Hence the corresponding operator is $(D\otimes I+I\otimes D)/n$, invariant under $R_{A^2}$ by conjugation. Its first positive eigenspace is
\[
 (E\otimes m)\oplus(m\otimes E).
\]
The spectral projection of the base there is the Cartesian product of the two marginal images under the spectral projection $B$ onto $E$, since $P=mu_A$ and arbitrary marginals occur on products. Choose pure lifts of extreme points of these images, possible by decomposing any lift into pure states. Their product has extreme projected image. Equivariance gives extremality throughout the orbit. In particular conditioning on any second test cannot change $Bz_1$ on a positive branch. Thus $C_z(fB,g)=0$ for every $g$ and every orbit point, contradicting the covariance test for $fB\ne0$.

\subsection{The finite action in arbitrary dimension}\label{sec:finite}
Assume the covariance test and $\dim F>1$. The local image $\Delta_1$ is a polytope, being the convex hull of the finite set $P(P_A)$. Write $\mathcal B_0=(P\otimes P)\mathcal O$. It spans and contains the products of all projected pure points. In particular it includes products of any two vertices of $\Delta_1$. These products are extreme in $\Delta_2$. Indeed if an image marginal is extreme, conditioning a lift on complementary outcomes fixes this marginal on every positive branch. Spanning of the tests implies factorization after projection. A decomposition of a product of vertices thus has both marginals fixed and all terms identical. Equivariance gives extremality throughout $\mathcal B_0$. The covariance test passes to this orbit by extending both scores along $P$. In fact a nonconstant score on $F$ remains nonconstant on extension because $P$ restricts to the identity on $F$. The projected marginals are the projections of the original marginals, so the covariance is unchanged.

\begin{lemma}[Repeated labels]\label{rep}
There is a finite list of orthonormal complex rows $b_x$ on $F$ including $b_0=u$ and at least one nonunit row. The pullback of any product of list members by any $\Gamma_j$ is a product from the list times a phase. For arbitrarily large $M$ there exist $N\ge M$ and a single gate in $\Gamma_N$ whose pullback sends every $b_x$ padded from position one to $b_x^{\otimes M}$ padded by units, up to a phase depending on $x$. The number $N-M$ can be taken arbitrarily large.
\end{lemma}
A gate in $\Gamma_j$ means the induced linear action of an element of $R_{A^j}$. It may be a limit of physical gates. The proof occupies Appendices~\ref{app:product}--\ref{app:labels}. Here we show why the simultaneous assertion, including the freedom in phases, is enough.

\begin{proof}[Exclusion of the finite action]
\emph{Which rows are fixed?}
Choose $M>n$ and $N-M>n$ in Lemma~\ref{rep}. Put $C=A^{N-1}$
and use $B$ for a separate, untouched copy of $A$. Write
$\beta_x=b_x P$ on $V_A$, so $\beta_0=u_A$, and
$\widehat\beta_x=\beta_x\otimes u_C$. Lift the finite gate to
$g\in R_{A^N}$. Since $P^{\otimes N}$ commutes with the lift
and $u_AP=u_A$, the row equality on the projected space gives
an equality on \emph{all} original inputs:
\[
 \widehat\beta_x g
 =\omega_x\beta_x^{\otimes M}\otimes u_A^{\otimes(N-M)},
 \qquad |\omega_x|=1.
\]
Here one precomposes the projected equality with $P^{\otimes N}$.
For any permutation $\sigma$ within the two blocks, the right
side is unchanged. Thus $h=g\sigma g^{-1}$ satisfies
$\widehat\beta_xh=\widehat\beta_x$ exactly for every $x$.
The phase need not be common to the labels. The same two blocks
must work for them all.

\emph{An extreme image on two copies.}
Consider the real-linear coordinate maps
\[
 t(p)=(\beta_x(p))_x,\qquad Z(z)=((\beta_x\otimes\beta_y)z)_{x,y}.
\]
Use ordinary real convexity in these complex coordinates.
The zero label records the unit. Thus $Z$ also records the
unnormalized mass and both marginal tuples.
We claim $Z(z)$ is extreme in $Z(\Omega_{AB})$ for every
$z\in\mathcal O$. First choose extreme points of $t(\Omega_A)$
and pure lifts of them, using pure decompositions of any lifts.
For any state $w$ whose first tuple is extreme, conditioning
on a binary outcome $c$ on the second system gives
\[
 (\beta_x\otimes c)w=\beta_x(w_1)c(w_2).
\]
This follows by decomposing the marginal tuple with the two outcomes;
a zero-mass branch vanishes. By spanning, the formula also holds
for $c=\beta_y$, using real and imaginary parts. Hence $Z(w)$
is determined by its two marginal tuples in this case. In any
convex decomposition of the tuple of the chosen product, the
entries with index zero fix both marginal tuples by extremality.
All terms therefore coincide. Finally all of $R_{AB}$ acts on
the pair image by invertible permutations and phases by the
same projection identity and Lemma~\ref{rep}. The chosen product
belongs to $\mathcal O$, proving the claim. No mixed products
with conjugate rows or separation of the original states by $t$
are needed.

\emph{From conditional branches to the full marginal.}
For a normalized preparation $s$ of $C$ and a binary outcome
$c$ on $C$ define real maps
\[
 T_{s,c}(p)=(I_A\otimes c)h(p\otimes s),\qquad
 b_c=u_AT_{s,c},\qquad T_s=T_{s,c}+T_{s,u_C-c}.
\]
The identity on the padded rows gives $\beta_x T_s=\beta_x$.
For $z\in\mathcal O$ set $w_c=(T_{s,c}\otimes I_B)z$.
Write $c'=u_C-c$ for the other outcome. Both $w_c,w_{c'}$
are positive, also for a limiting gate by closedness before
normalization. Their masses are $\lambda=b_c(z_1)$ and $1-\lambda$.
The equality on the padded rows gives $Z(w_c+w_{c'})=Z(z)$.
For $0<\lambda<1$ this is a convex decomposition with points
$Z(w_c/\lambda)$ and $Z(w_{c'}/(1-\lambda))$. Extremality of
the image forces both points to coincide with $Z(z)$. At either
endpoint the zero-mass branch vanishes. Reading the entry with
first index zero therefore gives, in all cases,
\[
 Z(w_c)=\lambda Z(z),\qquad
 (b_c\otimes\beta_y)z=b_c(z_1)\beta_y(z_2).
\]
This argument needs exact fixation only for $h$. The phases
in the formula for $g$ have already cancelled against its inverse.

Fix one $y\ne0$. The row $\beta_y$ restricts to $b_y$ on $F$
and vanishes at $m_0$ by orthogonality to $u$. Choose a nonconstant
real or imaginary part once. For fixed $s,c$ its covariance with
$b_c$ vanishes on the entire orbit. The hypothesis of
Theorem~\ref{general} therefore forces $b_c\in\R u_A$.
This uses the covariance test on the original two copies, not
a test on the $N$-slot orbit.

Put $\pi=u_A\otimes I_C$. For $v\in\ker u_A$ we have
$c\,\pi h(v\otimes s)=0$ for every $s,c$. Preparations and
outcomes span independently on the \emph{whole} system $C$.
Thus $\pi h$ kills $\ker\pi=(\ker u_A)\otimes V_C$.
Choose any normalized $p_0$ on $A$ and put $Dq=\pi h(p_0\otimes q)$.
Subtracting $p_0\otimes\pi w$ from any input $w$ gives
\[
 \pi h=D\pi,\qquad \pi h^{-1}=D^{-1}\pi .
\]
Indeed $\pi h$ is onto, so $D$ is onto and hence invertible.
No inverse relation between reduced channels has been assumed.

\emph{The marginal stabilizer.}
The local connected-action hypothesis used in this contradiction
is essential here. With $K_1=K_A^0\otimes I_C$ it gives
\[
 \{k\in K_{A^N}^0:\pi k=\pi\}=K_1 .
\]
In fact write $k=k_1\otimes k_C$ as a product of normalized
local actions. Then $\pi k=k_C\pi$ and surjectivity forces
$k_C=I_C$. Since $h\in R_{A^N}\subseteq K_{A^N}$, conjugation
preserves the identity component. For any $k\in K_1$,
\[
 \pi hkh^{-1}=D\pi k h^{-1}=D\pi h^{-1}=\pi .
\]
Applying the same calculation to $h^{-1}$ gives equality
$hK_1h^{-1}=K_1$. Substitution of $h=g\sigma g^{-1}$ now
shows that both block permutation groups normalize $g^{-1}K_1g$.

Its nonzero Lie algebra consists of sums of local real skew
generators. The local terms are unique, for instance by partial
traces since each has trace zero. The positions where at least
one member has a nonzero term form a nonempty union of blocks,
so there are more than $n$ such positions. Avoiding the finitely
many proper kernels of the corresponding component maps gives
one member nonzero on all these positions. A nonzero real skew
generator has at least two distinct imaginary eigenvalues. On
separate tensor positions these spectra add. Two finite ordered
subsets of $\R$ of sizes $a,b$ have a sumset of size at least
$a+b-1$, by increasing first one summand and then the other.
Dividing the imaginary spectra by $i$ therefore gives more than
$n$ distinct eigenvalues for this member. Yet it is conjugate
to a generator on just one position and hence has at most $n$.
This contradiction rules out the assumed local connected action.
\end{proof}

This completes the interaction step for Theorem~\ref{general}. The next argument treats the weaker hypothesis of Theorem~\ref{thm:infinite37} independently.
\subsection{Two fixed directions and the exchange}
We use a tensor product inner product invariant under $K_{A^j}$ on all powers, proved in Appendix~\ref{metric}. Normalize it so that the vector $m$ representing $u_A$ has norm one. It belongs to $F$. The norms of $p\otimes q$ and $Pp\otimes Pq$ are separately constant on pure products, by invariance and equivariance. Consequently $\|p\|$ and $\|Pp\|$ are constant on $P_A$. If $\dim F=2$, the projected pure points are exactly the two endpoints of an interval, by intersection of a line with a sphere and spanning.

\begin{lemma}[The projected interval]\label{lem:binary37}
Assume \eqref{local} and $\dim F=2$. Every point in the projected orbit of the pure products has both marginals at endpoints of the segment $\Delta_1$.
\end{lemma}
\begin{proof}
The projection $P\otimes P$ commutes with $R_{A^2}$ by normality of $K_{A^2}^0$. Denote the induced group on $F\otimes F$ by $G_2$. It preserves $\Delta_2$ and is orthogonal for the product metric of Appendix~\ref{metric}. Write $u=u_A|_F$. Scale the local metric so the metric dual $m$ of $u$ has norm one. The endpoints of $\Delta_1$ have equal norm, hence are $m\pm a e$ for $a>0$ and a unit vector $e\perp m$. Every $g\in G_2$ fixes $m\otimes m$ by invariance of the unit. Use the orthonormal basis
\[
        e_1=e\otimes m,\qquad e_2=m\otimes e,\qquad e_3=e\otimes e
\]
on its orthogonal complement. In these three coordinates the four product points are $(as,at,a^2st)$ with $s,t\in\{1,-1\}$. They are extreme in $\Delta_2$ by conditioning at extreme marginals. Moreover, if a translate has one marginal at an endpoint, it factors by the same conditioning argument. The other marginal is then an endpoint by extremality.

\emph{The marginal bound.}
For either of the first two rows $w$ of the three-dimensional action of any $g\in G_2$, marginalization on the four product inputs gives
\begin{equation}\label{eq:swaprow37}
       |w_1|+|w_2|+a|w_3|
       =\max_{s,t=\pm1}|s w_1+t w_2+a st w_3|\le1 .
\end{equation}
Indeed the four sign triples and their negatives exhaust all eight choices.

\emph{The reflection normals.}
Let $I-2nn^{\mathsf T}$ occur in the three-dimensional action, with $n=(p,q,r)$ a real unit vector. If $pq\ne0$, exchange the slots if necessary so that $|p|\le|q|$. Thus $2p^2\le1$ and the first row gives
\[
                   1-2p^2+2|pq|+2a|pr|\le1 .
\]
Consequently $|p|=|q|$ and $r=0$. If exactly one of $p,q$ is nonzero and $r\ne0$, take $n=(p,0,r)$ by exchange. The normal $(0,p,r)$ also occurs. Reflecting this latter normal through the plane perpendicular to $n$ gives another normal by conjugation, namely
\[
                         (-2r^2p,\ p,\ r(1-2r^2)).
\]
Its first two entries are nonzero, so $r^2=p^2=1/2$. Thus every reflection normal is a signed coordinate vector or of the form $(\pm e_i\pm e_j)/\sqrt2$ with $i\ne j$.

\emph{Conjugating the exchange.}
The exchange itself is a reflection with normal $(e_1-e_2)/\sqrt2$. For any $g$ its image $n=g(e_1-e_2)/\sqrt2$ is therefore on the list. If $n_i\ne0$ for $i=1$ or $2$, the corresponding row $w$ has $|w_1-w_2|\ge1$. By \eqref{eq:swaprow37} we have $w_3=0$ and $|w_1|+|w_2|=1$. The row has norm one, so it is a signed first or second coordinate row. This gives an endpoint on every product input.

The remaining possibility $n=\pm e_3$ would make the first two rows an orthonormal basis of the plane spanned by $(e_1+e_2)/\sqrt2$ and $e_3$. At least one row has coefficient of absolute value at least $1/\sqrt2$ along the first of these directions. Then $|w_1|+|w_2|\ge1$, and \eqref{eq:swaprow37} forces $w_3=0$. Unit norm would give $|w_1|+|w_2|=\sqrt2$, a contradiction. This proves the lemma.
\end{proof}

For clarity, conditioning in the projected space only requires original tests. If $Pz_1$ is extreme, every conditional first state projects to $Pz_1$. Spanning then gives $(P\otimes I)z=Pz_1\otimes z_2$. Hence any nonconstant score through $P$ has vanishing covariance with every second score on the orbit. This also excludes the two-dimensional fixed space in Theorem~\ref{general}.

\subsection{Four real dimensions without a covariance hypothesis}
Assume the orbit condition (2) of Theorem~\ref{thm:infinite37}. Under \eqref{local} the group $H$ acts faithfully by rotations on the three-dimensional space $\ker u_A$, fixing $m$. A nonzero Lie subalgebra of $\mathfrak{so}(3)$ has dimension one or three by the cross product.
 In the full case the normalized base is a ball and all products of pure points form a single $K_{A^2}^0$-orbit. To see that even disconnected square actions preserve this set, use the three nontrivial summands of the real representation, of dimensions $3,3,9$, from the local traceless spaces and their tensor product. The first two consist of the respective traceless spaces tensored with the fixed central state. They are the only irreducible summands of dimension three, and are inequivalent. A normalizer of $K_{A^2}^0$ therefore permutes them and fixes the unique normalized invariant vector. It preserves the joint correlation subspace of dimension nine as well. Consequently it induces a linear isomorphism between the corresponding marginal translation spaces, carrying the whole marginal ball onto the ball by surjectivity and the inverse action. Pure marginal points stay pure. By conditioning the image of a pure product is a product, a contradiction.

In the circle case $\dim F=2$. The two endpoint heights have the same transverse radius by the norm identities above. The radius is positive by spanning. The circle action fills each boundary circle, so the base is their convex hull, a circular cylinder.
Write $V_A=F\oplus W$ with $W$ the real rotation plane. The square group normalizes the connected two-torus $K_A^0\otimes K_A^0$. Hence it preserves or exchanges the two subspaces
\[
                   W\otimes F,\qquad F\otimes W .
\]
Indeed after complexification the nonzero torus weights of multiplicity two are precisely $\pm(1,0),\pm(0,1)$, whereas the four weights $(\pm1,\pm1)$ have multiplicity one. Conjugation permutes weights preserving multiplicities and opposite pairs.

Take a pure product and its translate $z$ in the orbit. By Lemma~\ref{lem:binary37} both projected marginal heights of $z$ are endpoints, say $f_1,f_2\in F$. Write the marginals as $f_i+w_i$ for $w_i\in W$. Conditioning on any original binary test on the opposite slot leaves the projected marginal at the same endpoint whenever the outcome has positive probability. Therefore by spanning
\[
        (I\otimes P)z=(f_1+w_1)\otimes f_2,\qquad
        (P\otimes I)z=f_1\otimes(f_2+w_2).
\]
The two components above the fixed space have norms $\|w_1\|\|f_2\|$ and $\|f_1\|\|w_2\|$. The square action is orthogonal for the product metric. On pure products the two norms agree and equal the cylinder radius times the common endpoint norm. Hence both marginals of $z$ are on their boundary circles and are pure. This forces $z$ to be a product, contradicting the nonproduct in the orbit.

Thus a nonlocal generator exists under either theorem.

\section{From interaction to matrix factors}\label{sec:link}
In this section assume $\LT$ and the orbit hypotheses of either theorem. The argument for powers does not require generation.
We adapt \cite[Lemmas~8--11]{qr3}. The orbit containing all pure products
will supply the compactness and spanning arguments here. In
Section~\ref{sec:multi} we must control all isomorphic matrix
ideals at once, because a gate can permute them. We use $B$ for a second copy of $A$. Write $V_X^{\C}=V_X\otimes_{\R}\C$. Bars denote conjugation for this real form. Sums and tensor products of Lie algebras are taken inside endomorphism spaces.

\begin{lemma}[Structure of the local filter algebra]\label{lem:red17}
The complexification $\mathfrak l_A=\mathfrak g_A\otimes_{\R}\C$ is the direct sum of its center $\mathfrak z_A$ and complex simple ideals. In the real center each element is a scalar plus an element of $\operatorname{Lie}(K_A)$. Every unital complex associative subalgebra contained in $\mathfrak z_A$ consists of scalars.
\end{lemma}
\begin{proof}
Write $V=V_A\otimes_{\R}\C$, $\mathfrak l=\mathfrak l_A$ and
$\mathfrak b=\mathfrak l_{A^2}$. Recall the slice inclusions
\[
  \mathfrak l\otimes I+I\otimes\mathfrak l
     \ \subseteq\ \mathfrak b\ \subseteq\ \mathfrak l\otimes\mathfrak l .
\]
The orbit spans by local tomography. The local pure set is compact even though we impose no closedness axiom on extreme points.
Indeed, fix a local pure $q$. If pure $p_i$ converge to $p$, then
$p\otimes q$ lies in the compact orbit, which consists of pure states.
A proper decomposition of $p$ would contradict this purity.

\emph{A completely reducible subspace.}
Let $L$ be the unital complex associative algebra generated by
$\mathfrak l$, and let $M$ be the sum of all simple $L$-submodules
of $V$. The associative algebra generated by $\mathfrak b$ is
$L\otimes L$ by the two inclusions. Its sum of simple submodules
is exactly $M\otimes M$. Indeed a product of two simple modules
is simple for the tensor algebra by the full matrix action on
each simple module. Conversely, in a simple joint module the sum
of its simple first-slot submodules is nonzero and preserved by
the commuting second algebra. It is therefore the whole module.
The joint module thus lies in $M\otimes V$ by slicing on the
second slot, and likewise in $V\otimes M$. Consequently $M\otimes M$
is invariant under $R_{A^2}$, which normalizes the joint algebra. In detail, conjugation by a member of $R_{A^2}$ preserves
the filter group and hence its Lie algebra and associative envelope.
The image of a simple submodule under such a normalizer is again
simple, even when it has a different isomorphism type. No individual
local subspace is assumed to be preserved on the square.

\emph{Elimination of the nilpotent ideal.}
Let $\mathfrak r$ be the solvable radical of $\mathfrak l_A$. By Lie's theorem it is simultaneously upper triangular in a complex basis. Its diagonal linear functionals form a finite multiset invariant under conjugation by $\exp(tY)$ for $Y\in\mathfrak l_A$. Indeed conjugation preserves the characteristic polynomial on $\mathfrak r$, whose linear factors in the spectral parameter and the coordinates on $\mathfrak r$ determine this multiset. By continuity each functional is fixed. Differentiation makes $[\mathfrak l_A,\mathfrak r]$ strictly upper triangular. This ideal is stable under the real conjugation, so is the complexification of a real ideal $\mathfrak n$ annihilated by sufficiently long products of its elements.

For $j\ge1$ let $F_j$ be the joint kernel of all length-$j$ products from $\mathfrak n$. Strict triangularity in a common complex basis gives $F_{\dim V_A}=V_A$ over the reals. Only the real ideal will be exponentiated on states. In contrast, $\exp(tY)$ for complex $Y$ above was used solely
for a polynomial identity. A real generator gives a cone automorphism
for both signs of time, so its normalized action preserves extreme rays. These spaces are $R_A$-invariant since conjugation preserves the radical and the bracket ideal. Choose the least $j$ for which $F_j$ contains a pure state $p$. If $j>1$, some $N\in\mathfrak n$ has $Np\ne0$. Let $N^kp$ be its last nonzero power on $p$. The normalized states proportional to $\exp(tN)p$ are pure. As $t\to+\infty$ their limit is proportional to $N^kp$, since $t^{-k}\exp(tN)p\to N^kp/k!$ is positive and nonzero. The unit has strictly positive value at this nonzero limit, so normalization is continuous there. Every product of length $j-1$ kills $N^kp$ since its concatenation with $N^k$ has at least $j$ factors and the rightmost $j$ kill $p$. Compactness of the local pure set thus puts a pure state in $F_{j-1}$, a contradiction.
Write $W$ for the complexification of $F_1$ and use $\mathfrak n$ also for the complexified ideal.
The kernel is invariant since $\mathfrak n$ is an ideal, and the action there factors through
$\mathfrak l/\mathfrak n$, a sum of a semisimple algebra and its
center. Indeed a Levi decomposition has semisimple part commuting with the image of the radical in this quotient. The images of a real basis of the real radical span this
center over $\C$.

Starting at the pure point in $W$, process these real generators
$Z$ successively. Replace the current point $p$ by a subsequential
limit of the normalized $\exp(tZ)p$ as $t\to+\infty$. The limit
lies in the sum of the ordinary eigenspaces of $Z$ on $W$.
Indeed divide first by $e^{at}t^h$, using the largest active real
part $a$ and then the largest active Jordan degree $h$ at that real
part. Along a subsequence all oscillatory factors converge.
The leading terms lie in distinct eigenspaces after grouping by
eigenvalue and their sum is nonzero. This positive limit can be
normalized and is pure. The previous eigenspace sums are preserved
since the generators commute on $W$. Their final intersection is
invariant under $\mathfrak l$ and completely reducible by simultaneous
diagonalization of the center and complete reducibility on each
joint eigenspace for the semisimple part. Thus it lies in $M$. More explicitly, on the final intersection each central
generator is diagonalizable since it acts on a sum of its ordinary
eigenspaces. These restrictions commute. On each joint eigenspace
the center acts by scalars and the semisimple quotient acts completely
reducibly. The resulting simple Lie modules are simple for $L$,
since a subspace is invariant under the Lie action exactly when it
is invariant under its unital associative envelope.

For a pure $p\in M$, the invariant space $M\otimes M$ contains
$p\otimes p$ and hence the spanning orbit. This proves $M=V$.
In particular $\mathfrak n=0$, since its common kernel on every
simple module is nonzero by strict triangularity and invariant
by the ideal property. The radical is central and acts by scalars
on the simple summands. For the common-kernel step one may fix any simple summand,
take a nonzero vector and a longest product of elements of
$\mathfrak n$ acting nontrivially on it, allowing the empty product.
Its image is killed by $\mathfrak n$. The ideal property makes
this joint kernel a submodule, so it is the whole summand.

\emph{Real rates at local pure points.}
The algebra $L$ acts faithfully and completely reducibly, so is
a direct sum of full matrix algebras. Use its primitive central
idempotents to define the support of a vector as the set of its
nonzero block components. The joint primitive central idempotents
are the pairwise products of the local ones. Their permutation
under $R_{A^2}$ makes the support size constant on $\mathcal O$.
As sizes multiply on products, all local pure points have the same
support size. A real central $Z\in\mathfrak l$ is scalar on each
block. If two real parts differed in the support of a pure $p$,
normalizing $\exp(tZ)p$ and passing to a subsequential limit as
above would give a pure point with strictly smaller support. This counts the primitive central blocks of $L$, not the
individual copies of an irreducible representation. A block may
have multiplicity, but the central generator is scalar on all its
copies, so the dominant surviving blocks cannot cancel.

Group the blocks according to their joint real rates on the real
center, denoted by $a_i$. Each group is conjugation stable and
defines a real summand $W_i$ of $V_A$. Every local pure point
belongs to one such summand, and those in $W_i$ span it.
On $W_i$ the group of restrictions
$e^{-a_i(Z)}\exp Z$ for real central $Z$ has compact closure
by simultaneous diagonalization. Average the restriction of $u_A$
over this group to obtain a row $v_i$ with $v_i Z=a_i(Z)v_i$
on $W_i$.

\emph{How square conjugation acts on rates.}
On $W_i\otimes W_j$ the row $v_i\otimes v_j$ is strictly positive
on every nonzero vector of the square state cone in that space.
Indeed the product group just averaged acts by restrictions of
positive invertible filters up to positive scalings. The cone
intersection is closed and the compact group closure still acts
invertibly on it, so the masses of the orbit of each such vector
have a positive minimum. No tensor product of unrestricted dual
cones is used.

The center of $\mathfrak b$ lies in
$\mathfrak z(\mathfrak l)\otimes\mathfrak z(\mathfrak l)$ by
commuting with both local algebras in the slice inclusions.
Thus every real central $X$ on the square preserves $W_i\otimes W_j$
and acts on $v_i\otimes v_j$ there by a real scalar $c_{ij}(X)$.
The operators $e^{-tc_{ij}(X)}\exp(tX)$ are bounded on this space
for all real $t$. They preserve the compact base cut out by the
strictly positive row in the cone intersection, and that base
spans by products. Hence all eigenvalues of $X$ on that space have
real part $c_{ij}(X)$.

For $g\in R_{A^2}$ and any real central $Z$ on $A$, both
$g^{-1}(Z\otimes I)g$ and $g^{-1}(I\otimes Z)g$ are central by
slicing and normality. Indeed $Z\otimes I$ and $I\otimes Z$ belong to the
square algebra by placement and commute with its entire upper
slice space. Normalization of the square Lie algebra preserves
its center, though it need not preserve the two local centers
individually. The preceding calculation shows that
$g(W_i\otimes W_j)$ is contained in a single joint real-rate
space $W_{i'}\otimes W_{j'}$. Indeed one may intersect the
spectral subspaces with the prescribed real parts for a basis
of the two local centers. Applying the same argument to the
inverse gives equality. Thus the square group permutes these
spaces. The permutation is transitive since every space contains
a pure product and all pure products lie in one orbit.

If the covariance hypothesis holds, there can be only one summand. Otherwise, with $J$ the projection onto one summand, $u_A J$ is nonconstant. Each orbit point lies in a single $W_i\otimes W_j$, so the score $u_A J$ has zero covariance there with every opposite score. For the four-dimensional theorem we instead argue as follows.

The products $(\dim W_i)(\dim W_j)$ are therefore equal, so
all local summands have the same dimension. If there were at
least two, each would have dimension at most two since
$\dim_{\R} V_A=4$. The local cone is the direct sum of its
intersections with these summands, by decomposition into pure
points. Each summand is simplicial in dimension at most two.
Thus the whole cone would be simplicial. Every local filter
generator is then diagonal in a basis of extreme rays, since
a continuous group cannot permute a finite set of rays
nontrivially. Slicing makes every square generator diagonal
in the corresponding product basis. Such a generator preserving
the unit infinitesimally vanishes since the unit is positive on
each product ray. This would make $R_{A^2}$ a compact matrix
group of dimension zero, contrary to infinitude.

\emph{Recovering the given unit.}
There is now just one rate summand. The trace-zero real square
center exponentiates to a group with compact closure by the same
boundedness argument, since the rate is the real trace divided
by the dimension. This group is normalized by $R_{A^2}$.
The average of $u_A\otimes u_A$ over its closure is nonzero by
strict positivity and is $R_{A^2}$-invariant. Every such invariant
row is proportional to $u_A\otimes u_A$ by the spanning orbit.
Thus the given unit itself is fixed by the averaged group.
Applying this to $(Z-aI)\otimes I$ for the single local rate $a$
gives $u_A Z=a u_A$.

\emph{Central associative subalgebras.}
The real central generators after subtraction of their rates are commuting skew-adjoint operators for a $K_A$-invariant metric. Their complex span together with the scalars is simultaneously diagonalizable. Each complex central element acts on the unit row by a scalar, by complex linearity of the real rate identity. A nonscalar unital associative subalgebra would contain a nontrivial idempotent $P$ by polynomial interpolation. Write $\bar P$ for real conjugation. The commuting idempotents give $P+\bar P$ real central with real spectrum, hence scalar. But $u_AP=\alpha u_A$ with $\alpha=0$ or $1$, so $P+\bar P=2\alpha I$. Simultaneous diagonalization forces $P=\alpha I$.
\end{proof}
\begin{lemma}[Which simple ideals can interact]\label{lem:match17}
On $AB$ the algebra $\mathfrak l_{AB}$ is the sum of the local terms $\mathfrak l_A\otimes I$ and $I\otimes\mathfrak l_B$ and some full spaces
\begin{equation}\label{eq:links17}
 \mathfrak s\otimes\mathfrak t,\qquad
 \mathfrak s\subset\mathfrak l_A,\quad \mathfrak t\subset\mathfrak l_B
 \quad\text{complex simple ideals}.
\end{equation}
In this list each ideal occurs at most once on its side. For each participating ideal $\mathfrak s$, the space $\C I+\mathfrak s$ is a unital associative matrix algebra isomorphic to $M_d(\C)$ for some $d\ge2$.
\end{lemma}
\begin{proof}
We use the algebraic argument of \cite[Lemma~9]{qr3}.
Its inputs here are the slice inclusion \eqref{slice}, placement,
Lemma~\ref{lem:red17} on each side and compactness of $K_{AB}$.
The argument works for unequal local dimensions, as needed
in Section~\ref{probe6}. It uses no transitivity on $AB$.

Under the two local semisimple adjoint actions each simple pair
in \eqref{eq:links17} occurs once, distinguished by its annihilator
even for isomorphic ideals. Complete reducibility therefore gives
the full pair or zero. In $\mathfrak z_A\otimes\mathfrak t$
the intersection with the joint algebra has the form $U\otimes\mathfrak t$ with
$I\in U$, by Schur's lemma. For $P,Q\in U$ and $Y,Z\in\mathfrak t$ the bracket of
$P\otimes Y,Q\otimes Z$ equals $PQ\otimes[Y,Z]$.
Slicing at a nonzero bracket gives $PQ\in\mathfrak l_A$. It commutes with $\mathfrak l_A$, so the bracket belongs to $U\otimes\mathfrak t$ and $PQ\in U$. Lemma~\ref{lem:red17}
gives $U=\C I$, and likewise on the other side.
The center--center component is stable under conjugation. For a real member subtract local terms. By Lemma~\ref{lem:red17} the remainder is a sum of
tensors of normalization-preserving central generators. It is
self-adjoint for a product of locally invariant metrics (each
factor is skew-adjoint), yet exponentiates into $K_{AB}$, so vanishes.

For a pair occurring in the joint algebra, bracket
$X\otimes Y$ and $X\otimes Z$ with $X\in\mathfrak s$ and
$[Y,Z]\ne0$ in $\mathfrak t$. This yields $X^2\otimes[Y,Z]$.
Thus $X^2\in\mathfrak l_A$ commutes with the other ideals.
Subtract its $\mathfrak s$-component in this tensor. The preceding
scalar multiplicity calculation puts $X^2$ in $\C I+\mathfrak s$.
Polarization and commutators give closure under multiplication.
On any nontrivial irreducible summand restriction is faithful
by tracelessness and simplicity, and surjective by Burnside's theorem.

If distinct $\mathfrak s,\mathfrak s'$ shared a partner, the
bracket of $X\otimes Y$ and $X'\otimes Z$ would give
$XX'\in\mathfrak l_A$ by slicing, for $X\in\mathfrak s$ and
$X'\in\mathfrak s'$. Choose $S,S'$ in the respective ideals.
Then $[S',[S,XX']]=[S,X][S',X']$ is nonzero for nonzero
commutators, since multiplication is a unital representation of the tensor product
of the commuting matrix algebras, faithful by simplicity.
Such double brackets vanish on $\mathfrak l_A$. Interchange
the sides for the other uniqueness assertion.

\end{proof}

Call a pair of ideals in \eqref{eq:links17} a \emph{link}. The nonlocal generator found above guarantees a link.

\begin{lemma}[A local matrix factor]\label{lem:factor17}
Suppose $\mathfrak s$ is any complex simple ideal of $\mathfrak l_A$ for which $\C I+\mathfrak s$ is an associative algebra isomorphic to $M_d(\C)$. Then $\bar{\mathfrak s}\ne\mathfrak s$. There are real coordinates
\begin{equation}\label{eq:factor17}
 V_A=\Herm_d(\C)\otimes L
\end{equation}
for a real vector space $L$. The real form of $\mathfrak s\oplus\bar{\mathfrak s}$ generates the $\mathrm{SL}_d(\C)$ congruences on the first factor, and the remaining ideals and center act only on $L$.
\end{lemma}
\begin{proof}
We give the real-form argument of
\cite[Lemma~10]{qr3}. It needs the proper cone and the real filter
action. No assertion about the unit or the pure orbits on the
multiplicity space is imported.

Since $\mathfrak s=[\mathfrak s,\mathfrak s]$, its elements are
traceless. Codimension one identifies it with $\mathfrak{sl}_d(\C)$
in the matrix algebra. If conjugation fixed the ideal, it would act on
the algebra by $X\mapsto JXJ^{-1}$ with $J$ antilinear, since
composition with entrywise conjugation is inner. Then $J^2$ is
a nonzero real scalar by centrality and commutation with $J$.
Rescale to $J^2=\pm I$. In a real basis for the positive case,
the fixed traceless matrices include the Lie algebra of $\mathrm{SO}(d)$.
In a paired basis $e,Je$ for the negative case, opposite phases
on each pair give a circle containing $-I$. Either compact group
averages to zero on the defining module, hence on every copy
in the state representation by matrix units. But a nonzero
positive state has strictly positive mass throughout its compact
filter orbit, a contradiction.

The two distinct conjugate ideals now give commuting matrix
algebras whose tensor product acts faithfully by simplicity.
The defining module of this tensor product is $M_d(\C)$ via $x\otimes\bar y\mapsto xy^*$,
with real structure $D\mapsto D^*$. By matrix units the state
module is this module tensored with the space of intertwiners
$T:M_d(\C)\to V_A^{\C}$. On intertwiners conjugation sends
$T$ to $D\mapsto\overline{T(D^*)}$, an involution. Taking its
fixed space $L$ gives \eqref{eq:factor17} by evaluation,
$D\otimes T\mapsto T(D)$ for $D=D^*$. The paired generators
act by $D\mapsto XD+DX^*$, giving all special linear congruences.
The remaining generators commute with the full matrix action
and hence act on multiplicities alone.

\end{proof}

\subsection{Why no multiplicity survives}\label{sec:multi}
By Proposition~\ref{interact} and Lemmas~\ref{lem:match17} and~\ref{lem:factor17}, a chosen link has local matrix factors of dimensions $d^2,e^2$ with $d,e\ge2$. Thus even before eliminating multiplicities, $d^2$ divides $n$, without the generator hypothesis. In Theorem~\ref{thm:infinite37} both exhaust the local space. We now show the same exhaustion under the covariance condition in Theorem~\ref{general}.

\emph{Simultaneous rank one.}
Call a simple ideal $\mathfrak s$ of the complexified local filter algebra a matrix ideal here if $\C I+\mathfrak s$ is an associative full matrix algebra. It is paired with a distinct conjugate ideal by the first step of Lemma~\ref{lem:factor17}, which uses preservation of the proper cone. For all such conjugate pairs at once we have real vector space coordinates
\[
 V_A=\bigotimes_{\alpha}\Herm_{d_\alpha}(\C)\otimes L_0 .
\]
Indeed the commuting unital algebras give a unital representation of their tensor product, faithful by simplicity. Matrix units give its multiplicity space, and taking the conjugate factors in conjugate bases gives the displayed real form as in that lemma. In these coordinates arbitrary invertible complex congruences on an individual matrix factor are filters in $G_A$, by exponentiating the paired ideals and using positive scalings. No assertion on the unit or the order of the multiplicity space is used here.

There is one pure $p$ simple across all the displayed factors with every matrix factor of rank one. Starting at any pure point, choose a rank-one projection $P$ on one factor for which the compression is nonzero. This is possible because the rank-one functionals span. Congruences by $P+t(I-P)$ for $t>0$ preserve extreme rays. At $t=0$ the limit is a nonzero vector in the closed cone and has positive mass. Its normalization is pure because $P_A$ was proved closed in Lemma~\ref{lem:red17}, and it factors as $P$ times a remaining vector. Repeat on the other factors. Equivalently the final vector has tensor rank one across each defining complex module versus the rest, including each conjugate module.

\emph{Transport on the square.}
By Lemma~\ref{lem:match17} the simple ideals on the square are the unlinked local ideals and the linked sums
\[
       \mathfrak s\otimes I+I\otimes\mathfrak t+
                                 \mathfrak s\otimes\mathfrak t .
\]
Indeed the sums are commuting simple ideals by uniqueness of partners, and together with the remaining local simple ideals and the center they exhaust the algebra. Each linked sum is the traceless part of the joint matrix algebra. An unlinked local ideal is a matrix ideal on the square precisely when it was one locally. Thus $p\otimes p$ has rank one across each defining complex module of a square matrix ideal versus the remaining factors, grouping the linked modules together.

This property is intrinsic. For a unital matrix algebra acting on $E\otimes M$ as $\operatorname{End}(E)\otimes I$, the dimension of the space spanned by its action on a nonzero vector is $\dim E$ times that vector's rank across $E|M$, by matrix units. Conjugation by $R_{A^2}$ permutes the matrix ideals and preserves these dimensions. Thus every $z\in\mathcal O$ has the same rank-one property. For each conjugate pair this gives, over the reals, a simple tensor across the joint Hermitian factor versus its multiplicity. In fact rank one in the two separate complex modules makes the vector simple also across their product, and a real tensor of complex rank one across a cut has real rank one there by its minors.

\emph{Splitting the unit.}
Write $R=R_{A^2}$. We construct a compact group of congruences normalized by $R$. For each square matrix ideal choose an inner product on its defining complex module, compatibly with transport by $R$ and with conjugation. Here are details of this choice. Use the compact group generated by $R$ and complex conjugation on the complexified state space. It permutes the finitely many matrix ideals, acting by linear or conjugate-linear algebra isomorphisms on their unital algebras. On one representative of each orbit the stabilizer acts by conjugations with linear or antilinear maps on the defining module, unique up to a scalar, by the matrix-unit description of automorphisms. Take all such lifts with absolute determinant one, using the linear part for an antilinear map. They form a compact group. Indeed the norm of the induced conjugation in the Hilbert--Schmidt metric is the ratio of largest to smallest singular value. This is uniformly bounded by compactness downstairs, and determinant normalization bounds both the lift and its inverse. The set of lifts is closed. Averaging the squared norm gives an invariant Hermitian metric, also for the antilinear lifts. Transport it up to scale to the other modules. Stabilizer invariance makes the result independent of choices up to scale. In particular conjugate ideals receive conjugate metrics.

For each conjugate pair take the special unitary group in these metrics acting on the two modules by $U,\bar U$. These commuting groups act by real filters, since their Lie algebras lie in the real filter algebra of the square. Conjugation by a member of $R$ carries a generator on one
module to the generator transported by a metric similitude and
carries its conjugate to the corresponding conjugate generator.
A scalar multiplying a metric does not change its special unitary
group. Thus exchanges of isomorphic ideals, including exchanges
within a conjugate pair, preserve the full product of groups. Their product is compact and normalized by $R$ by construction. Average the unit $u_A\otimes u_A$ under this product. The result is strictly positive on nonzero positive vectors and invariant under $R$. Invariant rows are constant on the spanning orbit and hence multiples of the unit. Thus the original unit is itself fixed by the compact product. On any linked Hermitian factor its invariant rows are just multiples of the weighted trace, tensored with arbitrary rows on the multiplicity, by unitary averaging.

Fix one link and use the corresponding local vector spaces $\Herm_d(\C)\otimes L$ and $\Herm_e(\C)\otimes L'$ on the two sides, transposing a factor if needed to make the two linked defining modules the first members of their conjugate pairs (transpose exchanges the two modules). Thus the unit is simple across the joint matrix space versus $L\otimes L'$. Ranks multiply under tensor products, so the local units already have the form $\tau\otimes v$ and $\tau'\otimes v'$ in these two descriptions. To spell out the rank argument, flatten each local unit as a matrix with its Hermitian index on the rows and its multiplicity index on the columns. The joint flattening is their Kronecker product up to permutation. Its rank is one, so both nonzero local flattenings have rank one. If $\dim L>1$, choose $\beta$ independent of $v$ and $\gamma$ independent of $\tau'$. The two nonconstant rows
\[
                       \tau\otimes\beta,\qquad \gamma\otimes v'
\]
have zero covariance throughout $\mathcal O$. Indeed each member factors as $D\otimes w$ across the joint cut, and $(\tau\otimes\tau')(D)(v\otimes v')(w)=1$. Put $a=(\tau\otimes\tau')(D)$, $b=(v\otimes v')(w)$, $c=(\tau\otimes\gamma)(D)$ and $e=(\beta\otimes v')(w)$. The two expectations are $ae$ and $cb$, and the joint expectation is $ce=(ae)(cb)$ because $ab=1$. This contradicts the hypothesis. Exchanging the roles gives $\dim L=\dim L'=1$.

\section{Consistent quantum coordinates}\label{sec:coordinates}
Write $\operatorname{Ad}_B(D)=BDB^*$ for matrix congruence.
In both cases the local space is now $\Herm_d(\C)$ with $n=d^2$. The link and its conjugate act on the square by all invertible congruences, possibly after transposing the second factor. Indeed the linked sum is $\mathfrak{sl}_{d^2}(\C)$ on the two defining modules together, its conjugate acts on the two conjugates, and their real action exponentiates to special linear congruences. Positive scalings supply the remaining determinant modulus. For $G\in\mathrm{GL}_s(\C)$ choose $\alpha$ with
$\alpha^s=\det G$. Then $\operatorname{Ad}_G$ is
$|\alpha|^2$ times the congruence by $\alpha^{-1}G\in\mathrm{SL}_s(\C)$. The same statement holds locally. To fix the convention on two copies, choose a single local
identification once. After removal of multiplicities there are
only the two conjugate simple ideals at each site. A link from
the first ideal can end at the first or at the conjugate ideal
of the second copy. The latter choice interchanges the two
defining modules there, which is implemented in Hermitian
coordinates by transpose. This is a choice of coordinates only.

\paragraph{Order and orientation.}
A proper closed generating cone invariant under all invertible congruences is the positive semidefinite cone up to sign. Averaging a nonzero cone element over unitary conjugations gives a nonzero scalar, since the unit is strictly positive on the compact orbit. Choose the positive sign. Congruences and closure give every positive semidefinite matrix. A matrix with a negative quadratic value would give a negative rank-one ray by compression, contradicting pointedness. On the square the sign is fixed by product states. The local unit has a positive definite trace weight, removed by a change of coordinates by congruence. This change preserves both possible square conventions. Thus $u_A=\Tr$ and the square unit is the ordinary trace in either convention.
In these coordinates the swap of the two Hilbert factors is a
congruence, whereas exchange of the two physical wires is given
independently by composition.

Let $T$ denote transpose and $S$ the swap. If the square were represented via $J=I\otimes T$, unitary swap in matrix coordinates would give $JSJ=(T\otimes T)S$ in $K_{A^2}$. Physical swap then gives $T\otimes T$ in $K_{A^2}$. Preparing and discarding a second state gives $T\in\mathcal Q(A,A)$, hence $T\otimes I$ preserves the square cone. It commutes with $J$, so this would make partial transpose positive on all positive matrices. Specifically the physical square cone in the untransposed
product coordinates would be $J(\mathrm{PSD})$, and
$J(T\otimes I)J=T\otimes I$. The use of a physical swap and
of closure under tensoring an event with the identity is essential. The normalized maximally entangled projector maps to swap divided by $d$, negative on the antisymmetric subspace. This excludes the reversed convention.

\paragraph{Propagation.}
The closed local effect cone is full. Compose trace with congruences converging to compression onto a rank-one projection, then vary that projection. On powers, two-site unitaries in $K$ generate all unitary conjugations. To see this, complexify the traceless Hamiltonian Lie algebra and induct on the number of sites. Across the cut between the first $j-1$ sites and the last, both local special linear algebras are present. A two-site generator gives a nonzero tensor of traceless matrices across this cut. The irreducibility of each adjoint representation gives their whole tensor product by bracketing. These three spaces exhaust the traceless algebra, and the compact real algebra therefore contains all special unitary generators.

Product states and closed effects give a rank-one projection and its dual on every power. Conjugation gives all such projections and duals. Positivity in both directions gives precisely the matrix cone and its full closed dual.

\paragraph{Events between registers.}
The register cones and their closed duals are now full in compatible
coordinates. We spell out the contraction in \cite[Lemma~6]{qr3}
with the reference last. For input Hilbert dimension $a$, put
$P=a^{-1}\sum_{ij} E_{ij}\otimes E_{ij}$. For $\Phi\in\mathcal Q$
the matrix $J=(\Phi\otimes\id)P$ is positive by reference stability.
After complex-linear extension its $(i,j)$ reference block is
$\Phi(E_{ij})/a$. Writing $J=\sum_k v_kv_k^*$ with
$v_k=a^{-1/2}\sum_i A_k|i\rangle\otimes |i\rangle$ thus gives
$\Phi(D)=\sum_k A_k D A_k^*$. Conversely, for any CP map prepare
$J$ up to scale and contract the input and reference with the
closed effect $P$. Since
$\Tr[P(D\otimes E_{ij})]=D_{ij}/a$, this gives
$\sum_{ij} D_{ij}\Phi(E_{ij})/a^2=\Phi(D)/a^2$.
Rescaling in the cone proves $\mathcal Q=\CP$ between powers.
\label{stage:power}

\paragraph{Inverse channels.}\label{stage:inverse}
In matrix coordinates a channel with a channel inverse is a unitary conjugation.
A trace-preserving completely positive map between equal-size full matrix algebras with completely positive inverse has Kraus operators $A_i$ and inverse Kraus operators $B_j$ with every $B_jA_i$ scalar, by Choi rank one of the identity. Some such scalar is nonzero, so all $A_i$ are proportional to a common invertible matrix. Trace preservation proves the assertion.

\paragraph{From registers to tensor factors.}\label{stage:padding}
Only now do we use generation. If $A^m=XY$, fixing a pure marginal on $Y$ gives a face isomorphic to $\Omega_X$ by the pure-marginal argument. Matrix faces are the states supported on a fixed subspace, as follows by taking the support of a relative interior point. For any mathematical positive functional $f$ on $X$, the row $f\circ(\id_X\otimes u_Y)$ is positive on the power since discard maps the joint cone into $C_X$. By the result for powers this row belongs to the closed effect cone. Precomposing with preparation of the fixed pure auxiliary recovers $f$ in the closed effect cone of $X$. This does not posit that $f$ itself is a physical outcome.

For each $X$ choose once and for all a padding $i_X:X\to A^{m_X}$ by a fixed pure state on a complementary system, and let $r_X$ discard that complement. Write the face coordinates of $X$ in an orthonormal basis of its support $S_X$. Thus $i_X$ is represented by isometric inclusion of matrices on $S_X$. In the following, the restriction of $r_X$ to the face is simply the inverse identification. For the powers themselves use identity padding.

Take any two systems $X,Y$. Besides the chosen padding for $XY$, a second padding is $i_X\otimes i_Y$ after rearranging wires. Its support is $S_X\otimes S_Y$. Indeed its image is a face, and the product states in that face already span the Hermitian matrices on this support. The dimensions agree by local tomography. The two changes of padding
\[
 (i_X\otimes i_Y)r_{XY},\qquad i_{XY}(r_X\otimes r_Y)
\]
are events between powers, hence completely positive. Restricted to the respective supports they give trace-preserving completely positive inverses. The support dimensions agree because the original real vector spaces are isomorphic and a support of dimension $s$ has Hermitian dimension $s^2$. Thus the inverse-channel argument applies after a basis identification. The changes of support coordinates are unitary conjugations. In the second padding products are ordinary tensor products. This proves simultaneous compatibility, including for repeated system types. Reassociation is consistent by agreement on spanning products.

Finally, for an event $T:X\to Y$ restrict the completely positive map $i_Y T r_X$ to the input and output supports. Conversely, extend any completely positive map between the supports to the powers by compression on the input and inclusion on the output. It belongs to $\mathcal Q$ between powers. Precompose with $i_X$ and postcompose with $r_Y$ to recover the desired map. For $\rho=\sum_i p_i |i\rangle\langle i|$ the vector $\sum_i\sqrt{p_i}|ii\rangle$ defines a pure state in the full base of $XX$ with first marginal $\rho$. This proves exact existence at the level of states, independently of how the closed operation cone was obtained. This completes Theorem~\ref{general}. With the four-dimensional
orbit input the same argument proves the matrix and process
conclusions in part (1) of Theorem~\ref{thm:infinite37}.

\subsection{Reversible control for the qubit}\label{sec:qubit}
On the square, both a reversible channel and its inverse lie
in the closed cone. This also holds for limits of such channels
by compactness. Hence every member of $R_{A^2}$ is a unitary
conjugation by the inverse-channel argument on
page~\pageref{stage:inverse}. In four real dimensions we can also prove the converse inclusion.

\begin{lemma}[An orbit containing the qubit products]\label{lem:quadric37}
In compatible qubit coordinates, any orbit of $R_{A^2}$ containing all pure products and a nonproduct contains every pure state.
\end{lemma}
\begin{proof}
The orbit is a compact embedded real submanifold of $\C P^3$. It contains the connected product surface
\[
 S=\{[v]:v_{00}v_{11}-v_{01}v_{10}=0\}
       \simeq \C P^1\times\C P^1
\]
of real dimension four. If the orbit has dimension four, $S$ is an open and closed component. Every translate of $S$ meets $S$, since its quadratic equation restricted to a projective line of $S$ either vanishes identically or has a complex projective zero. Thus each translate equals $S$, contradicting the nonproduct.

An orbit of dimension five would give a real line subbundle of the normal bundle of $S$, by dividing its tangent bundle along $S$ by $TS$. Restrict to the line of products with second factor $|0\rangle$. This is a two-sphere, so a real line bundle there is trivial. Indeed choose unit sections on the two hemispheres and adjust one sign on their connected equator. Yet the complex normal line on this sphere has no nowhere-zero section. In the chart $v_{00}\ne0$ a transverse coordinate is the determinant divided by $v_{00}^2$, and in the chart $v_{10}\ne0$ it is the determinant divided by $v_{10}^2$. Their differentials on $S$ are nonzero on the normal line. The transition on the equator is $(v_{00}/v_{10})^2$, of winding number of absolute value two. For a nonvanishing section the two coordinate loops would each extend without zeros across a disk and hence both have winding number zero, a contradiction. Therefore the orbit has real dimension six, and is open and closed in the connected projective space.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:infinite37}]
The identity component is transitive on $\C P^3$, since its orbits there form a finite disjoint closed cover. Its connected lift in $\mathrm{SU}(4)$ acts irreducibly. We recall the short low-dimensional representation argument. The Lie algebra has zero center by Schur's lemma and tracelessness. If there are two simple factors, irreducibility forces a $2\times2$ tensor representation, precluding transitivity by tensor rank. For a simple algebra the complex possibilities are $\mathfrak{sl}_2$ on $\operatorname{Sym}^3\C^2$, $\mathfrak{sp}_4$ on its defining module, and $\mathfrak{sl}_4$ on the defining module or its dual. Indeed the rank is at most three and the dimension at most fifteen. The classification and Weyl dimension formula \cite{fh} leave, besides the listed cases, only types $A_2$ and $G_2$, with no irreducible of dimension four. The $\mathfrak{sl}_2$ case has insufficient real group dimension.

In the symplectic case physical swap normalizes the connected algebra and hence preserves its unique invariant alternating form up to scalar. Its square is identity, so the scalar is $\pm1$. The minus sign would pair the two swap eigenspaces nondegenerately despite dimensions three and one. The plus sign would restrict the form nondegenerately to each odd-dimensional eigenspace. Both are impossible. This leaves the full unitary conjugation group.
\end{proof}

\subsection{How far one orbit reaches}\label{reach6}
Retain $\LT$ and the orbit hypotheses of Theorem~\ref{general}
without generation. The register result on p.~\pageref{stage:power}
uses the original event cones, including circuits through other types.

\begin{transmission}[Single-orbit extension by transmission]
The conclusions of Theorem~\ref{general} on all systems are equivalent to the following two conditions on every type $X$, including composites.
\begin{enumerate}
\item For some finite $m$ there are $i\in\mathcal Q(X,A^m)$ and $r\in\mathcal Q(A^m,X)$ with $ri=\id_X$.
\item The identity spans an extreme ray of $\mathcal Q(X,X)$. In other words, $T,S\in\mathcal Q(X,X)$ and $T+S=\id_X$ imply that both are nonnegative multiples of $\id_X$.
\end{enumerate}
\end{transmission}

Transmission allows rescaling and limits at fixed register size.
The maps need not be channels. Extremality excludes a classical
record in a splitting of the identity even in the closed cone.
Only the orbit on $A^2$ is tested.

\begin{proof}
Necessity follows by embedding a Hilbert space isometrically into a sufficiently large power, compressing back, and using the rank-one Choi matrix of the identity. For sufficiency we first describe precisely what the first condition alone permits.

\emph{Splitting an idempotent.}
Write $P=ir$ on the register. Since $ri=\id_X$, $P^2=P$ and $P\ne0$. Composition takes place in $\mathcal Q$ for the whole theory, so the result on powers makes $P$ completely positive. At this point $X$ has no matrix coordinates and we make no separate complete-positivity claim about $i$ or $r$. The following argument uses the Choi--Effros range construction
\cite{ce6}. For related splitting results see
\cite[Theorem~2.5]{hks14} on unital projections and
\cite[Corollary~3.4 and the ensuing discussion]{cst14} on causal
and subcausal idempotents. Here $P$ need satisfy neither a unit
nor a trace bound. We reduce to a unital map on a support before
taking a fixed algebra. It is important here that the splitting maps work with every reference. We give the details since a positive embedding of a state space alone would not establish this \cite{garner6}.

For instance, the map $Z\mapsto (Z_{11}+3Z_{22})E_{11}$ on
$M_2$ is a CP idempotent. It sends $I$ to $4E_{11}$ and triples
the trace of $E_{22}$. Rescaling to control that trace would
destroy idempotence.
Let $D=P(I)$, $s=\operatorname{supp} D$. By positivity all outputs are supported on $s$, since $0\le P(Z)\le\|Z\|D$ for positive $Z$. On $s$ define
\[
 b(Z)=D^{-1/2}P(Z)D^{-1/2},\qquad
 a(Y)=D^{1/2}YD^{1/2},
\]
where $a$ includes into the full register. Then $ab=P$ and $F=ba$ is a unital completely positive idempotent on $s$, since $P(D)=D$ and $Pab=P$. More explicitly $bP=b$, giving $F^2=bPa=F$.

Let $q$ be the support of $F^*(I_s)$, using the trace adjoint. Since $F(s-q)\ge0$ has zero trace it vanishes. Writing $F(Y)=\sum_\alpha K_\alpha Y K_\alpha^*$, the positive summands of $F(s-q)$ vanish separately. Thus $K_\alpha(s-q)=0$ for each $\alpha$ and $F(Y)=F(qYq)$, including the off-diagonal corners. Projections here also denote identities on their ranges. Write $c$ for compression to $q$ and $j$ for inclusion. The map $G=cFj$ is unital and idempotent since $Fjc=F$. It preserves the faithful functional with density $F^*(I_s)|_q$, as
\[
 \Tr F(jGZ)=\Tr F(jcFjZ)=\Tr F(jZ).
\]
For $Z$ satisfying $G(Z)=Z$ the Schwarz defect $G(Z^*Z)-Z^*Z$ is positive with zero faithful expectation, hence zero. Polarize this equality on the linear fixed space. For two fixed elements $Z,W$ one obtains $G(Z^*W)=Z^*W$. Since $G$ preserves adjoints, its fixed space $B$ is a unital $*$-algebra. This conclusion is made after the second compression. The original range of $P$ need not be closed under ordinary multiplication. The compressed fixed algebra $B$ is a direct sum of full matrix algebras, allowing repeated copies in the ambient representation. In particular the inherited matrix orders on $B$ agree with those of this direct sum at all matrix sizes, as is seen by writing each block as $M_j(\C)\otimes I_{m_j}$.

The completely positive maps $L=cb$ and $J=aFj|_B$ have $L$ valued in $B$ and satisfy
\[
 LJ=\id_B,\qquad JL=P.
\]
Indeed $Fb=bP=b$, so $Gcb=cb$ and $aFjcb=ab$. For $Z\in B$ one has $cb aFjZ=cF^2jZ=GZ=Z$. The maps $Li$ and $rJ$ are positive in their respective orders, with
\[
 (rJ)(Li)=rPi=\id_X,\qquad (Li)(rJ)=LPJ=\id_B
\]
on the respective real spaces. This proves an order isomorphism $V_X\simeq B_{\rm sa}$. The unit becomes a faithful positive functional. A blockwise congruence turns it into the sum of the ordinary traces, with completely positive inverse. Absorb that congruence and its inverse into $L,J$.

\emph{Processes and products.}
For each type choose one such splitting, writing $S_X=L_X i_X$. In these coordinates the closed event cones consist of all completely positive maps between the algebras. Indeed $S_Y T S_X^{-1}=L_Y(i_Y T r_X)J_X$ is completely positive for $T\in\mathcal Q(X,Y)$. Conversely for a completely positive $M:B_X\to B_Y$, the register map $J_Y M L_X$ belongs to the closed cone on powers. In particular $r_Y(J_Y M L_X)i_X=S_Y^{-1} M S_X$ belongs to $\mathcal Q(X,Y)$. The same argument works for two different choices of splitting of a single type.

The product splitting $i_X\otimes i_Y,r_X\otimes r_Y$ uses $L_X\otimes L_Y,J_X\otimes J_Y$ and the ordinary algebra $B_X\otimes B_Y$. It has the same splitting identities, including for entangled inputs by linear spanning. Let $(i',r',L',J')$ denote this product choice, and let subscript $0$ denote the independently chosen splitting of $XY$. The transition maps are
\[
 L_0(i_0 r')J'\quad\text{and}\quad L'(i' r_0)J_0 .
\]
The middle maps are between registers, so both transitions are completely positive, and their composites are identities by the splitting equations. The product coordinates carry the unit to the product of block traces since this holds on spanning elementary tensors. Thus both transitions preserve trace. This comparison takes place before any choice of a common transpose convention.

A direct sum with two or more summands admits nonzero complementary block projections summing to the identity. Both are completely positive. The second condition excludes them. Each $B_X$ is therefore a single matrix algebra, and the changes of coordinates are unitary conjugations by the inverse-channel argument above. They agree under regrouping on spanning products. Self-purification now follows as before.
\end{proof}

The proof identifies the precise residual freedom under transmission alone, namely matrix blocks with classical labels. The two conditions together are strictly weaker than tensor
generation under the orbit hypothesis. For a direct check, let
$XY\simeq A^m$. Preparing and discarding the complement gives the
first condition. If $S+T=\id_X$ in the closed cone, tensor with
$\id_Y$ and transport to the register. There the Choi matrix of
the identity has rank one. Each summand is therefore a nonnegative
multiple of the register identity. Preparing and discarding $Y$
gives the same multiples on $X$. This proves the second condition
using only the register result and independently checks the
tensor-factor step of Theorem~\ref{general}. Conversely the
qubit coding example includes a qutrit, which cannot be a tensor
factor of any power of a qubit.

\subsection{A fixed probe instead of a transmission assumption}\label{probe6}
There is a second route, using additional orbits but no assumed encoders. We continue to require the same orbit on $A^2$ and local equivalence. Take a collection of nontrivial types $X$ such that every system is a tensor factor of a finite word in these types and $A$, up to reversible identification. One may simply take all nontrivial types. For each such $X$ require a single orbit $\mathcal O_X$ on $AX$ under $R_{AX}$ containing all pure products and satisfying
\begin{equation}\label{onedir6}
 \forall g\in V_X^*\setminus\R u_X\quad
 \exists z\in\mathcal O_X,\ f\in V_A^*:
 \quad (f\otimes g)z\ne f(z_A)g(z_X).
\end{equation}
Only $g$ is prescribed. Both $z$ and the probe score $f$ may depend on $g$. For $X=A$ keep the original stronger test. No test on pairs of different peripheral types is needed. For a fixed $g$, vanishing against every $f$ is equivalent to $(I\otimes g)z=g(z_X)z_A$. Thus a violation is visible as a change in the probe conditioned on a suitably rescaled binary test.

\begin{probe}[Fixed-probe extension]
Under these assumptions all conclusions of Theorem~\ref{general} hold without a tensor generator. In particular a qubit probe can be used with types of arbitrary finite Hilbert dimension in ordinary complex quantum theory.
\end{probe}
\begin{proof}
Fix $X$ different from the probe type. We first work on $AX$ alone. We will obtain a pair of maps through a power of $A$ whose composite on that power is a single matrix compression. This will allow different peripheral types to be combined without assuming any matrix coordinates on a composite of two of them.

\emph{The known side.}
Use the register conclusion on page~\pageref{stage:power}, before any padding by complementary systems. A filter on $A$ and its inverse are completely positive. The inverse-channel argument, without its final trace constraint, shows that the filter is an invertible congruence. Conversely every such congruence and its inverse lie in the closed event cone on $A$. The homomorphism from $\mathrm{GL}_d(\C)$ onto these congruences has kernel the scalar phases. Its differential acts as $D\mapsto ZD+DZ^*$. Using $Z$ and $iZ$ separates left and right multiplication after complexification. Consequently
\[
 \mathfrak l_A=\C I\oplus\mathfrak s_+\oplus\mathfrak s_-,
 \qquad \overline{\mathfrak s_+}=\mathfrak s_-,
\]
where the two simple ideals are traceless left and right multiplications. Their associative envelope is full by the matrix units. These statements concern $G_A$, with no assertion that all unitary channels lie in $R_A$.

\emph{Reduction on the unknown side.}
The compact orbit $\mathcal O_X$ consists of pure points since it contains a pure product. Fix a pure probe point $p$. If pure $x_i$ tend to $x$, then $p\otimes x$ belongs to this orbit, so $x$ is pure. The orbit spans by the product hypothesis and the tensor coordinates of Section~1.

Write $L_X$ for the unital associative envelope of $\mathfrak l_X$ on the complexified space, and $M_X$ for the sum of its simple submodules. We specify which part of Lemma~\ref{lem:red17} applies before any joint algebra is identified. The bracket of the radical with $\mathfrak l_X$ is simultaneously strictly upper triangular by the weight argument there. The real ideal fixed by conjugation in this bracket has a common kernel containing a pure point. To see this, minimize the length of products annihilating a pure point and take the leading nonzero coefficient of a real nilpotent flow if the length exceeds one. The kernel is invariant, and the quotient Lie algebra acting there has central radical. Successive normalized limits along real radical generators put a pure point in the simultaneous ordinary eigenspace sum of this center, as in that lemma. This submodule is completely reducible and hence lies in $M_X$. These limits use closedness of $P_X$ established above.

By both inclusions in \eqref{slice} the joint associative envelope is
$\operatorname{End}(V_A^{\C})\otimes L_X$. Its sum of simple submodules is $V_A^{\C}\otimes M_X$.
Indeed the probe matrix units express every joint submodule
as $V_A^{\C}\otimes U$, where $U$ is its first coordinate
space on $X$. The second factor of the envelope preserves $U$.
Simplicity is thus equivalent to simplicity of $U$ over $L_X$.
This computation concerns modules before any order on $AX$ has
been identified. This sum is characteristic under normalizers of the envelope, in particular under $R_{AX}$. It contains a pure product and therefore the spanning orbit. Thus $M_X=V_X^{\C}$. The strictly triangular bracket ideal kills each simple submodule since its joint kernel there is nonzero and invariant. Hence $\mathfrak l_X$ is reductive, and its center acts by scalars on each simple summand.

\emph{Central rates.}
The primitive central blocks of the joint associative envelope are exactly the local blocks of $L_X$ with the probe attached. Their permutation preserves the number of nonzero block components on the orbit. Applying this to $p\otimes x$ gives the same support size for all pure $x$. If two occupied blocks had unequal real parts for some real central generator, normalization of its exponential flow and passage to a subsequence would give a pure limit with smaller support. Thus each pure $x$ belongs to one real summand $W_i$, obtained by grouping the blocks with identical real rates on the whole real center. Pure points span, so each summand is spanned by the pure points in it.

In the Lie algebra, as distinct from its associative envelope,
\[
 \mathfrak z(\mathfrak l_{AX})=I_A\otimes\mathfrak z(\mathfrak l_X).
\]
Indeed a central element commutes with both local placements and lies in the upper slice space. Commutation with the probe placements restricts the first
factor to $\C I_A$, and commutation with the second restricts
its coefficient to $\mathfrak z(\mathfrak l_X)$. Conversely,
$I_A\otimes\mathfrak z(\mathfrak l_X)$ commutes with the entire slice space. Conjugation by $R_{AX}$ thus normalizes the real joint center. On joint eigenvectors it transports weights by precomposition with the inverse adjoint action. This real change of variables preserves equality of real parts of weights, so it permutes $V_A\otimes W_i$. Every orbit point lies in a single such summand. If there were two, the score $g=u_X\pi_i$ for the projection onto one would be nonconstant and would obey $(I\otimes g)z=0$ or $z_A$ according to the occupied summand. In either case it violates \eqref{onedir6}.

With only one rate, that rate is the real trace divided by $\dim V_X$. The trace-zero real central generators exponentiate to a relatively compact group by simultaneous diagonalization. Its joint placement is normalized by $R_{AX}$, since trace is preserved by conjugation. Averaging $u_A\otimes u_X$ over the compact closure gives a strictly positive invariant row. Such rows are proportional to the joint unit by the spanning orbit. The unit itself is therefore fixed, so every real central generator on $X$ is a scalar plus a normalized generator. The final idempotent argument of Lemma~\ref{lem:red17} now excludes nonscalar unital associative subalgebras in the local center.

\emph{Joint ideals and the no-link case.}
The slice inclusion and the preceding center analysis supply the
inputs to the proof of Lemma~\ref{lem:match17} for $A,X$ of
possibly different dimensions. In particular, the probe has scalar center and $X$ now
satisfies the three conclusions of Lemma~\ref{lem:red17}.
Thus each participating ideal has one partner and generates a full matrix algebra with the
identity. Conjugation exchanges the probe ideals and, by the
real-form argument of Lemma~\ref{lem:factor17}, their partners
are distinct. Hence either both probe ideals are linked or neither is.

To handle possible exchanges of isomorphic ideals, for every joint matrix ideal $\mathfrak t$ set $B_{\mathfrak t}=\C I+\mathfrak t\simeq M_l(\C)$. For a nonzero vector $z$ use
\[
 \nu_{\mathfrak t}(z)=\dim_{\C}(B_{\mathfrak t}z)/l.
\]
This equals its defining-module flattening rank by matrix units. For $h\in R_{AX}$ one has $\nu_{h\mathfrak t h^{-1}}(hz)=\nu_{\mathfrak t}(z)$, since conjugation carries the entire unital algebra to the corresponding algebra. Consequently the condition that \emph{all} these ranks are one is invariant even when an individual ideal moves.

Use the successive rank-one compressions of Section~\ref{sec:link} to choose a single pure $x$ with rank one at every local matrix ideal of $X$. This uses closedness of $P_X$ and is vacuous if there are no such ideals. In the absence of links, every joint simple ideal is a placed local one. Accordingly $p\otimes x$ has all the required ranks equal to one. The same holds for every orbit point. Splitting off the two probe modules successively makes the real flattening across $A|X$ rank one, since its complex minors vanish. A normalized simple tensor is the product of its marginals. This contradicts \eqref{onedir6}.

\emph{Eliminating the residual factor.}
Choose the link starting at $\mathfrak s_+$ and use $V_X=\Herm_e(\C)\otimes L$ from Lemma~\ref{lem:factor17}, with the partner as first defining module. The other link is its conjugate. On $p\otimes x$ each linked defining module is the product of two modules which split off separately, and each unlinked matrix ideal retains rank one. Transport of all ranks therefore gives
\[
 z=D\otimes w\quad\text{in }\Herm_{de}(\C)\otimes L
 \quad (z\in\mathcal O_X).
\]
There is no assumption about an order on $L$. In particular this factorization alone does not split the deterministic effect.

Apply the compact averaging construction of Section~\ref{sec:link} to \emph{all} joint matrix ideals. Their finite set is permuted by $R_{AX}$ and by the real structure. The determinant-normalized lifts of each stabilizer are compact as proved there, so the corresponding product of compact congruence groups is normalized even under permutations of the ideals. Its unit average is strictly positive and $R_{AX}$-invariant, hence a nonzero multiple of the original unit. On the linked factor the invariant rows form a single weighted trace line. Consequently $u_A\otimes u_X$ has flattening rank one across the joint Hermitian factor and $L$. The rank is also the rank of $u_X$ across $\Herm_e(\C)$ and $L$, since $u_A$ is nonzero. Write $u_X=\tau\otimes v$.

If $\dim L>1$, choose a real $\beta$ independent of $v$. The score $g=\tau\otimes\beta$ is nonconstant. For every probe score $f$ set $a=(u_A\otimes\tau)D$, $c=(f\otimes\tau)D$. Then $a v(w)=1$ and
\[
 (f\otimes g)z=c\beta(w)
   =\big[c v(w)\big]\big[a\beta(w)\big]=f(z_A)g(z_X).
\]
The same $g$ defeats every choice of $f$ on the entire orbit. Hence $\dim L=1$.

\emph{Encoding a single peripheral type.}
The linked sums and their conjugates generate all invertible congruences on the joint Hermitian factor. The order argument of Section~\ref{sec:coordinates} gives full matrix cones on $X$ and $AX$, with signs fixed by positive products. The choice starting at $\mathfrak s_+$ keeps the probe convention fixed. If necessary transpose the coordinates on $X$ once to implement that choice. This is a coordinate convention, not a physical transpose. Normalize the trace weight on $X$ by congruence. The product unit is now trace, so $K_{AX}$ contains every unitary conjugation in these coordinates. The closed local effect cone on $X$ is full by taking limits of local congruences followed by trace.

Choose $B=A^m$ with $d^m\ge e$. In product coordinates on $BX$ the local unitary conjugations on $B$ and $X$ and the placed unitary group on one probe and $X$ generate all unitary conjugations in $K_{BX}$. The placed group supplies the entire flow of a Hamiltonian $H_A\otimes H_X$ with both factors nonzero, traceless and Hermitian, extended by identities on the other probes. Indeed a nonzero traceless tensor across $B|X$ generates the entire mixed summand under the two adjoint actions as in Section~4. This Lie argument takes place in the ambient linear coordinates. It uses only placement in $K$ and precedes identification of the cone on $BX$. Conjugating one product pure state and one product rank-one closed effect now gives all rank-one rays on both sides. Hence $BX$ has the full matrix cone and closed dual.

Choose unit vectors $b\in\mathcal H_B$, $q\in\mathcal H_X$ and an isometry $V:\mathcal H_X\to\mathcal H_B$. Extend the isometry between equal-dimensional subspaces
\[
 b\otimes\xi\longmapsto V\xi\otimes q
\]
to a unitary $U$ on $BX$. Encode by preparing $b$, applying $\operatorname{Ad}_U$ and discarding $X$. Decode by preparing $q$, applying $\operatorname{Ad}_{U^*}$ and contracting the $B$ output with the closed effect $bb^*$. Both maps lie in the original closed event cones. The decoding amplitude is
$(\langle b|\otimes I)U^*(I\otimes|q\rangle)=V^*$.
Thus the maps are
\[
 i_X(Z)=VZV^*,\qquad r_X(Y)=V^*YV,\qquad
 r_Xi_X=\id_X,\qquad i_Xr_X=\operatorname{Ad}_{VV^*}.
\]
The decoder uses the selected effect $bb^*$. Discarding that register instead would not in general give this last compression identity.

\emph{Combining the encodings.}
Use identity maps for $A$. Tensor the encoders and decoders for any finite word $W$ and regroup the probe outputs into $A^N$. By local equivalence and placement,
\[
 r_W i_W=\id_W,\qquad i_W r_W=\operatorname{Ad}_{P_W},
 \qquad P_W=\bigotimes_{j=1}^{|W|} V_j V_j^*,
\]
where $V_j$ is the coding isometry at position $j$, the identity on a probe position. The second identity is entirely on probe registers. It requires no matrix order or common transpose convention on $W$. Since $P_W\ne0$, its congruence has Choi rank one. If $T+S=\id_W$ in the closed event cone, sandwiching by $i_W,r_W$ gives a completely positive decomposition of this ray. Composing back proves extremality of $\id_W$.

Finally let $Y$ be a tensor factor of $W$ up to a reversible identification. Preparing a fixed state on its complement and discarding the complement give a section and retraction, so $Y$ also factors through a probe register. Any decomposition of $\id_Y$ tensors with the complementary identity to a decomposition of $\id_W$. Extremality descends by preparing and discarding the complement again. Both conditions of Theorem~\nav{reach6}{1A} now hold for all types. That theorem supplies compatible coordinates, including across different word presentations, and the asserted cones and purifications. No physical controlled choice of padding is needed.
\end{proof}

\section{Limits of reconstruction and exact control}\label{sec:limits}
\paragraph{No unrestricted inference to other types.}
Take finite direct sums of complex matrix algebras with the ordinary tensor product, all states and all completely positive instruments with trace-preserving sum. Product tests span and local equivalence holds. A qubit $A$ has the required orbit, unaffected by adding a classical bit $X$. Yet $\dim_{\R}V_X=2$. Even the first condition of Section~\ref{reach6} holds on every type. Embed the blocks into orthogonal corners of a sufficiently large register and decode by block compression, sending any unused trace to a fixed state. These are channels. For the bit the two classical read-and-retain branches split its identity. Thus bare deletion of generation fails even with deterministic lossless transmission. No test confined to the operational data on powers of $A$ can distinguish this extension from the ordinary quantum registers. In particular the qubit test alone cannot force the absence of classical sectors elsewhere.

\paragraph{Why exact instruments do not follow.}
On qubit registers allow arbitrary state preparations, a countable
dense unitary subgroup on each register (closed across registers
under placements and permutations), computational readout, discard
and finite circuits with classical control and finite randomization.
States and effects span, and the reversible closures contain all
unitary channels. Every finite instrument is approximable. Stack
its Kraus operators with orthogonal flags for outcomes and Kraus
indices, extend the isometry on an initialized subspace to a
unitary on a padded register, approximate that unitary and read
the outcome flags.

Yet only countably many unitary channels on a qubit are exact.
Fix the classical random choices, including unvisited nodes.
By extremality every positive-weight strategy for a unitary
implements it. For each fixed circuit skeleton all variable
preparations, including alternatives, can be supplied in advance
as one finite program, routed conditionally and discarded when
unused. This gives a fixed deterministic processor. Distinct
unitary channels require orthogonal programs \cite{nc6}
(mixed programs reduce to pure components by extremality).
Each skeleton thus implements finitely many, and there are only
countably many skeletons.

\paragraph{A sufficient completion condition.}
With generation, suppose instead that all unitary conjugations
on sufficiently large powers lie in the reversible closure and
actual instruments are closed at fixed types and outcome set.
A perfectly distinguishable pair gives orthogonal supports on a
padded register, since the distinguishing effect has eigenvalues
one and zero there. Pure flags on those supports and their products
give arbitrary finite readouts. Embed both types as support faces,
extend the instrument on the input complement by a replacement
branch, and apply the preceding dilation on a common larger power.
Approximation, readout, discard and closedness give exact implementation.
The orbit test alone does not supply these hypotheses.

\paragraph{A finite orbit can pass every covariance test.}
On qubit registers take stabilizer preparations, Clifford gates, Pauli measurements, discarding and classical control, with arbitrary classical mixtures \cite{stab}. The normalized bases are the convex hulls of pure stabilizer projectors. Indeed a Pauli measurement on a pure stabilizer state is deterministic or replaces an anticommuting generator by the signed measured Pauli after making the other generators commute with it. Discarding is a sum over computational-basis branches. This proves closure under conditioning. Product Pauli tests and preparations span, so local equivalence holds. Every register has finitely many vertices and its base automorphism group is finite. On two qubits the orbit of $|00\rangle$ contains every pure product and a Bell state. Its Bell correlation matrix in Pauli coordinates is $\operatorname{diag}(1,-1,1)$. Local Clifford rotations take any nonzero vector to a spanning set, by the coordinate sign flips and permutations. Thus every pair of nonconstant scores has a covariance witness in this same finite orbit. The local base is an octahedron.

\paragraph{One nonproduct in higher dimension.}
Take an elementary system with two independently evolving quantum sectors, each a qubit. On $j$ letters take the convex hull of products of arbitrary density matrices on the first sector's $j$ qubits and the second sector's $j$ qubits. Allow separate quantum circuits on the sectors with classical communication and randomization. Branches preserve separability across sectors and product tests span. On two letters independent sector unitaries give one infinite orbit containing all local pure products and a nonproduct across letters. Yet a score on the first sector of one letter and a score on the second sector of the other always have zero covariance on that orbit, since reversible maps preserve purity and every pure state factors across sectors. The linear state dimension is $16$, so a full complex representation would have Hilbert dimension four. The local pure set is $\C P^1\times\C P^1$ of real dimension four, whereas $\C P^3$ has real dimension six.

\paragraph{The two disk models of \cite{qr4}.}
In the finite circuits of \cite[Sec.~4.2]{qr4}, condition just
before either input disk is consumed or at termination. Earlier
steps touch the inputs only by permutations, so history weights
are input-independent. A consuming branch factors through a
binary outcome and the other disk, of combined linear dimension
$2\cdot3<9$, even with joint ancillary preparations. Returning
both wires gives a permutation. For a reversible mixture,
extremality forces every positive-weight conditional channel
to agree on all pure inputs, which span. Only permutations
remain, ruling out an infinite orbit even in closure.

\paragraph{Relation to the reversible-interaction problem.}
Problem~42 of the IQOQI catalogue asks about quantum embeddability given local pure-state transitivity and a reversible correlating transformation \cite{oqp}. Entanglement itself can be forced under other assumptions
\cite{richens}. In boxworld, replacing reversibility by preservation
of purity also changes which correlations can be generated
\cite{box14}. Our theorem concerns identical factors, imposes conditions on an entire orbit and uses composition at all lengths. It neither assumes separate local pure-state transitivity nor answers the general embedding question.

A useful test is the square-bit spectator construction attributed to Nistal in the F12 catalogue \cite{nistal}. In the model as recorded there, the joint base is the convex hull of $s\otimes t\otimes R$, where $s,t$ are square-bit states and $R$ is a two-qubit state. Every extreme point belongs to this compact generating set. For a score on $s$ and a score on the second qubit, the joint expectation therefore factors on every pure state, including those with entangled $R$. This verifies the failure of our covariance condition directly from the stated base, independently of any nonembedding claim or choice of reversible group.

\appendix
\section{A common product metric}\label{metric}
Theorem~14 of \cite{qr3} constructs compatible metrics for words
of several types under pure-state transitivity, with additional
length and test bounds. Here we need only one type, but for
the full normalized filter groups and without transitivity on
higher powers. The finite conditioning step is related to
K\"onig and Renner \cite{kr18}. We give the estimate needed
here to retain a determinant bound while imposing all group
identities. The positive matrices are auxiliary Gram matrices.

Apply the lemma with $F=V_A$, $\Delta_j=\Omega_{A^j}$ and
$G_j=K_{A^j}$. Indeed a normalized filter and its inverse preserve
the compact base. These actions form a compact group, since
limits within the base automorphisms retain both maps in the
closed cones. Placement holds for the inverses too. Section~1.1
supplies spanning product coordinates and the probability bounds.
Rescaling the resulting form to make the dual unit have norm one
preserves all the identities. Restriction then gives the metric
on the fixed spaces used in Section~2.

\begin{lemma}[A product metric without transitivity on higher powers]\label{lem:metric36}
Let $\Delta_j$ be compact normalized bases on $F^{\otimes j}$ and $G_j$ compact matrix groups. Suppose that the groups preserve the bases, contain slot permutations and are closed under placement. Assume that products of one-slot normalized states belong to the bases and products of a spanning family of one-slot test outcomes take values in $[0,1]$ on them. There is a real positive definite form $Q$ on $F$ such that
\[
          g^{\mathsf T}Q^{\otimes j}g=Q^{\otimes j}
                    \qquad(j\ge1,\ g\in G_j).
\]
\end{lemma}
\begin{proof}
\emph{A uniform lower bound before conditioning.}
Put $d=\dim F$. The case $d=1$ is immediate from normalization.
In real coordinates choose invertible $S,T$ whose columns and
rows are respectively a basis of normalized preparations and
a basis of test outcomes. Each entry of $T^{\otimes n}gS^{\otimes n}$
lies in $[0,1]$, so its operator norm is at most $d^n$. Applying
this also to $g^{-1}$ gives $\|g\|,\|g^{-1}\|\le C^n$ for
$C=\max(1,d\|T^{-1}\|\|S^{-1}\|)$. Set
\[
 A_n=\int_{G_n}g^{\mathsf T}g\,dg,\qquad
 \rho_n=A_n/\Tr A_n,\qquad c=(dC^4)^{-1}.
\]
Right invariance of Haar measure gives $g^{\mathsf T}\rho_ng=\rho_n$.
The bounds $A_n\succeq C^{-2n}I$ and $\Tr A_n\le d^nC^{2n}$
give $\rho_n\succeq c^n I$. No product metric has yet been used.

\emph{Keeping one alternating block visible.}
Take $n=2dN$ and a real unit volume $w\in\bigwedge^d\C^d$.
Set $E=ww^*$ and $p_j=\Tr[\rho_n(E^{\otimes j}\otimes I)]$
for $0\le j\le N$. Since $p_0=1$ and $p_N\ge c^{2dN}$,
some $j<N$ satisfies
\[
                   p_{j+1}/p_j\ge\alpha:=c^{2d}.
\]
Take the matrix element on $w^{\otimes j}$ and divide by $p_j$.
Keep $2m$ of the remaining slots, tracing out at most one, so
$m\to\infty$. Write $\sigma$ for the resulting trace-one
positive matrix. Its first $d$ slots have volume expectation
at least $\alpha$. It is permutation invariant and invariant by
congruence under every placed group on the retained slots.
Indeed these actions are identity on the conditioned and discarded
slots. The placements preserve the entire matrix equality before
these two contractions. We do not assume partial trace is
invariant under a change of metric on discarded slots.

\emph{Predicting a fixed marginal from half the slots.}
Choose a real basis $B_1,\ldots,B_{d^2}$ of Hermitian matrices,
positive definite and summing to $I$, by translating a small
centered simplex in the traceless hyperplane by $I/d^2$.
Use the auxiliary exchangeable law
$\Pr(i_1,\ldots,i_{2m})=\Tr[\sigma(B_{i_1}\otimes\cdots\otimes B_{i_{2m}})]$.
Let $X,Y$ be the frequency vectors of its two halves. For a
first-half word $s$ with product matrix $B_s$, put
\[
 \sigma_s=\frac{\Tr_{1,\ldots,m}[\sigma(B_s\otimes I)]}
                 {\Tr[\sigma(B_s\otimes I)]}.
\]
This is positive by moving a square root of $B_s$ to either
side under the partial trace. Write $R_l(s)$ for its first
$l$-slot marginal and $B(s)=R_1(s)$. Every $R_l(s)$ is
invariant by congruence under $G_l$ and gives the conditional
probabilities on the indicated slots. Only the auxiliary law is
conditioned. Its probabilities need not describe physical tests.

For each fixed $l$ we claim
\[
 \mathbb E_s\|R_l(s)-B(s)^{\otimes l}\|_1\longrightarrow0,
\]
where $\|\cdot\|_1$ is trace norm. In fact for each coordinate
$i$, exchangeability gives
$\mathbb E(X_i-Y_i)^2=2(p_i'-q_i')/m\le 2/m$, where $p_i'$
is its one-site probability and $q_i'$ the probability of $i$
at two distinct sites. Given $s$ and the second counts, the
second word is uniform with those counts. Sampling $l$ indices
without replacement instead of independently changes a word
probability by at most $\binom l2/m$. Replacing each $Y_i$ by
$X_i$ in a product costs at most the sum of the entry differences.
The probability of $i$ under $B(s)$ is $\mathbb E(Y_i\mid s)$.
Thus, by the same replacement bound and conditional Jensen, the
expected absolute discrepancy on any word is at most
\[
                 \binom l2/m+2l\sqrt{2/m}.
\]
The tensor products of the $B_i$ form a basis for Hermitian
matrices at fixed $l$, proving the claim by norm equivalence.

\emph{One full-rank limit for all lengths.}
Averaging the conditional $R_d(s)$ gives the original marginal
on those slots, whose volume expectation is at least $\alpha$.
Since $w^*B^{\otimes d}w=\det B$, the estimate at $l=d$ gives
$\mathbb E_s\det B(s)\ge\alpha-o(1)$. The determinant is in
$[0,1]$, so for large $m$ the event $\det B(s)\ge\alpha/2$
has probability at least $\alpha/4$. For each integer $k$ choose
$m\ge k$ sufficiently large that the sum of the expected errors
for $1\le l\le k$ is less than $\alpha/(4k)$. Some $s$ then
meets the determinant bound with total error at most $1/k$.
Take a convergent subsequence of these one-site matrices as
$k\to\infty$. The limit $B$ is Hermitian positive definite.
For each fixed $l$, the corresponding $R_l(s)$ converge to
$B^{\otimes l}$. They satisfy all the congruences at that length
simultaneously, hence so does the limit.

\emph{Descent to a real form.}
As the actions are real, $\overline B$ satisfies the same
congruences. For positive definite $X,Y$ define $X\#Y$ by
$DX^{-1}D=Y$, $D>0$. Conjugating by $X^{-1/2}$ gives a unique
positive square root. Inversion of the equation gives symmetry,
and substitution gives covariance under invertible congruences
and compatibility with tensor products. Thus $Q=B\#\overline B$
is fixed by conjugation and
\[
 g^{\mathsf T}Q^{\otimes l}g
  =(g^*B^{\otimes l}g)\#(g^*\overline B^{\otimes l}g)=Q^{\otimes l}.
\]
This obtains a real metric without assuming a real product-mixture
representation or taking real parts across a tensor power.

\end{proof}

\section{From a finite action to a product row}\label{app:product}
We work in the finite action of Section~\ref{sec:interact}, assuming $\dim F>1$ and the covariance hypothesis. We need only the projected groups, the compact bases with their preparation and test operations, the product metric and the spanning orbit $\mathcal B_0$. In particular, we do not use the contradiction obtained by lifting repeated labels in Section~2. Throughout Appendices~\ref{app:product}--\ref{sec:contraction-orbit}, $n$ counts grouped letters. A padded translate of a row is its pullback by a group element after tensoring with as many unit rows as desired. A product row is a simple tensor over the indicated positions. A nonconstant complex row lies outside the complex span of the unit.

The activation and growth arguments adapt
\cite[Theorem~15 and Lemma~17]{qr3}. Here covariance gives
activation on the two original positions without an auxiliary type.
The entropy and commutation arguments below correspond to
\cite[Theorems~18--20]{qr3}. The framework of
\cite[Secs.~5--8]{qr3} includes transitive polytopes on higher
powers. Here only the initial one-position projected base is
known to be a polytope. We use a spanning orbit of extreme
points at higher lengths. In place of the primitive-group and
sign argument in \cite[Sec.~8]{qr3}, Appendices~\ref{sec:cubic25}
and~\ref{sec:contraction-orbit} count invariants and compress
responses. We do not need to decide whether the earlier group
argument can also be adapted.
\begin{lemma}[Activation on the original system]\label{act}
For each nonconstant complex row $f$ on $F$ some $(f\otimes u)g$, $g\in\Gamma_2$, is outside $F_{\C}^*\otimes u+u\otimes F_{\C}^*$.
\end{lemma}
\begin{proof}
Take a nonconstant real or imaginary part. If all its translates were additive, choose a real basis of their span containing that initial row padded by $u$. Its coordinate map is of the form $z\mapsto Bz_1+Cz_2$, with $B$ nonconstant, and is equivariant for an invertible action. Its image of $\Delta_2$ is $B\Delta_1+C\Delta_1$ since all product marginals occur. An extreme point is reached at a product of vertices by convexity. Thus the whole orbit $\mathcal B_0$ has extreme images, forcing $Bz_1$ to be extreme in $B\Delta_1$ on it. Conditioning on the opposite side cannot change $Bz_1$. Any nonconstant coordinate of $B$ has zero covariance with every opposite row by spanning, a contradiction.
\end{proof}

\begin{theorem}[A product direction]\label{prod}
There is a nonconstant complex row on $F$ all of whose padded translates split into original one-position factors.
\end{theorem}
We prove this by grouping two positions. Denote one grouped system by $X$, set $F_X=F\otimes F$, $d=\dim F_X$, $m=m_0\otimes m_0$, $u_X=m^*$ and $G_j=\Gamma_{2j}$. These indexed groups are the projected groups in this appendix, distinct from the filter groups in the main text. Write $F_{X^j}=F_X^{\otimes j}$, $\Delta^0_{X^j}=\Delta_{2j}$. The one-letter orbit $\mathcal B_0$ spans, so averaging over $G_1$ gives $P=mu_X$ (in the appendices $P$ denotes this mean projection). Independent copies make $m^{\otimes j}$ the only fixed direction at every length.

Suppose no nonconstant complex row on $X$ has only product padded translates across grouped letters. We will obtain incompatible lower and upper bounds on a single orbit. All statements up to the end of Appendix~\ref{sec:contraction-orbit} are conditional on this supposition.

\paragraph{Additive rows.}
A nonzero real centered row cannot have all its translates additive, meaning sums of one-position rows padded by units. Otherwise among such unit-norm rows minimize the width on $\Delta_X^0$, a positive minimum by compactness and spanning. Every centered summand of any translate has the same additive property by acting on its position with fresh units and contracting the others at $m$. Widths add because arbitrary products attain simultaneous extrema. Norm squares add by orthogonality. If the minimum is $b$ and the summands are $f_i$, then $b\ge b\sum_i\|f_i\|$ whereas $\sum_i\|f_i\|^2=1$. Thus only one survives in every translate, contradicting the product exclusion. Taking real or imaginary parts excludes complex additive rows too.

For comparison, the additive exclusion also gives isolation at the mean. Let $\mathcal Z$ consist of the projective classes of nonzero complex matrices $T$ with $[T^{\otimes j},G_j]=0$ for all $j$. Then $[P]$ is isolated. Normalize a hypothetical approaching sequence to fix $m$, possible since each matrix commutes with $P$. A limiting normalized secant $L$ has $Lm=u_XL=0$. Differentiation gives commuting sums of placements of $L$ with $P$ elsewhere. Their row spaces contain every row of $L$ padded by units, by contracting remaining outputs with $u_X$, and consist of additive rows. This contradicts the exclusion for $L\ne0$.

\begin{lemma}[Growth of padded orbits]\label{grow}
Every nonconstant complex one-letter row has at least $\exp(c n\log n)$ distinct padded translates at length $n$ for all sufficiently large $n$, for some $c>0$.
\end{lemma}
\begin{proof}
In this proof alone write $E$ for the projected single-letter row space, of real dimension $d$, with basis $e_0=u_X,e_1,\ldots,e_{d-1}$ and dual coordinates $x_i$. A placement of a single input row with unit padding followed by a reversible action is an injection
$J:E\longrightarrow E^{\otimes k}$. Choose the $e_i$ for $i>0$ to vanish at the invariant mean. Take the ideal generated by the two-by-two minors of all one-slot flattenings of $Jz$ for all $J$. Its complex zero set is precisely $\C e_0$. By Hilbert's Nullstellensatz \cite[Theorem~12.15]{null20} some positive power of each $x_i$, $i>0$, belongs to the ideal. Fix finitely many maps $J_j$ sufficient for these memberships, include the identity, and denote their output lengths by $k_j$. Choose $q>d$, $q\ge4$, larger than the sum of the exponents used. Every monomial of degree $q$ in $x_1,\ldots,x_{d-1}$ is then a sum of the chosen minors times homogeneous polynomials of degree $q-2$.

Suppose a symmetric tensor $B\in E^{\otimes q}$ has the property that each $J_j^{\otimes q}B$, viewed as $q$ rows of $k_j$ slots, is invariant under permuting the $q$ slots within any one column independently. Then every coefficient of $B$ with all indices nonzero vanishes. Indeed contract two rows of $J_j^{\otimes q}B$ against two coordinate functionals, and subtract the contraction obtained by interchanging their indices in one column. The difference is zero and implements the corresponding minor on two copies. Any remaining $q-2$ linear functionals can be pulled back from the output since $J_j$ is injective. Symmetry makes these contractions the usual pairing of homogeneous polynomials with symmetric tensors. The ideal membership just proved gives the claim.

\emph{A large subgroup of a permutation group.}
For fixed $q$ and $\eta>0$ sufficiently small, a subgroup $H\le S_t$ of index at most $(t!)^\eta$ contains the alternating group supported on some $q$ positions, for all sufficiently large $t$. To see this, put $s=\lfloor t/q\rfloor$. For an $s$-set $A$, the subgroup $H\cap S_A$ of permutations supported on $A$ has index at most $(t!)^\eta$ in $S_A$. It fixes at most $2\eta t$ points of $A$ in common for large $t$. Otherwise its index is at least the product of the first $\lceil 2\eta t\rceil$ factors of $s!$, exceeding $(t!)^\eta$ when $\eta<1/(4q)$. Choose $q-1$ such sets meeting pairwise in just one common point $i$, and relabel uniformly at random. Conditional on each set, $i$ is uniform there, so the union bound gives a choice where all the corresponding subgroups move $i$, taking $\eta<1/(4q^2)$. Choose one such mover $h_j$ per set. Their pairwise commutators are three-cycles on $i,h_j i,h_l i$. They generate the alternating group on the $q$ indicated points, since every three-cycle away from $i$ is a product of two three-cycles through $i$.

\emph{Many independently permutable slots.}
A nonconstant real one-letter row has some pullback with a nonzero coefficient involving at least two nonzero indices. Otherwise centring this row would contradict the additive exclusion. Each such nonzero coefficient is a linear functional of the input row annihilating the unit. Their nonvanishing sets cover the real projective space of rows modulo the unit, so a finite subcover gives a uniform bound $K\ge1$ on the necessary fresh slots. Starting from one fixed nonconstant row $f$, after at most $t-1$ steps we can obtain a pullback $F$ on at most $1+K(t-1)$ slots with at least one nonzero coefficient having at least $t$ nonzero indices. At each step retain one of its nonzero-index positions and fix all other indices at the chosen coefficient. The resulting one-letter row is nonconstant. Applying the indicated action to that position and fresh slots increases the number of simultaneous nonzero indices by at least one. Fixing the other indices commutes with this action, so no coefficient from a different slice enters the calculation.

Mark $t$ of these positions. For each $j$ apply $J_j$ to all marked positions independently, leaving the other positions untouched. All resulting rows $F_j$ belong, after padding, to the orbit of $f\otimes u_X^{\otimes(n-1)}$ whenever $n\ge (K+\max_j k_j)t$. Write $P_n$ for this orbit size. For every $j$ and every one of its $k_j$ columns, the subgroup of $S_t$ whose permutations of that column alone fix $F_j$ has index at most $P_n$. Their intersection has index at most $P_n^{\sum_j k_j}$.

All column stabilizers here are pulled back to the same abstract
$S_t$ by the original marking. They need not stabilize a single
common output tensor. Each column action is realized on the padded
register by slot permutations, so orbit--stabilizer applies before
the intersection is taken.
If this last bound were at most $(t!)^\eta$, all these column actions would contain the same alternating group on $q$ marked positions. Invariance there implies full symmetry in each column, since the difference from an odd translate would be alternating in $q>d$ slots and therefore zero. Fix all positions of $F$ outside these $q$ at the original chosen coefficient. This gives a symmetric tensor $B$ by the identity map in our list. Its transformed versions have the required column symmetries, since one can contract the other transformed rows using left inverses of the $J_j$. Yet $B$ has a nonzero coefficient with all $q$ indices nonzero, a contradiction.

Set $t=\lfloor n/(K+\max_j k_j)\rfloor$. We have proved
\[
  \log P_n>\frac{\eta\log(t!)}{\sum_j k_j}\ge c n\log n
\]
for some fixed $c>0$ and all sufficiently large $n$, uniformly in the nonconstant row. For a complex row one can count the distinct translates of a nonconstant real or imaginary part, since the ambient action is real.
\end{proof}
\subsection{An entropy maximum for closed contractions}\label{sec:tilt22}
The following argument uses auxiliary Euclidean matrices.
We first construct a projection in a closed cone of contractions.
Its partial traces will supply positivity for the finite group
argument. The same entropy calculation with one extra linear
constraint will later rule out symmetric infinitesimal symmetries. A projected preparation or test is a restriction to the projected system, with the original averaging projections inserted. We use the closed cones generated by these circuits under composition, tensor products and positive combinations. Such maps are positive with arbitrary untouched systems. In the notation $H^{[n]}$ we sum the placements of $H$ with identities on all remaining positions.
In particular, positivity of a projected test below means membership in the closed cone generated by projected physical outcomes. No assumption that every positive functional is available is needed.

For powers $A,B$ of $X$, a positive projected preparation $z$ on $AB$ and a positive projected test $h$ there, write
\[
            T(z,h)=\operatorname{Tr}_B(zh):F_A\to F_A ,
\]
where $zh$ is the outer product and the trace is a matrix partial trace. This is a projected operation. Prepare $z$, apply $h$ to the input and the $B$ side of $z$, and retain the $A$ side. Denote by $\mathcal T_A$ the closed convex cone generated by these maps for arbitrary auxiliary powers $B$, including the trivial power. It is closed under tensor products and reversible conjugations. If $A=A_1A_2$ and $L$ is a projected endomorphism on $A_2$, then
\[
 \operatorname{Tr}_{A_2}\!\left[T(z,h)(I_{A_1}\otimes L)\right]
     =\operatorname{Tr}_{A_2B}\!\left[
            \big((I_{A_1}\otimes L\otimes I_B)z\big)h\right]
       \in\mathcal T_{A_1}
\]
by cyclicity on the contracted positions. The fully contracted scalar is nonnegative. This extends by closure and includes ordinary partial traces at $L=I$. For clarity, at fixed output size the auxiliary dimension can vary between approximants. The displayed contraction is a continuous linear map of the already reduced matrix for fixed $L$, so each approximant can use its own auxiliary. The inclusion passes to a limit in the fixed output cone. We only use this identity with projected operations on the contracted legs. In particular, positivity as a Euclidean matrix alone does not license such a contraction.

We distinguish three positivity conditions. A symmetric
matrix may be positive semidefinite for the Euclidean metric.
An operation must preserve the specified cones with spectators.
Membership in $\mathcal T_A$ additionally provides the contraction
formula above. We will obtain this membership for a projection
by identifying a feasible maximizer, without assuming that
$\mathcal T_A$ is closed under composition.

Call a real subspace $E\subseteq F_X$ admissible if $m\in E$ and $E^{\otimes n}$ is invariant under $G_n$ for every $n\ge1$. Write $Q_E$ for its orthogonal projection. Minimality below is by inclusion among real admissible subspaces of dimension greater than one. Such a space exists by choosing the smallest dimension in this nonempty family, which contains $F_X$. We may work with any minimal member. We never intersect the whole family, since the intersection might reduce to $\R m$. Orthogonality and invariance under inverses imply that $Q_E^{\otimes n}$ commutes with $G_n$. At this point this gives no cone membership for $Q_E$.

\begin{theorem}[An admissible projection is a contraction of circuits]\label{thm:tilt22}
For every minimal $E$, $Q_E\in\mathcal T_X$.
\end{theorem}
\begin{proof}
\emph{Feasible matrices.}
Fix any real admissible $E$ of dimension $r>1$ and put
\[
 \mathcal F_E=\{W\in\mathcal T_X: W=W^{\mathsf T}\succeq0,\quad
  Q_EWQ_E=W,\quad\operatorname{Tr}W=1\}.
\]
The order here is matrix positivity for the auxiliary Euclidean metric. Cone membership is a separate requirement. The set is closed and convex, and trace one bounds the eigenvalues by one, giving compactness. The mean $m$ is interior by averaging a spanning vertex orbit. The unit $u_X$ is interior to the test cone since binary outcomes and their complements span and each pair sums to $u_X$. Express each interior vector as a sum of spanning cone elements by subtracting small multiples of a spanning family and including the remainder. All the outer products together span the full matrix space and sum to $P=mu_X$. Thus $P$ is interior even to the cone of sums of such products with trivial auxiliary. For small $\epsilon>0$,
\[
 W_0=(P+\epsilon Q_E)/(1+\epsilon r)
\]
is interior to that cone and positive definite on $E$. This argument only perturbs $P$ in the ambient matrix space. In particular the perturbation does not require prior realizability of $Q_E$. For each traceless real symmetric $J=Q_EJQ_E$, the two matrices $W_0\pm sJ$ remain feasible for all sufficiently small $s>0$, by this ambient interior and the positive lower eigenvalue on $E$.

\emph{A common maximization argument.}
Maximize $S(W)=-\operatorname{Tr}W\log W$ with $0\log0=0$ on $\mathcal F_E$. The same argument will be needed on its slice $\operatorname{Tr}(WH)=b$, where $H$ is symmetric on $E$, its placement sum commutes with every restricted action and the slice contains a matrix $W_*$ positive definite on $E$. In the unsliced case take $W_*=W_0$. Continuity gives a maximizer. If it has a kernel on $E$, the eigenvalues emerging from zero in $(1-s)W+sW_*$ lie between $s\lambda_{\min}(W_*|_E)$ and $s\|W_*\|$ by the min--max principle. Their entropy gain is at least a positive constant times $s\log(1/s)$, whereas the positive eigenvalues cost at most $O(s)$. Thus all maximizers have full rank on $E$.

Write $W$ for a maximizer. All logarithms below are on the
indicated support. For any feasible $V$ in the same problem,
the segment from $W$ to $V$ gives the one-sided inequality
\[
             -\Tr((V-W)\log W)\le0 .
\]
Indeed the derivative of $\Tr f(W)$ in direction $J$ is
$\Tr(f'(W)J)$ for $f(x)=x\log x$ on the positive spectrum.
This follows first for powers by cyclicity, then by the locally
convergent logarithm series after scalar rescaling. The constant
term in $f'$ drops out by trace normalization.

For $g\in G_n$ let $Y=gW^{\otimes n}g^{\mathsf T}$, let $Y_i$ be its ordinary one-slot reductions and put $\bar Y=n^{-1}\sum_iY_i$. Admissibility gives full support on $E^{\otimes n}$ and the contraction identity gives $Y_i\in\mathcal F_E$. Each reduction is strictly positive on $E$ by summing diagonal quadratic forms in a complementary orthonormal basis. In the sliced problem only the average is required to satisfy the extra constraint, since
\[
 n\operatorname{Tr}(\bar YH)=\operatorname{Tr}(YH^{[n]})
 =\operatorname{Tr}(W^{\otimes n}H^{[n]})=nb .
\]
The placement sum here is on $E^{\otimes n}$. In either
problem $\bar Y$ is an allowed choice of $V$ in the one-sided
inequality. Isospectrality and the tensor logarithm give
\[
 0\le \Tr\!\left[Y(\log Y-\log W^{\otimes n})\right]
     =-n\Tr\!\left[(\bar Y-W)\log W\right]\le0.
\]
For trace-one matrices of full rank on the same support the
left expression is a sum of $a\log(a/b)-a+b$ weighted by
squared overlaps between eigenvectors. It vanishes only when
overlapping eigenvectors have equal eigenvalues, hence the
matrices coincide. Thus $Y=W^{\otimes n}$ at every length.
Only the average of the marginals was used in the slice.

\emph{Recovery of the projection.}
Since $W$ commutes with $G_1$, $Wm=\lambda m$ with $\lambda>0$.
Then $U=W/\lambda$ preserves normalization by symmetry and
preserves the projected cone as an operation. Its powers are
bounded on a spanning compact base, so its spectrum lies in
$[0,1]$. Its $1$-eigenspace $L$ is admissible, because the
$1$-eigenspace of $U^{\otimes n}$ is exactly $L^{\otimes n}$.
If $L=\R m$, full rank on $E$ and $r>1$ give a largest eigenvalue
$\alpha$ strictly between zero and one. In $U^{\otimes n}$ the
$\alpha$-eigenspace consists precisely of sums of placements of
local $\alpha$-eigenvectors padded by $m$. Its invariance for
every $n$ contradicts the additive exclusion applied to the
metric dual of any nonzero such eigenvector. Thus $L=E$ by real
minimality. Since $U$ vanishes on $E^\perp$, we obtain $U=Q_E$
and $W=Q_E/r$, also for every allowed slice. It is feasibility
of $W$ that proves $Q_E\in\mathcal T_X$.
\end{proof}

\paragraph{Contractions on the minimal space.}
For $S:C A\to D A$ a projected operation and $T=T(z,h)$ on $A$, prepare $z$ on $AB$, apply $S$ on $C A$ and test its $A$ output with $B$ using $h$. This gives the projected operation
\[
          R_{ji}=\sum_{a,b}S_{jb,ia}T_{ab}.
\]

In coordinates $T_{ab}=\sum_\beta z_{a\beta}h_{b\beta}$,
so the expression is a contraction of one preparation, one
operation and one test. The map $T\mapsto R$ is linear and
continuous with $S$ fixed. The output operation cone is closed,
even when auxiliary sizes used to approximate $T$ vary. This
proves the assertion for every $T\in\mathcal T_A$. Take $A=X^t$ and $T=Q_E^{\otimes t}$. Insert $Q_E$ on every retained input and output. In a basis adapted to $E$, the indices $a,b$ are then identified and summed over $E^{\otimes t}$. Thus for $H_j=G_j|_{E^{\otimes j}}$, the ordinary matrix partial trace of each $h\in H_{k+t}$ over the final $t$ positions maps $C_k=\R_+\Delta_k^E$ into itself, where
\[
 \Delta_k^E=Q_E^{\otimes k}\Delta^0_{X^k}.
\]
In particular if $h$ is represented by a lift $g$, the completed circuit has matrix
\[
 Q_E^{\otimes k}\Tr_{F_X^{\otimes t}}\!\left[g(I\otimes Q_E^{\otimes t})\right] Q_E^{\otimes k}
\]
on the retained grouped letters. Its restriction to $E^{\otimes k}$ is $\Tr_{E^{\otimes t}}h$ independently of the lift. With no retained positions the same formula yields
$\Tr h\ge0$. This is the pointwise sign of the full character
needed in Theorem~\ref{thm:moment25}. The partial traces supply
cone preservation for Lemmas~\ref{lem:elementaryperm25}
and~\ref{lem:trace-isolation}. These contractions do not require a general physical operation that feeds its output back into its input.

\paragraph{Returning projections to original positions.}
There is an orthogonal projection $Q_0$ on $F$ fixing $m_0$ with $Q_E=Q_0\otimes Q_0$. In fact $Q_E\otimes Q_E$ commutes with exchange of original positions one and three. Expanding $Q_E=\sum c_{ij}L_i\otimes L_j$ in a real matrix basis, the coefficient equations give $c_{ij}c_{kl}=c_{kj}c_{il}$, so $Q_E$ is a simple tensor. Exchange inside a letter and $Q_E m=m$ give identical factors normalized to fix $m_0$. Restriction to $F\otimes m_0$ gives orthogonality and idempotence. The same coefficient proof gives $U|_E=U_0\otimes U_0$ for any orthogonal $U$ on $E$ fixing $m$ and commuting in all tensor powers with $H_j$, now using the original space $F_0=Q_0 F$ in place of $F$.

The projection $Q_0$ is a projected operation by preparing $m_0$ and discarding the second position at $Q_E$, since $(I\otimes u)Q_E(I\otimes m_0)=Q_0$. The local image $\Lambda=Q_0\Delta_1$ is a spanning polytope of dimension $\dim F_0-1\ge1$. Every $\Delta_j^E$ lies inside $\Delta_{2j}$ and is the image by $Q_0^{\otimes 2j}$. Thus an extreme image marginal forces factorization over the corresponding cut by conditioning a lift with spanning opposite tests. This works for any number of original positions. In particular products of extreme points are extreme.

The orbit $\mathcal B=Q_E\mathcal B_0$ contains the products of all vertices of $\Lambda$, by taking pure lifts. Hence it spans and consists of extreme points by equivariance. It has strictly more than $r=\dim E$ points. Indeed products from a basis of vertices of $\Lambda$ supply $r$ independent points. Choose a nonconstant row factoring through $Q_0$ and an opposite nonconstant row on $F$. Covariance on $\mathcal B_0$ implies that some first marginal projects to a nonextreme point of $\Lambda$, since an extreme image would force zero covariance with every opposite row by conditioning. This supplies a further point. In particular $\mathcal B$ contains a minimally dependent list of distinct members of rank at least two. No assertion that $\Delta_1^E$ itself is a polytope is necessary.
\subsection{Finiteness on a minimal real subspace}\label{sec:additive22}

Continue with the real admissible subspaces and projected cones of Theorem~\ref{thm:tilt22}. Fix any minimal real $E$ and write $d=\dim F_X$, $r=\dim E$ and $Q=Q_E$. For $A$ on $E$, commutation of $A^{\otimes n}$ with the restriction of every $g\in G_n$ is equivalent to commutation on the whole space after extending $A$ by zero on $E^\perp$.

\begin{theorem}[No continuous group on the minimal real subspace]\label{thm:additive22}
The group of real invertible $A$ on $E$ fixing $m$ and satisfying the tensor commutation equations on every power is finite and orthogonal. In particular, the only real matrix $H$ on $E$ with $Hm=0$ and $H^{[n]}$ commuting with every restricted $G_n$ is zero.
\end{theorem}

\begin{proof}
\emph{An entropy constraint.}
First let $H$ be real symmetric with $Hm=0$ and $H^{[n]}$ commuting with all restricted actions. Use the sliced maximization in Theorem~\ref{thm:tilt22} for each $b$ attained by a feasible matrix positive definite on $E$. The maximizer is always $Q/r$, so all such $b$ equal $\operatorname{Tr}_E(H)/r$. The point $W_0$ of that proof admits small perturbations of both signs along every traceless symmetric matrix supported on $E$. It follows that $H$ is orthogonal to every such direction and hence scalar. Indeed take $J=H-\Tr_E(H)I_E/r$, extended by zero. Equality of the two slice values for $W_0\pm sJ$ yields $2s\Tr_E(J^2)=0$. Since $Hm=0$, it vanishes.

If a symmetric positive definite solution $A$ fixes $m$, then $\log A$ kills $m$ and $(\log A)^{[n]}=\log(A^{\otimes n})$ commutes with every restricted action by spectral calculus. Thus $A=I_E$. For a general group element, transposition preserves tensor commutation because the actions are orthogonal. Also $A$ commutes with $P|_E$ by averaging $G_1$, so $A^{\mathsf T}m=m$. Applying the positive definite case to $A^{\mathsf T}A$ gives orthogonality.

\emph{A small orthogonal change of the contraction.}
We show that every member sufficiently close to the identity acts as an automorphism of a fixed polytope. Extend it to an orthogonal matrix $U$ acting identically on $E^\perp$. We use commutation of $U^{\otimes n}$ with $G_n$ only on $E^{\otimes n}$. Put
\[
 W_0=(P+\epsilon Q)/(1+\epsilon r),\quad
 \rho=\operatorname{Tr}(W_0P)<1,\qquad D=I+tP .
\]
Choose $\epsilon>0$ small enough that $W_0$ is interior to the cone of sums of projected preparation-test outer products, then choose $t>0$ with $(1+t)\rho<1$. For $U$ sufficiently close to the identity, $UW_0$ lies in this same cone and $DU^{\mathsf T}$ is interior to the projected operation cone, since $P$ is interior and $I$ is an operation. Fix a symmetric neighborhood of the identity in the group on which both inclusions hold, using continuity of the extension by the identity. Its size depends on $\epsilon,t$ and the one-slot cones only. Fix $U$ in it before varying $N$. Define
\[
 M_N=\mathbb E_{g\in G_N}g W_0^{\otimes N}g^{\mathsf T},
 \quad Z_N=\operatorname{Tr}(M_N D^{\otimes N})\ge1,\quad
 Y_N=\frac{(D^{1/2})^{\otimes N}M_N(D^{1/2})^{\otimes N}}{Z_N}.
\]
Both $M_N$ and $Y_N$ are positive semidefinite of trace one with range in $E^{\otimes N}$, since $D$ preserves $E$ and $D^{\otimes N}\succeq I$. No operational interpretation of $D^{1/2}$ is needed. Slot permutations preserve both matrices because $D^{\otimes N}$
commutes with slot permutations. Only $M_N$ is asserted to commute
with $G_N$. Since $W_0$ has range in $E$, restricted commutation
suffices for the identity
\[
 U^{\otimes N} M_N
   =\mathbb E_{g\in G_N} g (UW_0)^{\otimes N}g^{\mathsf T}
\]
and the right side is a sum of projected preparation-test outer products, by independent products and conjugation of preparations and tests. Contracting any slots of $M_N$ by matrix traces against matrices $B_i$ with $B_iU^{\mathsf T}$ projected operations therefore gives a member of $\mathcal T$ on the remaining slots \emph{after} multiplication on the left by $U$ on each remaining slot. Indeed contract $U^{\otimes N}M_N$ against the operations $B_iU^{\mathsf T}$, acting on the preparation before applying the test. In particular complete contractions are nonnegative.

\emph{One empirical law for all fixed lengths.}
We give a direct real moment argument. A permutation-invariant
real positive matrix by itself need not admit a mixture of real
product matrices, even for a consistent family \cite[Sec.~V]{cfs19}.
Here the circuit contractions supply additional tests.

Set $b=d^2$ and take a basis $B_1,\ldots,B_b$ of all real matrices
with sum $D$ and with every $B_iU^{\mathsf T}$ a projected operation.
Indeed perturb $D/b$ by the vertices of a sufficiently small centered
simplex spanning the traceless real hyperplane. The vertices sum
to zero and are affinely independent. Taking traces in a linear
relation shows that its coefficients sum to zero, hence all vanish.
Interiority of $DU^{\mathsf T}$ ensures the operational condition.
The $B_i$ need not be symmetric. They serve as coordinates
for an ordinary probability law. Only $B_iU^{\mathsf T}$ need
belong to the operation cone. The numbers
\[
 p_N(i_1,\ldots,i_N)=Z_N^{-1}
          \Tr[M_N(B_{i_1}\otimes\cdots\otimes B_{i_N})]
\]
are nonnegative by the preceding contraction with
$B_iU^{\mathsf T}$, since $(B_iU^{\mathsf T})U=B_i$.
They sum to one and are symmetric under slot permutations.
They need not form a consistent family as $N$ varies.

Pass to a single weakly convergent subsequence of the empirical
frequency laws on the compact simplex. For a frequency vector $x$
define the unique real matrix $K(x)$ by $\Tr(K(x)B_i)=x_i$,
using the nondegenerate bilinear trace pairing. Let $\nu$ be the
image of the limiting law. Thus $\Tr(KD)=1$. For fixed $j$ write
\begin{equation}\label{eq:additive22}
 L_{j,N}=\frac{\Tr_{j+1,\ldots,N}
 [M_N(I^{\otimes j}\otimes D^{\otimes(N-j)})]}{Z_N}
 \ \longrightarrow\ L_j=\int K^{\otimes j}\,d\nu(K).
\end{equation}
Indeed testing against a product of $j$ basis matrices gives the
probability of that ordered list on distinct sites. The corresponding
empirical monomial has expectation differing by at most
$\binom j2/N$ by coupling the samples. Products of basis matrices
separate all tensors. Weak convergence of the one law gives these
limits for every fixed $j$. The coupling compares sampling
positions with and without replacement conditional on the counts.
A collision among the independent draws is the only possible
failure. No limit at growing $j$ is taken.

\emph{Why the support is symmetric and positive.}
The ordinary $j$-slot reduction of $Y_N$ is
$(D^{1/2})^{\otimes j}L_{j,N}(D^{1/2})^{\otimes j}$ by cyclicity
on the discarded slots. For any real skew-symmetric $A$ put
$C=D^{-1/2}AD^{-1/2}$. The square of $\sum_{i=1}^N C_i$, with
$C_i$ placed at slot $i$, is negative semidefinite. Taking its
trace against $Y_N$ and separating equal and unequal indices gives
\[
 N(N-1)\Tr[L_{2,N}(A\otimes A)]\le N\|C\|_{\rm op}^2.
\]
Consequently $\int[\Tr(KA)]^2\,d\nu(K)\le0$. The integrand is a real
square. A basis of skew-symmetric matrices therefore forces $K=K^{\mathsf T}$
on the support. This is where availability of nonsymmetric test
directions in the empirical law matters.

Put $X_K=D^{1/2}KD^{1/2}$, so $\Tr X_K=1$.
For any real unit vector $v$ let $R_v=I-2vv^{\mathsf T}$.
For every fixed $l\ge1$, testing the $2l$-slot marginal of $Y_N$
against the orthogonal matrix $R_v^{\otimes 2l}$ gives
\[
 \int (1-2v^{\mathsf T}X_Kv)^{2l}\,d\nu(K)\le1 .
\]
Indeed the test has operator norm one and the marginal is positive
semidefinite of trace one. A support point with
$|1-2v^{\mathsf T}X_Kv|>1$ would give a neighborhood of positive
mass where the modulus exceeds $1+\delta$ for some $\delta>0$,
impossible as $l$ increases. Thus $X_K\succeq0$ and $K\succeq0$
throughout the support. Each moment was obtained with $l$ fixed
before taking $N$ to infinity. Also $L_1$ is supported on $E$,
so $\int\Tr((I-Q)K)\,d\nu=0$ and positivity gives $K=QKQ$
on the support.

\emph{Two uses of localization.}
First fix $j$ and $g\in G_j$. Let $\ell(K)$ be one entry of
$[K^{\otimes j},g]$. The limit $L_{2j}$ commutes with the
placement of $g$ on the first $j$ slots, by invariance of $M_N$
and tracing out only the weighted spectators. Hence
\[
    \int [K^{\otimes j},g]\otimes K^{\otimes j}\,d\nu(K)=0 .
\]
Each $\ell$ is a real linear functional of $K^{\otimes j}$.
Taking the indicated entry on the first block and that same
functional on the second gives $\int\ell(K)^2\,d\nu=0$.
Thus all $K^{\otimes j}$ commute on the support. This calculation
is an identity in a real vector space. It requires no cone
membership for signed combinations and no invariance of $Y_N$.

Second, we need only the one-slot membership $UK\in\mathcal T_X$.
For a monomial $f=x_{i_1}\cdots x_{i_a}$ contract the last $a$
slots of $L_{1+a,N}$ with the corresponding $B_i$. Left
multiplication of the result by $U$ gives an element of
$\mathcal T_X$ by contracting $U^{\otimes N}M_N$ against
$B_iU^{\mathsf T}$ and $DU^{\mathsf T}$ on discarded slots.
At fixed $a$ let $N$ tend to infinity. By closedness,
\[
              \int UK f(x(K))\,d\nu(K)\in\mathcal T_X .
\]
This holds for polynomials with nonnegative coefficients.
For any continuous nonnegative function $f$ on the probability
simplex the same conclusion follows using
\[
 f_a(x)=\sum_{|\alpha|=a} f(\alpha/a)
             \frac{a!}{\prod_i\alpha_i!}\prod_i x_i^{\alpha_i}.
\]
Indeed $f_a$ is the expectation of $f$ at multinomial frequencies
with mean $x$ and total variance $(1-\|x\|^2)/a\le1/a$.
Uniform continuity gives uniform convergence. At any support point
$K_0$, choose nonnegative continuous functions supported in
shrinking balls about $x(K_0)$ and positive at the center.
Divide each integral by its positive scalar mass. The coordinates
determine $K$ continuously, so closedness gives $UK_0\in\mathcal T_X$.
These successive limits use first $N$, then the approximation
degree, then the support radius.

\emph{Excluding the mean projection.}
Commutation at one position gives $Km=\lambda m$. The map $UK$
is a nonzero positive projected operation fixing the mean ray
up to $\lambda$, because $Um=m$. Hence $\lambda>0$: if it
annihilated the interior point $m$, positivity on $m\pm s v$
for sufficiently small $s$ and pointedness would force $UKv=0$
for every real $v$. The range of $K$ is real admissible since
$\operatorname{im}(K^{\otimes j})=(\operatorname{im}K)^{\otimes j}$.
Minimality leaves $\R m$ or $E$. In the latter case $K/\lambda$
on $E$ is positive definite and equals the identity by the logarithm
argument. The normalization $\Tr(KD)=1$ therefore leaves only
$P/(1+t)$ and $Q/(r+t)$.

We show that the first candidate has zero weight. The largest
eigenvalue of $W_0$ is $\rho=(1+\epsilon)/(1+\epsilon r)$.
Orthogonal averaging and $Z_N\ge1$ give
$\|Y_N\|_{\rm op}\le[(1+t)\rho]^N=\gamma^N$ with $\gamma<1$.
In the auxiliary product test $P,I-P$ on $Y_N$, let $S_N$
count occurrences of $I-P$. For $0<z<1$,
\[
 \mathbb E z^{S_N}
  =\Tr\!\left[Y_N(P+z(I-P))^{\otimes N}\right]
  \le [\gamma(1+z(d-1))]^N .
\]
Choose $z$ small enough that the bracket is below one, then
$\eta>0$ small enough that multiplying the bracket by $z^{-\eta}$
still gives a number below one. On $S_N\le\eta N$ we have
$z^{S_N}\ge z^{\eta N}$, hence $\Pr(S_N/N\le\eta)\to0$.
For each fixed $j$, the same sampling bound as above gives
\[
 \lim_N\mathbb E(S_N/N)^j
   =\int[\Tr(X_K(I-P))]^j\,d\nu(K)
\]
along the selected subsequence, since
$\Tr(X_K(I-P))=\Tr(K(I-P))$. Polynomial approximation on
$[0,1]$ gives the limit for continuous functions. A nonnegative
continuous function equal to one at zero and vanishing on
$[\eta,1]$ rules out mass at the first candidate. The second
candidate therefore lies in the support and $UQ\in\mathcal T_X$
by positive scaling.

Apply the argument separately to $U^{\mathsf T}$. Thus $U$ acts bijectively on $\Delta_1^E$ since $Q$ preserves normalization and its image is fixed by $Q$. As above $U|_E=U_0\otimes U_0$. Taking first marginals shows that $U_0$ preserves $\Lambda$ in both directions. A spanning polytope admits only finitely many linear automorphisms, by permutation of its vertices. Hence the identity is isolated in the closed subgroup of the orthogonal group under consideration. Compactness gives finiteness. Any proposed real infinitesimal generator exponentiates to a path in this finite group and therefore vanishes.
\end{proof}

\section{Large irreducible representations and a permutation obstruction}\label{app:algebra}
\paragraph{Polynomial pairing.}
Let $W$ be a complex letter space and $L_j$ a family of groups on $W^{\otimes j}$ admitting permutations and placement. In the polynomial ring on $W$ take the homogeneous ideal generated by all entries of $(g-I)w^{\otimes j}$, $g\in L_j$. Its degree-$n$ part has annihilator
\begin{equation}\label{eq:center21}
 \{z\in \operatorname{Sym}^n W: gz=z\ \text{for all }g\in L_n\}
\end{equation}
under the pairing in which $w^{\otimes n}$ is evaluation at $w$. Indeed the degree-$n$ equations give one inclusion. Products of lower-degree equations with arbitrary forms test a placed group element on the first positions and a functional on the rest, proving the reverse. Slot permutations already force symmetry. For $W=\operatorname{End}(V)$ with conjugation action this gives exactly the commutant on $V^{\otimes n}$ under regrouping. We also use it for simultaneous actions on any fixed number of copies.
\subsection{A finite list of large irreducible representations}\label{sec:detpadding22}

Take a minimal \emph{real} admissible $E$ of dimension $r>1$, as in Theorem~\ref{thm:additive22}. Write $V'=E\otimes_{\R}\C$, and $H_n$ for the image of $G_n$ on $(V')^{\otimes n}$. Consider the group
\[
 K=\{A\in\operatorname{GL}(V'):Am=m,\
       [A^{\otimes j},H_j]=0\ \text{for every }j\ge1\}.
\]
We impose no minimality on the complexification. In particular, singular complex solutions of the commutation equations may have nonzero value on the mean.

\begin{theorem}[A finite decomposition outside an exponentially small fraction]\label{thm:detpadding22}
The group $K$ is finite and unitary. For all sufficiently large $n$ there is a $K\times H_n$-invariant subspace of $(V')^{\otimes n}$ of the form
\[
       \bigoplus_{S\in\operatorname{Irr}(K)} S\otimes Y_{n,S},
 \qquad
       \dim Y_{n,S}=\frac{\dim S}{|K|}r^n+O(\eta^n),\qquad \eta<r .
\]
The $Y_{n,S}$ are pairwise inequivalent complex irreducibles of $H_n$ with multiplicity exactly $\dim S$ in the full representation.
\end{theorem}
\begin{proof}
\emph{Finiteness and the local equations.}
Write $P=mm^*$ and work in a real orthonormal basis. The linear
system
\[
 Bm=0,\qquad [B^{[j]},h]=0\quad(j\ge1,\ h\in H_j)
\]
has only the zero complex solution. Indeed its coefficients are
real, so Theorem~\ref{thm:additive22} applies to both parts.
We use this splitting only for the linear system.

First take $A\in K$. Averaging at length one gives $AP=PA$,
so $A^*m=m$ and $A^*\in K$ by unitarity of the actions.
For $D=A^*A$, the Hermitian matrix $\log D$ kills $m$ and
$(\log D)^{[j]}=\log(D^{\otimes j})$ commutes with $H_j$ by
functional calculus. Thus $D=I$. Now $K$ is closed in the unitary
group. If infinitely many members approached $I$, a subsequential
limit of their normalized differences from $I$ would be a unit
solution of the linear system. Compactness and translation therefore
give finiteness.

For the polynomial argument we also need absence of multiplicities.
Adjoin $y$ with $y\det A=1$ to the equations defining $K$.
The tangent at $(I,1)$ is zero by the linear system and the
additional equation $\dot y=-\Tr B$. Left translation by a member
of $K$ preserves the defining ideal, since multiplication on the
left multiplies the tensor commutators by the corresponding tensor
power and rescales $y$ by the inverse determinant. Thus the tangent
vanishes at every point. In each local ring the maximal ideal
equals its square and hence vanishes by finite generation (apply
the determinant trick to a generating column). These local rings
are fields. The coordinate algebra is reduced, since a nonzero
nilpotent would survive at a maximal ideal containing its
annihilator. Here the equations at all lengths generate a single
ideal in a polynomial ring in $r^2+1$ variables, and the maximal
ideals correspond to complex points.

\emph{Removing all singular solutions.}
Let $J$ be the homogeneous ideal of commutator entries as in \eqref{eq:center21} for $V',H_j$. Write $I_K$ for the homogeneous ideal of the union of the lines through the matrices in $K$. There is an integer $L\ge1$ with
\begin{equation}\label{eq:detpadding22}
                          (\det)^L I_K\subseteq J .
\end{equation}
Indeed the equations at one slot imply commutation with the mean projection by averaging. In the quotient after inverting the determinant the scalar $x=m^* A m$ is a unit since the matrix is block diagonal along the mean line. The substitution $A=xA'$ identifies this localized quotient with the affine algebra of $K$ tensored with $\C[x,x^{-1}]$, by homogeneity. The latter algebra is reduced. Thus every homogeneous form vanishing on $K$ is zero in the localized quotient. For each homogeneous generator $p_i$ of $I_K$ localization gives $(\det)^{L_i}p_i\in J$. Take $L=\max(1,\max_i L_i)$ once, independently of tensor length. This proves \eqref{eq:detpadding22} in the ideal itself, as required for the linear pairing. A set-theoretic description of the nonsingular zeros alone would only control the radical. In particular no classification of the singular solutions over $\C$ is required. The extra Laurent coordinate $x$ records scaling, and $x^{-1}$ exists already after inverting $\det A=x\det(A|_{m^\perp})$ in the block diagonal quotient.

\emph{Alternating tensors in the extra positions.}
Let $w$ be a unit vector spanning $\bigwedge^r V'\subset(V')^{\otimes r}$. For $n=j+rL$ restrict a member of the commutant of $H_n$ to
\[
            (V')^{\otimes j}\otimes w^{\otimes L}.
\]
This subspace is invariant under the commutant because the projection is a product of antisymmetrizers in the slot permutation algebra. For a commutant member $B$ let $B_w$ be this restriction in the coordinates of the first $j$ slots. Under the polynomial pairing, for every degree-$j$ form $p$,
\[
 \langle p,B_w\rangle_{\rm alg}
    =\langle (\det)^L p,B\rangle_{\rm alg}.
\]
Here the pairing is bilinear. Evaluation on $A^{\otimes n}$ gives the identity since $A^{\otimes r}w=(\det A)w$. Such powers span the symmetric tensors by polarization and $B$ is symmetric by commutation with permutations. Thus $B_w$ pairs to zero with $(I_K)_j$ by \eqref{eq:center21} and \eqref{eq:detpadding22}. In the pairing of \eqref{eq:center21}, evaluation of a degree-$j$ form at $A$ is represented by $A^{\otimes j}$. Since $(I_K)_j$ is exactly the common kernel of these evaluations for $A\in K$, its annihilator is $\lin_\C\{A^{\otimes j}:A\in K\}$. The restricted matrix lies in this span. Conversely the restrictions of $A^{\otimes n}$ are $(\det A)^L A^{\otimes j}$, giving the full span. If $B_w=\sum_A c_A A^{\otimes j}$, use $\sum_A c_A(\det A)^{-L}A^{\otimes n}$ on the full tensor power. This inverse factor is legitimate only for the invertible representatives in $K$.

Let $D_n$ be the sum of these subspaces over placements. The same linear combination of group matrices $A^{\otimes n}$ which gives the restriction on one placement works on all, by slot permutations. Its agreement with the commutant member persists on the $H_n$-span $Z_n$ of $D_n$ by commutation. The codimension of $Z_n$ is $O(\eta_0^n)$ for some $\eta_0<r$. Indeed partition the first $r\lfloor n/r\rfloor$ positions into disjoint $r$-tuples. On each choose an orthonormal basis beginning with $w$. All basis tensors with at least $L$ occurrences of $w$ belong to $D_n$, and the number of remaining tensors is at most
\[
           r^{r-1}\sum_{i<L}\binom{\lfloor n/r\rfloor}{i}
                            (r^r-1)^{\lfloor n/r\rfloor-i}.
\]
Two further properties of these spaces will be used. For $t\ge rL$ and $b\ge0$,
\[
 Z_t\perp m^{\otimes t},\qquad Z_t\otimes(V')^{\otimes b}\subseteq Z_{t+b}.
\]
The first follows from alternation since $r>1$ and $H_t$ fixes the mean. For the second, arbitrary tensors may be appended to each placement in $D_t$, and the original $H_t$ actions are available on the same $t$ slots at length $t+b$.

\emph{The two actions on the retained space.}
The $K$ action preserves $D_n$ because each volume line carries
the determinant. By commutation it also preserves $Z_n$. Hence
the preceding agreement shows that the full commutant of $H_n$
preserves $Z_n$ and restricts there to exactly the span of $K$.
In the other direction, every intertwiner of $Z_n$ extends by
zero on $Z_n^\perp$ because $H_n$ acts unitarily. Thus the
restricted algebra is the entire commutant on $Z_n$.

 In the decomposition into irreducible $H_n$ types the commutant acts independently by full matrix algebras on the multiplicity spaces. Hence $Z_n$ consists of whole isotypic components, whose multiplicity spaces are inequivalent irreducibles of $K$. Indeed on each retained component $U\otimes M_U$ the two commuting algebras generate $\operatorname{End}(U\otimes M_U)$. The $K$ span supplies all of $\operatorname{End}(M_U)$ independently for every retained $U$. Equivalent $K$ actions on two different multiplicity spaces would tie their matrices together, contradicting this independence. Conversely all types $S$ of $K$ occur there for large $n$. Indeed if $\chi_S$ is the character of $S$, its multiplicity in the full tensor power is
\[
 \frac1{|K|}\sum_{A\in K}\overline{\chi_S(A)}(\operatorname{Tr} A)^n
 =\frac{\dim S}{|K|}r^n+O(\eta_1^n),\qquad \eta_1<r .
\]
Unitarity implies $|\operatorname{Tr} A|<r$ unless $A$ is scalar, and $Am=m$ excludes all scalars except $I$. Restricting to $Z_n$ loses at most $O(\eta_0^n)$ copies. Thus every $S$ occurs for large $n$, paired with a unique irreducible $Y_{n,S}$ whose dimension equals the retained multiplicity of $S$. As the entire $H_n$-isotypic component was retained, $Y_{n,S}$ has multiplicity exactly $\dim S$ in the full space.

\emph{Inputs for the moment count.}
Choose $w$ real. Both $D_n$ and $Z_n$ are invariant under the
specified conjugation, so the character of $Z_n$ is real even
when individual irreducibles occur in conjugate pairs. There
are only finitely many $S$, hence every retained constituent has
dimension at least $r^n/(2|K|)$ once $n$ is large enough. Finally
write $L_0$ for the present determinant exponent. For $L\ge L_0$
a test prescribing $L$ disjoint volumes on a copy still lies in
$D_n$ on that copy, since one may keep just $L_0$ prescriptions
and allow arbitrary vectors elsewhere. This inclusion uses the
original $Z_n$ throughout Theorem~\ref{thm:moment25}.

\end{proof}
\subsection{A commuting algebra on the minimal real space}
\label{sec:elementaryperm25}

Write $V=V'=E\otimes_{\R}\C$. All row exclusions and the lower bound of Lemma~\ref{grow} transfer here by extending rows along $Q_E$, since the powers of that projection commute with all $G_n$. An extended pullback is exactly the original pullback composed with the tensor power of this surjective projection.
Use the product metric with mean $m$ of norm one, so the unit
row is $m^*$.  Write $V_n=V^{\otimes n}$, $m_n=m^{\otimes n}$
and let $H_n$ be the induced group on $V_n$.  Admissibility of
a subspace containing $m$ means invariance of its tensor powers
under $H_n$ for every $n\ge1$.  Real minimality leaves only
$\C m$ and $V$ among such subspaces stable under complex conjugation.
We use the following inputs. In these appendices $n$ is the number of grouped letters, independent of the dimension symbol in the main text.
\begin{enumerate}
\item The $H_n$ are finite real orthogonal groups with fixed spaces
$\C m_n$.  They contain the slot permutations and all placements
of smaller groups.  For every nonconstant one-letter complex row,
some pullback after unit padding fails to be a product and some
pullback fails to be a sum of one-position rows padded by units.
For each such row the size of its padded orbit at length $n$ is at
least $\exp(c n\log n)$ for some $c>0$ and all large $n$.
\item Write $\Delta_n^E$ for the image of the projected base under
$Q_E^{\otimes n}$.  For $1\le a<n$ the ordinary matrix partial trace
of every $g\in H_n$ over the last $n-a$ positions preserves the cone
over $\Delta_a^E$.

\item Here $r=\dim_{\C}V>1$. The normalized bases $\Delta_i^E$ span the indicated real forms, admit products and marginals and are preserved by $H_i$. The set $\mathcal B\subseteq\Delta_1^E$ is a spanning orbit of extreme points with more than $r$ members. An extreme marginal forces factorization. At each length $i$ the orbit of a power of a member contains $\mathcal B^i$ interpreted as products, since all one-letter actions can be placed independently. This orbit spans and consists of extreme points.
\end{enumerate}
\begin{lemma}[No commuting algebra preserved in tensor powers]
\label{lem:elementaryperm25}
Under the preceding inputs, including real minimality, if a commutative unital adjoint-closed
complex matrix algebra $\mathcal A$ on $V$ has
$\mathcal A^{\otimes n}$ normalized by $H_n$ at every length, then
$\mathcal A=\C I$.
\end{lemma}
\begin{proof}
This adapts the permutation argument of \cite[Lemma~21]{qr3}. The proof first turns a putative algebra into a permutation representation. On each fixed prefix, averaging partial traces over a prescribed
coset gives the desired permutation up to a multiple of a single
orthogonal projection. A rank comparison on dependent configurations then rules it out.

\emph{A rank observation.} Suppose a list of positive
semidefinite matrices summing to the identity includes a positive
multiple of the mean projection $P$, and each member is proportional
to $P$ or annihilates the mean. Suppose the groups permute the
products of the list at each length. Choose a nonzero member
annihilating the mean of least positive rank $b$, and pad with the
multiple of $P$. For $b=1$ every image has a product line as range.
For $b>1$ there can be exactly one factor of rank $b$ and the rest
are proportional to $P$. In either case the dual row of any nonzero
vector in the chosen range has only product pullbacks, a contradiction.
Here the chosen vector is orthogonal to the mean, and any vector
in a product subspace with at most one factor of dimension greater
than one is a simple tensor.  The argument applies to any complex
image of dimension greater than one with the same row obstruction.

\emph{An alphabet from the active projections.}
The minimal projections of $\mathcal A$ are orthogonal, and their
products are permuted. Call a projection active if it does not kill
$m$. Products are active precisely when all factors are active.
The active projections form a single orbit at length one, since each
orbit sum applied to $m$ gives a nonzero invariant vector and these
vectors are mutually orthogonal.

If there is only one active projection $R$, its range is admissible.
For a nontrivial algebra this range is proper and its intersection
with its complex conjugate is $\C m$ by real minimality. Indeed
intersections are admissible by taking tensor powers in a basis
adapted to both subspaces. In the algebra generated by $\mathcal A$
and $\overline{\mathcal A}$ the powers of $R\overline R R$ converge
to $P$. This projection is central since $m$ is a common eigenvector
of the self-adjoint generators. Both algebras are normalized in tensor powers since the actions
are real. Their one-slot placements generate each tensor power of
the joint algebra. Thus the generated algebra is normalized
in tensor powers, so its center is also normalized in tensor powers
(the center of a tensor product of finite dimensional adjoint-closed
matrix algebras is the tensor product of the centers). The minimal
central projections now give the impossible list above.

Otherwise partition the active indices into the smallest number
$d>1$ of cells for which every product partition is preserved by
the groups on active words. Denote the alphabet of cells by $D$,
the induced groups by $J_n$ and the sums of projections in the cells
by $Q_i$, $i\in D$. These sums need not exhaust the identity.
Their products transform by $J_n$. The vectors
\[
                v_i=\sqrt d\,Q_i m
\]
are orthonormal by transitivity, and $m=d^{-1/2}\sum_i v_i$.
The isometry $T:\C^D\to V$, $T e_i=v_i$, intertwines the permutation
actions in all tensor powers. Their mean projection is $P_D$, the
all-ones matrix divided by $d$. For a row $f$ on the alphabet extend it by $fT^*$.
At every length each extended translate equals the alphabet
translate followed by $(T^*)^{\otimes n}$, by the intertwining
and unitarity. This map on rows is injective since $T^*$ is onto,
and it preserves both products and additive sums. Thus both
exclusions and the orbit lower bound pass to the alphabet. In particular
\[
                       \log |J_n|\ge c' n^2\log n
\]
for large $n$, by summing the logarithms of the orbit--stabilizer
bounds at successive lengths for one padded nonconstant row,
whose stabilizer contains a copy of $J_{n-1}$.

\emph{Two elementary matrix tests.}
Suppose $B\ne0$ is real, positive semidefinite, entrywise
nonnegative and commutes in tensor powers with $J_n$. It has
constant positive diagonal and constant positive row sum by
transitivity. The connected components of its support graph
give a preserved product partition at every length, because the
loops permit moving one coordinate at a time. If disconnected,
minimality forces singleton components, so $B$ is scalar.
Otherwise normalize the row sum to one. The top eigenvalue is
one and simple by connectedness and the maximum principle.
Any largest remaining positive eigenvalue $\lambda<1$ would have
as its eigenspace in $B^{\otimes n}$ precisely the sum of the
one-position $\lambda$-spaces padded by the mean. This contradicts
the additive exclusion for any nonzero row dual to such a local
eigenvector. Hence the normalized matrix is $P_D$.

Nor can the sums of placements of a nonempty loopless undirected
graph's adjacency matrix, padded by identities, be invariant at
all lengths. Its graph is regular by transitivity, so the same
holds for the Laplacian sums $L^{[n]}$. Then
$\exp(-t L^{[n]})=(\exp(-tL))^{\otimes n}$ commutes with $J_n$
for $t>0$. The local exponential is positive definite and
entrywise nonnegative by the adjacency power series. It is
nonscalar because the graph has an edge, contrary to the first
test.

\emph{Relations on several words.}
Put
\[
 C=\{c\in\operatorname{Sym}(D):c^{\otimes n}g=g c^{\otimes n}
                        \text{ for every }n,\ g\in J_n\}.
\]
Here $c^{\otimes n}$ acts letter by letter and is also denoted by
$c$ on words. The action of $C$ on $D$ is free by transitivity of
$J_1$. Call $R\subseteq D^k$ invariant if arrays of $k$ words
with every column in $R$ retain that property when the same
$g\in J_n$ acts on each row, for every $n$. Projections to fewer
coordinates are invariant, by choosing lifts column by column.
We claim that every nonempty invariant relation is specified by
equations $x_a=c x_b$ with $a\ne b$ and $c\in C$, including the
empty system.  For $k=1$ this follows by transitivity.

For one coordinate against the rest take the incidence matrix
$M_{i,x}=\mathbf1_R(i,x)$. Invariance makes $M^{\otimes n}$
an intertwiner for the action on one word and the simultaneous
action on the other words. Thus $MM^{\mathsf T}$ passes the first
matrix test. Its rows being Gram products, the two possibilities
mean that distinct rows of $M$ have disjoint supports or all rows
coincide. Consequently nonempty fibers in this coordinate are
singletons or all of $D$, uniformly. In arity two, transitivity on
each projection therefore gives either the full relation or the
graph of a permutation in $C$.

Proceed by induction on $k$. A link in any proper projection permits
deleting its determined coordinate and then restoring it. A full
fiber coordinate can also be deleted. The only remaining case,
for $k\ge3$, has full proper projections and every missing entry
determined uniquely by the others. Write its last entry as
$F(x_1,\dots,x_{k-1})$. Fix the arguments after the first two
to constants, obtaining a binary quasigroup operation $*$,
bijective in either argument with the other fixed.
Its coordinatewise operation on $D^n$ is generated by at most
$1+\log_2(d^n)$ elements. Indeed each nonempty closed subset is
itself a quasigroup by finiteness, and adjoining an outside element
at least doubles its size since its translate of the old subset is
disjoint from that subset. Every $g\in J_n$ is determined by its
values on these generators and on the $k-3$ fixed constant words.
The relation computes $g(x*y)$ from $gx,gy$ and the images of those
constant words, using $F$ coordinatewise. This gives
$\log|J_n|=O_k(n^2)$, a contradiction. This proves the claim.

\emph{Multiplicative weights.}
Suppose a nowhere zero complex function $W$ on $D^k$ has product
over columns invariant on every array. It factors as a product of
one-variable functions. Indeed in one variable take the ratio of
the functions obtained by fixing the other entries in two different
ways. Pad those contexts by identical remaining columns, leaving the
variable row arbitrary. The ratio of the two products is the chosen
one-variable ratio padded by units. Applying the same gate to all
rows shows that the ratio after pullback by its inverse is a product
of one-variable ratios. The contexts are fixed independently of the variable row, so this
holds for every length and gate. The product exclusion makes every such
ratio constant, so the function separates in that variable.
Repeating gives the factorization. Each factor $f$ has
$f^{\otimes n}$ spanning an eigenline for $J_n$, since the rows
can be varied independently.

Fix $a_0\in D$ and let $\mathcal F$ consist of all such nowhere
zero eigenline functions normalized by $f(a_0)=1$. They form a
finite abelian group under multiplication, since at length one
the character determines the function by transitivity. Write
$\lambda(a)=(f(a))_{f\in\mathcal F}$. Its image $A$ is a finite
group under coordinatewise multiplication, as it is the image
of $J_1$ by the characters evaluated at $a_0$. Put
$\lambda_n(x)=\prod_i\lambda(x_i)$. Each gate translates
$\lambda_n$ by one common group element. Each value has
$d^n/|A|$ preimages by the one-slot action.

\emph{The alphabet spans the real space after complexification.}
The matrix $T^*\overline T$ has invariant products of entries on
two words, since the actions on $V$ are real, and its row and
column sums are one. Its support is an invariant relation.
Its row sums ensure nonempty support. For full support the weight
factorization and the sums force
$T^*\overline T=P_D$. Otherwise it is a permutation matrix,
so the range of $T$ equals its conjugate. Real minimality then
gives $T\C^D=V$.

We exclude the full-support case. For
$B_{ijk}=\langle v_j,\overline{Q_i}v_k\rangle$, using the
Hermitian product linear in the second variable, the products
over columns are invariant for the simultaneous actions on three
words, by equivariance of the products of $\overline{Q_i}$ and
of the vectors. We have
$\sum_k B_{ijk}=\langle v_j,\overline v_i\rangle=1/d$
and by Hermitian symmetry
$\sum_j B_{ijk}=1/d$. Thus no link involving $i$ is possible in
the support. A link between $j,k$ must be equality by positivity
and the existence of a positive diagonal entry in each nonzero
positive semidefinite matrix, since $C$ acts freely. This would give $T^*\overline{Q_i}T=I/d$ for all $i$.
But $\sum_i\overline{Q_i}v_i$ is invariant under $H_1$ and
equals $m/\sqrt d$ by uniqueness of the fixed line and
$\langle m,\overline{Q_i}v_i\rangle=d^{-3/2}$.
Applying $\overline{Q_i}$ gives
$\overline{Q_i}v_i=\overline v_i/d$, of norm $1/d$ instead
of $1/\sqrt d$.

Hence the support is full. Weight factorization and the sums
give $T^*\overline{Q_i}T=P_D/d$. Compress the original minimal
projections of $\overline{\mathcal A}$ by $T$. Each active one
is proportional to $P_D$ by positivity and domination by its cell
sum. The others annihilate the mean. Products of these compressed
matrices are permuted under conjugation by any $h\in J_n$, by choosing a lift in $H_n$ and
using the intertwining. This contradicts the rank observation.
We have therefore proved that $T$ is onto.

\emph{An orbit assertion at each fixed arity.}
Let $J_n^0$ be the kernel of the translation of $A$ above.
For every fixed $k$ and all sufficiently large $n$, any two ordered
$k$-tuples of words in pairwise distinct $C$-orbits with matching
individual $\lambda_n$ values are related by $J_n^0$.
Here $C$ acts on each word by the same letter permutation on every
slot.  The threshold is uniform over tuples at each fixed $k$.
We first connect arrays in which every column occurs sufficiently
often, then show how to reach such arrays.

First take the column alphabet $\Omega=D^k$. The count vector of
an array gives the multiplicity of each column. Let $\Lambda$ be
the subgroup of the zero-sum lattice $L\subseteq\mathbb Z^\Omega$
generated by all changes of count vector under simultaneous gates,
of every length. A character $L/\Lambda\to\C^\times$ amounts to
an invariant nowhere zero weight modulo constants. In fact fix
$z_0\in\Omega$ and evaluate the character on $e_z-e_{z_0}$ for
the weight at $z$. The factorization just proved makes the character
group finite and shows that every character takes value one on
the difference of counts in our two arrays. The structure theorem
for finitely generated abelian groups therefore gives
$N L\subseteq\Lambda$ for some $N\ge1$ and puts the difference
itself in $\Lambda$.

There is a threshold $b$ such that counts with all entries at least
$b$ and difference in $\Lambda$ can be connected by gates. To see
this, choose a representative in $\Lambda$ for every class of $\Lambda/(N L)$. For each of these and each transfer $N(e_z-e_w)$ fix a
finite sequence of generating changes with that sum, reversing gates
for negative signs. Each such sequence can be carried out from any
counts sufficiently large in every coordinate, since each move only
uses a prescribed finite multiset of columns, with permutations to
place it. Take one common threshold for all these sequences. First
make the representative change for the required difference, increasing
the initial threshold $b$ to cover its possible losses. Then transfer
$N$ at a time from coordinates above the target to those below.
At the endpoints of each such transfer every coordinate stays above
the common threshold. Finally reorder columns as desired.

We show how to reach the required threshold from any tuple as
in the assertion. An unequal pair of letters can be made to differ
in at least two places by adjoining identical extra letters in the
two rows and applying a gate. Otherwise join by an edge each unequal
pair for which this is impossible. A pair of words equal except for
one such edge must be sent to words differing at exactly one edge
of the same graph. They cannot coincide by invertibility, and if
the new edge could be spread, composition on that position with
fresh positions would spread the original edge. Thus the sums of
the placed adjacency matrices are invariant, contrary to the
loopless graph test. The same argument increases violations of a
link $x_a=c x_b$ by acting on one violation and fresh columns
satisfying the link, since $c$ commutes with the gates. In these
fresh columns arbitrary desired equal letters, after correcting
by $c$, can first be arranged by the transitive $J_1$.

Here is a finite construction of a threshold uniform over the arrays.
Call a set of column types separating if for each possible link it
contains a violation. For any such set its closure under taking
individual output columns of gates on lists from the set is a
nonempty invariant relation, hence the whole alphabet $\Omega$.
Indeed each output column belongs to the closure, and the inverse
gate gives the reverse inclusion. Every generated column has a
finite construction from the set with repetitions. Realize the
inputs to each step on disjoint positions and keep unused outputs
idle. Thus there is an integer $R\ge1$ such that $R$ copies of
each type in any nonempty separating set suffice to produce at
least $b$ of every type. Take the maximum input requirement over
the finitely many sets, making separate constructions for all
requested copies. This uses no copying operation on an array.

Let $q$ be the number of candidate links, $H=|\Omega|$, and put
$B=HR+q$. By the spreading argument choose a uniform bound $s$
on the number of fresh columns per spread. At length
\[
                 n\ \ge\ H\big(R+qBs\big)
\]
choose a column $z$ with at least $R+qBs$ occurrences. Reserve
these occurrences. Links violated by $z$ need no work. Process
each other link once. At its turn there is still a violation,
since the action is invertible and commutes with $C$ on words.
It lies outside the reserve. Starting with this violation, use
at most $B$ spreads, drawing fresh columns only from the reserve,
until there are at least $B$ violations outside the unused reserve.
For the next spread use one newly produced violation, leaving the
others alone. Each used fresh column is retired from the reserve
even if it returns to type $z$.

A later stage touches at most one position outside the reserve
as it stood at the start of that stage. Thus at least $B-q=HR$
of the violations just produced survive to the end. Some violating
type then occurs at least $R$ times. The untouched copies of $z$
cover all links skipped earlier and ensure nonemptiness even for
$q=0$. Hence the types of multiplicity at least $R$ separate, as
required. All positions used were already present in the word.

Apply this procedure to both arrays. The two resulting count
vectors still differ by an element of $\Lambda$, since each
individual change belongs to $\Lambda$. Connect them by the
large-count argument and invert the second preparation. Intermediate
gates may translate the labels, but the composite has zero translation
by equality of the initial and final labels on any one row. This
proves the fixed-arity assertion without enlarging the register.

\paragraph{An exact average on a fixed prefix.}
Fix $a\ge1$, $p=d^a$, $h=|C|$ and a permutation $\tau$ of $D^a$
which preserves $\lambda_a$ and commutes with $C$. We show that
it induces a base automorphism. For each $b\ge1$ choose $n>a$
large enough for the orbit assertion at arities $bp$ and $bp+1$
and for $N=d^{n-a}-bh>0$. Take $b$ suffixes $s_j$ from distinct
$C$-orbits, possible by freeness. Prescribe
\[
 g(x,s_j)=(\tau x,s_j)\qquad(x\in D^a,\ 1\le j\le b).
\]
The inputs are in distinct $C$-orbits because no nonidentity
element fixes a nonempty suffix. The same holds for the outputs,
and corresponding labels agree. Thus the solution set in $J_n^0$
is nonempty. On every suffix $cs_j$ the action is forced to be
$\tau$ as well, since $c\tau=\tau c$. These complete suffix
fibers contribute $bh\,\tau$ to the unnormalized partial trace.

Take the uniform average on the solution set. For each remaining
input $(x,t)$ its image is uniform among remaining words of its
label. In fact each allowed image extends the prescription by
one pair, feasible at arity $bp+1$. For each extension the
solution count is the order of the pointwise stabilizer of the
same extended input list in $J_n^0$. The unused words are exactly
all prefixes over the $N$ unused suffixes, for both inputs and
outputs. At \emph{each} such suffix $s$ the label constraint
$\lambda_a(y)\lambda_{n-a}(s)=\lambda_n(x,t)$ permits $p/|A|$
prefixes $y$. Thus the denominator is exactly $Np/|A|$,
regardless of how $C$ acts on labels. At $s=t$ the admissible
prefixes have $\lambda_a(y)=\lambda_a(x)$. Summing over $t$
therefore gives
\[
 \mathbb E_g\,\Tr_{\rm suffix}g=bh\,\tau+P_\lambda,\qquad
 (P_\lambda)_{yx}=\frac{|A|}{p}\,
       \mathbf1_{\{\lambda_a(y)=\lambda_a(x)\}} .
\]
$P_\lambda$ is the orthogonal projection onto functions constant on
the prefix label fibers. Consequently the average divided by
$bh$ differs from $\tau$ in operator norm by exactly $1/(bh)$.
No independence of the images is needed.

Lift each solution to $H_n$. Since $T$ is onto, changing basis by
$T$ cancels on the discarded positions under partial trace and
leaves only conjugation on the prefix. Each trace preserves the
transported real cone by hypothesis, and so does every positive
average. With $a$ fixed let $b$ tend to infinity, choosing $n$
anew after $b$ each time. Closedness gives cone preservation by
$\tau$, without subtracting a positive map. The spanning cone
also ensures reality on the transported real form. The permutation
fixes the unit row, and the same reasoning for $\tau^{-1}$ gives
the claimed base automorphism.

\emph{The rank contradiction at one prefix length.} The following argument only needs this base automorphism. It need not lie in $J_a$.
Use coordinates $d^{-1/2}T^*$ on $V$, so the unit is summation.
Fix $i$ with $2^i>|C|$ and put $a=i+j$, with
$j$ fixed so that $d^j>|A|$. Choose distinct $v,w\in D^j$ of
equal $\lambda_j$ and any $u\in D^i$. Swap $(cu,cv)$ with
$(cu,cw)$ for each $c\in C$ and fix every other word.
These transpositions are disjoint and their product commutes with
$C$. It preserves $\lambda_a$. Indeed for $f\in\mathcal F$,
$f\circ c$ is again an eigenline function, up to normalization,
since $c$ commutes letterwise with all gates. Thus
$\lambda_j(cv)=\lambda_j(cw)$. The resulting $\tau$ fixes the
entire first marginal and has $\operatorname{rank}(I-\tau)=|C|$.

For each vertex $x$ on the first $i$ positions, factorization
at a vertex marginal gives
$\tau(x\otimes y)=x\otimes U_x y$ on products with any second
state. Here $U_x$ is the second marginal map after insertion of
$x$, so the equation holds on the complex span. On a minimally
linearly dependent list of distinct vertices all $U_x$ agree.
Indeed apply $\tau$ to the unique dependence tensored by any $y$
and evaluate the second factor on an arbitrary row. Uniqueness
and the nonzero coefficients imply equality of the evaluated maps.

 Choose a minimal dependence among the more than $r$ spanning points of $\mathcal B$. Its rank is at least two since distinct normalized vectors cannot be proportional. Its $i$-fold product configuration lies in the spanning orbit just described, and its span has dimension at least $2^i$. Transport the entire configuration by one element of $H_i$ so that it includes a point with $U_x\ne I$. Such a point exists in that orbit since products span and $\tau\ne I$. A dependence varying just one entry with the rest fixed remains minimal, both under nonzero tensor padding and under the invertible transport. Changing one entry at a time therefore forces all the $U_x$ in the transported configuration to agree. Tensor its span with a fixed $y$ with $U_xy\ne y$. On this space $I-\tau$ is injective, contradicting its rank $|C|<2^i$.
All suffix limits above are taken at this one fixed value of $a$.
\end{proof}

\section{Invariant moments and the matrix representation}\label{sec:cubic25}
Let $Z_n$ be the sum of entire isotypic components constructed in Theorem~\ref{thm:detpadding22}. Its codimension is $O(\eta^n)$ for $\eta<r$, and every constituent in it has dimension at least $cr^n$ for a common $c>0$ at large $n$. In addition $\chi_n(g)=\Tr_{V_n}g\ge0$ by complete contraction and its group average is one by the fixed line. These facts will force a nontrivial algebra.

\paragraph{Two elementary observations.}
A positive definite matrix commuting in tensor powers is scalar. It preserves the mean line, so division by its eigenvalue there puts it in the finite unitary group $K$. Also, for a unital trace-preserving completely positive map $D$ on full matrices, Schwarz gives $D(X)^*D(X)\le D(X^*X)$, hence Hilbert--Schmidt contraction. If $X$ is fixed, equality follows by trace, also for $X^*$. Expanding the defect at $X+tY$ for complex $t$ then gives $D(XY)=XD(Y)$ and $D(YX)=D(Y)X$. Thus the fixed space is a unital $*$-algebra. When $D$ is positive semidefinite as a Hilbert--Schmidt operator, the fixed space of its tensor power is exactly the tensor power of this algebra, by the products of eigenvalues in $[0,1]$.
\subsection{Higher moments force a proper algebra}\label{sec:moment25}
\begin{theorem}[A proper matrix algebra normalized on every power]\label{thm:moment25}
Continue with the real orthogonal groups and row exclusions of Section~\ref{sec:elementaryperm25}, the spanning orbit $\mathcal B$, the finite $K$ and large components of Theorem~\ref{thm:detpadding22}, and $\chi_n\ge0$ with mean one. Then there is a unital complex $*$-subalgebra $\mathcal D$ with
\[
   \C I\subsetneq\mathcal D\subsetneq\operatorname{End}(V),
   \qquad g\mathcal D^{\otimes n}g^*=\mathcal D^{\otimes n}
                         \quad(n\ge1,\ g\in H_n).
\]
\end{theorem}
\noindent The proof concludes after the moment count below.

Throughout the proof, including Lemma~\ref{lem:matchmoment25},
suppose for contradiction that there is no such algebra. For fixed $k$ we shall count the invariants on $k$ copies with the first $k-1$ copies in $Z_n$. Leaving the last copy unrestricted supplies the nonnegative character $\chi_n$ in the moment comparison. We first classify the local tensors, then show that they account for the exact dimension for large $n$.

The next observation will be useful twice. There is no nonzero space $L$ of traceless matrices on $V$ for which the sum of the one-position placements of $L$ with identities elsewhere is invariant under conjugation by $H_n$ for every $n$. Indeed one may add adjoints and complex conjugates, since the groups are real. Evaluating the conjugates on $m_n$ excludes a component orthogonal to $m$ in $Am$ for each $A\in L$ by the additive obstruction. Thus the unital $*$-algebra generated by the enlarged $L$ preserves the mean line, is nonscalar and proper, and its tensor powers are normalized. This contradicts the assumption. We call this the one-position obstruction in what follows. More explicitly, for a placed $A$ and $g\in H_n$,
\[
 g(Am\otimes m^{\otimes(n-1)})=(g A_1 g^*)m_n ,
 \qquad A_1=A\otimes I^{\otimes(n-1)} .
\]
The right side belongs to the additive vector space. Metric duality and inversion convert this to the excluded row property whenever $Am\notin\C m$. The algebra generated by placements is exactly the tensor power of the local unital algebra, since products of placements on distinct slots realize elementary tensors.

\paragraph{Two-position reductions.}
We call the $k$ factors of $V^{\otimes k}$ positions and the $n$
factors of each $V_n$ slots.  For $k\ge1$ consider a nonzero tensor $T\in V^{\otimes k}$, normalized to length one. Regroup its $n$th power into $k$ copies of $V_n$ as before, denoting it by $T^{\boxtimes n}$. For now suppose only that its line is invariant at every size,
\begin{equation}\label{eq:relmoment25}
   g^{\otimes k}T^{\boxtimes n}=\mu_n(g)T^{\boxtimes n}
     \qquad(g\in H_n),
\end{equation}
where $\mu_n$ is a linear character. A position is called full when its one-position reduced density matrix is invertible. The reduced matrix at a full position equals $I/r$ since its tensor powers commute with $H_n$, by the positivity and finiteness argument above.

Take the two-position reduced density $C$ at a full position and any other position, in that order. Write $\rho=\Tr_1 C$ on its support $B\subseteq V$, $s=\dim B$. Thus $\Tr_2 C=I/r$. The space $B^{\otimes n}$ is invariant under every $g\in H_n$, which commutes with $\rho^{\otimes n}$ there. On ordinary complex matrices define
\[
 \begin{split}
  \mathcal E(A)&=\rho^{-1/2}\Tr_1[(A^{\mathsf T}\otimes I)C]\rho^{-1/2},
       \qquad A\in\operatorname{End}(V),\\
  \mathcal E^\sharp(D)&=r\mathcal E^\dagger(\rho^{1/2}D\rho^{1/2}),
       \qquad D\in\operatorname{End}(B).
 \end{split}
\]
All inverse powers act on the support. The transpose uses the original real coordinates. The Choi matrix of $\mathcal E$ is the congruence of $C$ by $I\otimes\rho^{-1/2}$, so $\mathcal E$ is completely positive. Both maps are unital and completely positive, using
$\Tr(\rho\mathcal E(A))=\Tr(A)/r$ and the ordinary Hilbert--Schmidt adjoint $\mathcal E^\dagger$. The second map is the adjoint for the inner products $\Tr(A^*A')/r$ on the input and $\Tr(D^*\rho^{1/2}D'\rho^{1/2})$ on the output. In particular
\[
             \mathcal F=\mathcal E^\sharp\mathcal E
\]
is self-adjoint and positive semidefinite on Hilbert--Schmidt space.
It is unital, hence trace preserving by self-adjointness. Explicitly, $\mathcal E^\dagger(\rho)=I/r$ and the sandwich weight is positive definite as a form on $\operatorname{End}(B)$, since its squared norm on $D$ is $\|\rho^{1/4}D\rho^{1/4}\|_{\rm HS}^2$. No nonsingularity on $B^\perp$ is used. Its tensor powers commute with conjugation by $H_n$. Indeed $C^{\boxtimes n}$ is invariant under simultaneous conjugation on the two copies by \eqref{eq:relmoment25}. The input action is real, and multiplication by the powers of $\rho$ commutes with the output action. This proves equivariance of $\mathcal E^{\otimes n}$, then of the weighted adjoint by unitarity in both inner products. In fact with $h=g|_{B^{\otimes n}}$ and $C_n=C^{\boxtimes n}$ one has
\[
 (g^*\otimes I)C_n(g\otimes I)=(I\otimes h)C_n(I\otimes h^*).
\]
The partial trace formula and $(gAg^*)^{\mathsf T}=gA^{\mathsf T}g^*$ therefore give $\mathcal E^{\otimes n}(gAg^*)=h\mathcal E^{\otimes n}(A)h^*$. Reality is needed on the input, even if $B$ has no chosen real basis.

By the contraction and equality argument above, applied to $\mathcal F$, its spectrum lies in $[0,1]$ and its fixed space is a unital $*$-algebra normalized in every tensor power. Indeed equality in the Hilbert--Schmidt contraction for this positive semidefinite operator is equivalent to being fixed. If the fixed space consists of scalars, let $\lambda$ be the largest positive eigenvalue strictly below one, if any. In $\mathcal F^{\otimes n}$ a product of eigenvalues can equal $\lambda$ only with one factor $\lambda$ and all others one. Its eigenspace would therefore be the invariant sum of the placements of the $\lambda$-eigenspace padded by identities, contradicting the one-position obstruction. Thus in this case $\mathcal F(A)=\Tr(A)I/r$. The adjoint formula shows that $\mathcal E$ kills all traceless matrices, so
\[
                              C=(I/r)\otimes\rho .
\]
The only other possible fixed space is the entire algebra. Then $\mathcal E^\sharp\mathcal E=\id$, so $s=r$ by dimension and the maps are mutually inverse. The Schwarz inequalities for these two unital maps give equality for every matrix by applying the inverse to the first inequality and using the second. Polarization gives multiplicativity. A unital $*$-isomorphism of full matrix algebras is unitary conjugation, so its Choi matrix has rank one. Hence $C$ is pure, and $T$ splits off this pair. Both reduced matrices are $I/r$, so the pair is a unitary matrix up to normalization in the two-position tensor coordinates.

The next lemma is internal to this contradiction argument. It uses
the two-position calculation above under the negation of the
conclusion of Theorem~\ref{thm:moment25}. The invariant count
following the lemma will discharge that negation.
\begin{lemma}[Matchings when at most one position is unrestricted]\label{lem:matchmoment25}
Assume that no algebra as in Theorem~\ref{thm:moment25} exists.
Suppose \eqref{eq:relmoment25} holds at all lengths and the first
$k-1$ positions are full. If $k$ is even, $T$ is a product across a perfect matching of the positions, each pair given by a unitary matrix up to scale. If $k$ is odd, the first $k-1$ positions have this form and the last is a single vector. Each factor has invariant line in the sense of \eqref{eq:relmoment25}.
\end{lemma}
\begin{proof}
Induct on $k$, the assertion being immediate at one position. Whenever a pair splits off as above, the remaining tensor satisfies the same condition, since the actions preserve the distinct positions and a simple tensor determines its factor lines. Apply induction to the remainder, with the empty product allowed. If the removed pair uses the last position, the remainder has only full positions. When nonempty it cannot have an odd number of positions, by induction and $r>1$. Otherwise the original last position remains last in the induction. A rank-one last reduction likewise splits off a singleton. In that case all remaining positions are full, so by induction their number must be even, as a singleton has rank one and $r>1$.

It remains to consider a last rank at least two with no split
pair. Every two-position reduction is then a product. At arity
two this contradicts purity. Otherwise contract one full position
$i$ against $m$. The resulting tensor has squared norm $1/r$,
retains the invariant-line property since $m_n$ is fixed, and
after normalization retains every remaining one-position reduction.
Indeed conditioning a product reduction at $i$ multiplies the
other marginal by $1/r$ before normalization. By induction the
remaining positions must be perfectly matched, since all have
rank at least two.

Take any resulting pair $a,b$ and write $\xi$ for its unit pair
vector. Both positions have full rank, so their original joint
reduction was $I/r^2$. Complete $m$ at position $i$ to an
orthonormal basis. Summing the unnormalized pair reductions
from all these contractions recovers that original reduction.
Every summand is positive, including the one from $m$. Thus
\[
                 r^{-1}\xi\xi^*\ \le\ r^{-2}I .
\]
Evaluation on $\xi$ contradicts $r>1$. This excludes the last
case without any compatibility assumption on different matchings.
\end{proof}

\paragraph{Characters carried by a pair.}
Let $\mathcal X$ be the group of unitary matrices $X$ modulo phase for which
\[
          g X^{\otimes n} g^*=\lambda_n(g) X^{\otimes n}
                   \qquad(g\in H_n,\ n\ge1)
\]
for some sequence of linear characters. The map to character sequences is a homomorphism with kernel identified with $K$ of Theorem~\ref{thm:detpadding22}, since a commuting unitary preserves the mean line and has a unique representative fixing $m$. Every occurring character sequence is carried by the powers of $Xm$. The orbit $\mathcal B$ spans $V$ over $\C$. Thus a one-dimensional character occurs with multiplicity at most one, since on its isotypic component a single orbit spans at most a line. In particular the character at size one determines the line $\C Xm$ and hence the whole sequence. The image group is finite since only finitely many characters
occur on $V$.  In particular $\mathcal X$ is finite. Put
\[
                       t=|\mathcal X|/|K| .
\]
An invariant tensor as in Lemma~\ref{lem:matchmoment25}, now with all $\mu_n=1$, is specified up to scale by its matching and by the lines of its factors. Order each pair by increasing position. The matrix of the pair belongs projectively to $\mathcal X$ since the groups are real. For $k=2l$ the product of the $l$ character sequences must be trivial, giving $|K|^l t^{l-1}$ choices per matching. For $k=2l+1$ the character of the last singleton is determined by the pairs and always occurs by applying a representative of the inverse product to $m$. There are $|K|^l t^l$ choices per matching. These counts are exact. In the even case one can choose the first
$l-1$ pairs freely and the final one in a prescribed coset of $K$.
In the odd case multiplicity one determines the singleton line.
Paired densities distinguish the matchings, and for each fixed
matching the product tensor determines the individual factor lines.

In particular the number $s_k$ of exact lines on this open set is
\[
 s_{2l}=(2l-1)!!\,|K|^l t^{l-1},\qquad
 s_{2l+1}=(2l-1)!!\,|K|^l t^l\qquad(l\ge1).
\]
This counts points only. The next steps rule out extra contributions
from infinitesimal variations and from the deficient-rank locus.
\paragraph{The linearized equations at the matching tensors.}
Write $J_k$ for the homogeneous ideal of the exact invariance equations
\[
          g^{\otimes k}T^{\boxtimes n}-T^{\boxtimes n}=0
                       \qquad(n\ge1,\ g\in H_n).
\]
We need the equations as an ideal, including multiplicities. For $k\ge2$ every matching point just counted has zero projective tangent. In fact a representative $S$ of a tangent direction at $T$ must satisfy
\[
 (g^{\otimes k}-I)\sum_{i=1}^{n}
   \operatorname{regroup}\big(T^{\otimes(i-1)}\otimes S\otimes T^{\otimes(n-i)}\big)=0
 \qquad(g\in H_n).
\]
We show that $S\in\C T$.

Group the tensor positions into blocks, one block for each matched pair and one for the singleton if present. In each block split its space as the factor line plus its orthogonal complement. Split a proposed tangent vector according to the set of blocks where it uses the complement. These pieces satisfy the linearized equations separately. Indeed the derivative on the $n$th power inserts the tangent vector into one of $n$ slots and sums over the slot. On each block separately the factor line raised to the $n$th power is invariant, as is its orthogonal complement. Projecting each block to one of these two spaces therefore separates the pieces of the derivative for the different sets of blocks. The empty set gives just the radial direction.

In an active pair with matrix $X$, identify a matrix $A$ with $AX^*$. The factor line becomes the identity line and its complement becomes the traceless space. At size $n$ this identification intertwines the action with
conjugation times the character of $X^{\otimes n}$.  Indeed, writing
$X_n=X^{\otimes n}$ and using reality of $g$,
$(gAg^{\mathsf T})X_n^*=\lambda_n(g)g(AX_n^*)g^*$. For a piece supported on just this pair the derivative consequently gives a sum of placements of one traceless matrix commuting with every group, since the block characters cancel. Write this matrix as $B$. Commutation at size one gives $Bm=\alpha m$. Then $D=B-\alpha I$ kills $m$ and $D^{[n]}=B^{[n]}-n\alpha I$ commutes at every size. The real and imaginary parts of $D$ vanish by Theorem~\ref{thm:additive22}, and $\Tr B=0$ gives $\alpha=0$. A piece supported only on the singleton is zero by the character multiplicity at size one. In detail, the inactive pairs contribute the inverse singleton character, so the putative singleton variation must have the original singleton character while being orthogonal to its unique line. For a single active pair, the vanishing of $D$ can equivalently be read from $\exp(tD)\in K$ for all real $t$, by exponentiating the placement sums and using finiteness. This argument uses only the sum of placements, not invariance of each placement.

For a nonzero piece with two or more active blocks choose any active pair. Take the linear span $L$ of its matrix slices on this pair, after the identification above. It is a nonzero space of traceless matrices. At every size $n$ the slice space of the derivative on this whole pair of copies is precisely the sum of the individual placements of $L$ with identities on the other slots. Inclusion follows from the sum over the insertion slot. For the reverse inclusion contract the remaining blocks at every slot except a prescribed one against their base factor vectors. Any summand with its insertion elsewhere vanishes because there is another active block orthogonal to its base factor. Arbitrary contractions at the prescribed slot now recover all the required slices. Invariance of the derivative makes this slice space invariant under conjugation, since a scalar character does not affect a linear space. This contradicts the one-position obstruction and proves the tangent claim.

\paragraph{Why the matching count gives the exact dimension.}
Fix $k\ge2$. Use the polynomial ring in the entries of $T\in V^{\otimes k}$. Let $I$ be the homogeneous vanishing ideal of the finite union of the matching lines, and $F$ the ideal generated by all products of one maximal flattening minor for each of the first $k-1$ positions. For some $L\ge1$ one has
\begin{equation}\label{eq:momentideal25}
                              F^L I\subseteq J_k .
\end{equation}
First invert any one of the specified products of minors. The only solutions there are on the matching lines by Lemma~\ref{lem:matchmoment25}. The quotient by $J_k$ on this open set is reduced. Indeed on a chart with one tensor coordinate nonzero, divide the tensor by this coordinate and adjoin the coordinate itself as a free invertible scalar, using homogeneity. On the normalized slice the local rings at solutions are fields by the zero tangent just proved and the local argument of Theorem~\ref{thm:detpadding22}. The charts cover every solution of the localized equations. More explicitly, at a line representative $T_i$ choose a coordinate row $x$ nonzero there. The tangent of the slice $x=1$ is the intersection of the radial tangent with $\ker x$, hence zero. Its local maximal ideal has zero quotient by its square and vanishes by the finite-generator argument above. Restoring the invertible scale gives a reduced chart, possibly localized further at the chosen product of minors. If the open set is empty the localization is the zero ring. Otherwise any nonzero nilpotent would survive at a maximal ideal containing its annihilator, contradicting the chart calculation. Thus the forms in $I$ vanish in the localized quotient. For each generator $h_j$ of $F$ among the specified products, clearing denominators on a finite list of generators of $I$ gives $h_j^{b_j}I\subseteq J_k$ with $b_j\ge1$. Thus $a=1+\sum_j(b_j-1)$ works for $F^a I\subseteq J_k$, since each length-$a$ product contains one of these powers.

Let $L_0$ be the exponent used to construct $Z_n$ in
Theorem~\ref{thm:detpadding22}. Choose $L=\max(1,a,L_0)$,
where $a$ here is the clearing exponent above. Increasing $L$
preserves \eqref{eq:momentideal25}. We keep $Z_n$ unchanged.
Fix $k$ throughout, so these choices are independent of $n$. Put $W=V^{\otimes k}$ and $D=rL(k-1)$. Let $\mathcal F$ be the span of products of $L$ specified minor products, of degree $D$, and choose unit tensors $T_1,\ldots,T_s$ for the counted lines. Here $s=s_k$. Each $T_i$ has some $f\in\mathcal F$ with $f(T_i)\ne0$ by the flattening ranks.

\emph{Interpolation modulo the equations.}
Take $n\ge 2D+s-1$. For each $i$ choose $g_i\in\mathcal F$
scaled so that $g_i(T_i)=1$. Choose a homogeneous $p_i$ of
degree $n-2D$ with $p_i(T_j)=\delta_{ij}$ by multiplying
$s-1$ separating linear forms and raising the degree with a
linear form equal to one at $T_i$. Write $R_e$ for forms of
degree $e$ on $W$. Every $f\in\mathcal F$ and $q\in R_{n-D}$
satisfy
\begin{equation}\label{eq:two-reductions}
 fq\equiv\sum_i q(T_i) f p_i g_i
    \equiv\sum_i q(T_i)f(T_i)p_i g_i^2\pmod{J_k}.
\end{equation}
Indeed $q-\sum_i q(T_i)p_i g_i$ vanishes on all matching
lines and is multiplied by $f\in F^L$. For the second step
$p_i(f-f(T_i)g_i)$ vanishes on all those lines and is
multiplied by $g_i\in F^L$. Both steps therefore use
\eqref{eq:momentideal25} in the actual ideal. No single minor
need be nonzero at every line.

\emph{Detection by alternating tensors.}
Set
\[
 \mathcal I_{k,n}=(Z_n^{\otimes(k-1)}\otimes V_n)^{H_n}
 \quad\text{and}\quad
 \phi_i(v)=\langle p_i g_i^2,v\rangle_{\rm alg}.
\]
Simultaneous slot permutations give symmetry. By
\eqref{eq:center21}, every $v$ here annihilates $(J_k)_n$.
Consequently, if all $\phi_i(v)$ vanish, then $v$ annihilates
$\mathcal F R_{n-D}$ by \eqref{eq:two-reductions}.

Let $U_n$ span the spaces prescribing $L$ alternating volume
vectors on disjoint $r$-tuples of slots in each of the first
$k-1$ copies, using disjoint slots even between copies. All
other coordinates are free. Let $\Pi_n$ project orthogonally
onto $Z_n^{\otimes(k-1)}\otimes V_n$. Since $L\ge L_0$,
$U_n\subseteq\operatorname{im}\Pi_n$ by the construction in
Theorem~\ref{thm:detpadding22}. On symmetric tensors, the rows
represented by $U_n$ are precisely the span of the tests
$\mathcal F R_{n-D}$. Indeed on a pure power, contracting a
volume and fixing coordinate rows on the other positions of
those slots gives a flattening determinant up to a constant
(or zero for repeated columns). Conversely each such minor
is obtained this way. Unused slots supply arbitrary products of
linear forms. Pure powers span by polarization. Volumes can
be chosen real, and the Hermitian representatives of the rows
lie in $U_n$ before restriction to symmetric tensors.

Thus a tensor in the kernel of all $\phi_i$ is orthogonal to
$U_n$. To see why this forces it to vanish, take a unit
$v\in\mathcal I_{k,n}$. Its reduced matrix $\rho$ on each
of the first $k-1$ copies commutes with $H_n$ and is supported
on $Z_n$. Each positive eigenvalue has multiplicity at least
$cr^n$ since its eigenspace contains an irreducible. Hence
$\|\rho\|_{\rm op}\le 1/(cr^n)$. Assign the copies disjoint
intervals, each containing $N=\lfloor n/(r(k-1))\rfloor$
disjoint $r$-tuples. On each copy let $B$ project onto fewer
than $L$ volume occurrences among its assigned tuples. Counting
dimensions in a basis beginning with the volume on each tuple gives
\[
 \Tr(\rho B)\le \frac{\Tr B}{cr^n}
   = c^{-1}\Pr\{\operatorname{Bin}(N,r^{-r})<L\}=o(1).
\]
This binomial distribution describes normalized dimension.
No independence of the reduced matrices is assumed. The simultaneous
success projection has range in $U_n$, and its squared norm on
$v$ is at least $1-o(1)$ by a union bound at fixed $k$.
This proves injectivity for all sufficiently large $n$.

\emph{The inverse.}
Put $v_j=\Pi_n T_j^{\otimes n}$ in regrouped coordinates.
These vectors are invariant by equivariance of $\Pi_n$. The
test $p_i g_i^2$ contains a volume factor $g_i$ and therefore
has a representative $u_i\in U_n$. Although $u_i$ itself
need not be symmetric, $\Pi_n u_i=u_i$. Both $v_j$ and
$T_j^{\otimes n}$ are symmetric, so moving $\Pi_n$ onto
$u_i$ in the Hermitian pairing gives
\[
 \phi_i(v_j)=p_i(T_j)g_i(T_j)^2=\delta_{ij}.
\]
Thus $v=\sum_i\phi_i(v)v_i$ and $\dim\mathcal I_{k,n}=s_k$.
No reducedness on the deficient-rank locus is required.
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:moment25}]
Put $z(g)=\Tr(g|_{Z_n})$, $\chi(g)=\Tr_{V_n}g$. The character $z$ is real. Indeed in Theorem~\ref{thm:detpadding22} the volume line admits a real generator in a real orthonormal basis. Thus the placement span and its $H_n$-span $Z_n$ are closed under conjugation. As before $\chi$ is nonnegative with mean one. For each fixed $l\ge1$, for all sufficiently large $n$ the exact counts give
\begin{align*}
   \mathbb E\chi z^{2l}
     &= (2l-1)!!\, (|K|t)^l,\\
   \mathbb E\chi z^{2l-1}
     &= (2l-1)!!\, |K|^l t^{l-1}.
\end{align*}
Indeed the group average projects onto the invariants, so these
averages are the dimensions just computed at $k=2l+1$ and $k=2l$,
respectively. In each case there are $(2l-1)!!$ matchings of the paired positions. Choose a fixed $j\ge1$ with $(2j+1)|K|>t$, then take $n$ large enough for the three moments of orders $2j,2j+1,2j+2$. Cauchy--Schwarz applied to $z^j$ and $z^{j+1}$ under the probability measure $\chi(g)/|H_n|$ would give
\[
       1\ \ge       \frac{(\mathbb E\chi z^{2j+1})^2}
            {(\mathbb E\chi z^{2j})(\mathbb E\chi z^{2j+2})}
          =\frac{(2j+1)|K|}{t}>1 .
\]
This contradiction proves the theorem.
\end{proof}
\subsection{Conjugation on a matrix space}\label{sec:factor25}

The moment argument gives an algebra and Lemma~\ref{lem:elementaryperm25} controls its center. We next determine the size of the algebra and the position of the mean. In this subsection a normalized algebra means a unital complex adjoint-closed matrix algebra $\mathcal A$ such that $H_n$ normalizes $\mathcal A^{\otimes n}$ for every $n$. All statements are made on the hypothetical minimal real space of Section~\ref{sec:elementaryperm25}. The real structure on its complexification is fixed throughout.

\begin{theorem}[Reduction to one matrix size]\label{thm:factor25}
Under the assumptions of Sections~\ref{sec:elementaryperm25}
and~\ref{sec:cubic25} there is a unitary identification with
\[
              r=a^2,\qquad V\simeq\operatorname{End}(\C^a),
                \qquad m=I/\sqrt a,\qquad a\ge2 .
\]
Under this unitary identification, every $g\in H_n$ acts by $X\mapsto U_g XU_g^*$ on the complex matrix space of size $a^n$. The implementing unitary is determined up to phase. In particular
\begin{equation}\label{eq:adjoint25}
               \chi_n(g)=|\Tr U_g|^2 .
\end{equation}
The identification concerns a complex representation. It asserts no identification of the projected state cone with a matrix positive cone.
\end{theorem}
\begin{proof}
\emph{Restrictions on subalgebras.}
The center of any normalized algebra is scalar by Lemma~\ref{lem:elementaryperm25}, since centers commute with tensor powers here. Choose a nonscalar normalized algebra $\mathcal D$ of smallest dimension. By Theorem~\ref{thm:moment25} it is proper. Matrix units identify
\[
         V=A\otimes B,\qquad
         \mathcal D=\operatorname{End}(A)\otimes I_B,\qquad
         \mathcal D'= I_A\otimes\operatorname{End}(B).
\]
The commutant is normalized too, so $2\le a=\dim A\le b=\dim B$. Every $g\in H_n$ acts as $a_g\otimes b_g$ on the two regrouped powers by innerness of matrix automorphisms. For each $n$ the two factor actions are projective.  All the conjugation
actions below are therefore ordinary unitary representations. Write $\kappa$ for the antiunitary involution with fixed real space $E$.
Throughout this proof $\overline W=\kappa W$ and
$\overline{\mathcal D}=\kappa\mathcal D\kappa^{-1}$.
The involution $\kappa$ commutes with $H_1$, and $\kappa^{\otimes n}$ commutes with $H_n$.
There is no choice of separate conjugations on $A$ and $B$ implicit
in this notation.

We will use a consequence of minimality for a unital completely positive map $L$ from $\operatorname{End}(A)$ to a full matrix algebra on a space $W_0$. Assume it preserves normalized traces and all its tensor powers intertwine the conjugation actions of $a_g$ and conjugations by unitary representatives of a possibly projective action on $W_0^{\otimes n}$. Write $L^\sharp$ for the adjoint in normalized trace inner products. Then $L^\sharp L$ is either the identity or projection onto scalars. Here we use only the spectral argument of Section~\ref{sec:moment25}.
The contradiction hypothesis used to prove Theorem~\ref{thm:moment25} has been discharged.
For $w=\dim W_0$, $L^\sharp=(a/w)L^\dagger$ with the ordinary
Hilbert--Schmidt adjoint. Both maps are unital and completely
positive and preserve normalized traces. Thus $L^\sharp L$ is a
positive semidefinite contraction on matrix space. Its fixed algebra
tensored with $I_B$ is normalized inside $\mathcal D$, since the
fixed space at each length is the tensor power of the one-slot
fixed space. Minimality leaves only the scalars or the entire factor. If scalar, any next positive eigenvalue would give a nonzero invariant space of sums of one-position traceless matrices under $a_g$, by taking the largest eigenvalue below one. View those matrices inside $\mathcal D$ on $V$. If $Z$ is such a placed local matrix, then $g Z m_n=(gZg^*)m_n$
is additive for every $g\in H_n$. Applying the additive exclusion
to the metric dual of the local action on $m$ shows that this action
preserves $\C m$. The eigenspace is adjoint-stable, so the same
holds for the adjoints. We do not enlarge it by $\kappa$-conjugation,
which might take it outside $\mathcal D$. The algebra they generate inside $\mathcal D$ is normalized. It is therefore proper inside $\mathcal D$, since a nonzero $\mathcal D$-invariant subspace of $A\otimes B$ has dimension at least $a\ge2$ by the matrix units. This contradicts minimality. This excludes the next eigenvalue. In the scalar case $L$ kills every traceless matrix. In the identity case it is an isometry for normalized Hilbert--Schmidt norms and the Schwarz inequality is an equality for all inputs.

We use the minimality of the dimension of $\mathcal D$, independently
of real minimality of $E$. In particular two distinct normalized
factors of this smallest size are orthogonal off the scalars in Hilbert--Schmidt inner product. Apply the preceding argument to the trace-preserving orthogonal projection from the first factor to the second. It is completely positive, since projection onto the second in its own tensor coordinates just takes the normalized partial trace and tensors back with the identity. Its powers intertwine by invariance of both algebras. The isometry case would imply inclusion, hence equality. This argument applies to $\mathcal D$ and its conjugate $\overline{\mathcal D}$ whenever they are distinct.

\emph{The two subspaces generated by the mean.}
Write $k$ for the Schmidt rank of $m$. All its nonzero Schmidt coefficients equal $1/\sqrt k$. In fact $\rho_A=\Tr_B(mm^*)$ commutes with the $a_g$ at length one by the factorization of $g$. Indeed applying the first reduced density to its own factor of $m$ gives another fixed vector, which has to be proportional to $m$. Put
\[
             W=\mathcal Dm=A\otimes B_0,\qquad
             W'=\mathcal D'm=A_0\otimes B ,
\]
where $A_0,B_0$ are the Schmidt supports. In Schmidt bases, the $k$ columns of $X$ acting on the support of $\rho_A$ can be chosen independently in $(X\otimes I)m$, giving exactly $A\otimes B_0$ and the other equality follows by exchanging the factors. These are admissible complex subspaces since $m_n$ is fixed and both algebras are normalized in powers.

We record the distinction between the two minimality statements.
The spaces $W,W'$ need not be real. In particular, a proper $W$
of dimension greater than one does not by itself contradict minimality
of $E$. The argument below uses the intersection with its conjugate.
For any proper admissible complex subspace $L_0$ containing $m$, the subspaces $L_0$ and $\overline{L_0}$ are orthogonal off their common mean. Their intersection is stable under $\kappa$ and admissible.
Indeed, extend a basis of the intersection first to bases of the
two subspaces and then their union to a basis of $V$. Comparing
tensor words shows that intersection commutes with these tensor
powers. Taking the $\kappa$-fixed real form now gives just $\R m$
by real minimality, so the complex intersection is $\C m$. Let $Q$ be the projection onto $L_0$. Put $D=Q\overline Q Q$. Its tensor powers commute with
the groups and its $1$-eigenspace is exactly $\C m$ by equality
in the two orthogonal projections. If $D$ has any other positive
eigenvalue, take the largest, $\lambda<1$. In $D^{\otimes n}$
the $\lambda$-eigenspace is precisely the sum of placements of the
local $\lambda$-eigenspace padded by $m$. Invariance of this space
at every length violates the additive exclusion, by taking the
metric dual of any nonzero local eigenvector. Hence $D=mm^*$,
which gives the asserted orthogonality by taking squared norms.
Suppose $k<a$. In particular $W'$ has dimension $kb>1$ and is proper. The projection $P=P_{A_0}\otimes I_B$ onto $W'$ belongs to
$\mathcal D$, has rank $bk$, and $W'$ is proper. If $\mathcal D=\overline{\mathcal D}$ then $W'$ would be real, which is impossible. Orthogonality of the distinct factors off the scalars now gives
\[
                1=\Tr(P\overline P)=\frac{(bk)^2}{ab}.
\]
Hence $k=1$ and $a=b$. Indeed the left equality uses $\Tr(P\overline P P)=1$
from subspace orthogonality, whereas the right equality uses
orthogonality of $P-(bk/ab)I$ and $\overline P-(bk/ab)I$ in
matrix space. Thus $k^2b/a=1$ with $b\ge a$. We exclude this case explicitly.

\emph{Excluding a product mean.}
Write $m=x\otimes y$ with unit factors. Whenever $W=\mathcal Dm$ is proper in this or the next case, an orthonormal basis
$m,w_2,\ldots,w_s$ of $W$ gives the two fixed tensors
\[
 m\otimes m,\qquad \sum_{i=2}^s w_i\otimes\kappa w_i
       \quad\text{in }W\otimes\overline W.
\]
They are nonzero and orthogonal. Invariance uses the action of
$H_1$ on both factors diagonally, since $\kappa$ intertwines the
second action with the conjugate of the first. We only compare
this diagonal representation with $V$, without requiring these
vectors to be fixed by all of $H_2$. If $\overline{\mathcal D}=\mathcal D'$, then $\overline W=W'$. The map from $W\otimes W'$ onto $V$ taking $(v\otimes y)\otimes(x\otimes w)$ to $v\otimes w$ is equivariant, since the phases on $x,y$ cancel. But $W\otimes\overline W$ has at least two fixed vectors, the identity tensors on the mean line and its nonzero orthogonal complement. This contradicts uniqueness. Otherwise $\overline{\mathcal D}'$ and $\mathcal D$ are distinct minimal factors. The projector onto $\overline W$ belongs to $\overline{\mathcal D}'$, so is orthogonal to traceless members of $\mathcal D$.

Let $J:\overline W\hookrightarrow V$ be inclusion. The map
\[
                     L(X)=J^*(X\otimes I)J
\]
is unital, completely positive, equivariant in powers and preserves normalized traces by the preceding orthogonality. To spell out equivariance, $\overline W^{\otimes n}$ is invariant and
$gJ^{\otimes n}=J^{\otimes n}g_{\overline W}$ with the restricted
unitary $g_{\overline W}$. Compressing the conjugation action on
$\mathcal D^{\otimes n}$ therefore intertwines the two actions.
For the trace, $JJ^*\in\overline{\mathcal D}'$ gives
$\Tr L(X)=(\dim\overline W)\Tr X/a$. For $P_x=xx^*$ we have $L(P_x)m=m$, so the scalar alternative is impossible. The isometry alternative would make $\overline W$ invariant under $\mathcal D$, by equality in the compression Schwarz inequality. Explicitly $(I-JJ^*)(X\otimes I)J=0$ for every $X$. This implies $W=\mathcal Dm\subseteq\overline W$, contrary to orthogonality off the mean. We have proved $k=a$.

\emph{Excluding unequal dimensions.}
Suppose $a<b$. Then $W$ is still proper. Again compress $\mathcal D$ to $\overline W$ with the same formula for $L$. To check trace preservation, let $R=\Tr_B P_{\overline W}$. It commutes with each one-position $a_g$, by partial trace of the invariant projection. Thus $(R\otimes I_B)m$ is fixed and proportional to $m$. Since $m$ has full Schmidt rank on $A$, the map $X\mapsto(X\otimes I_B)m$ is injective. Hence $R$ is scalar. This proves the normalized trace assertion for $L$. Explicitly $\Tr R=\dim\overline W=a^2$, hence $R=aI_A$
and $\Tr L(X)=a\Tr X$. Equivariance uses only admissibility
of $\overline W$ as above and does not require the two factors
to have the same dimension.

The isometry alternative is impossible for the same reason as before. Thus $L(X)=\Tr(X)I_{\overline W}/a$. Now the linear map
\[
    W\otimes\overline W\longrightarrow V,\qquad
         (X\otimes I)m\otimes w\longmapsto (X\otimes I)w
\]
is well-defined since $m$ has full Schmidt rank on $A$. It is isometric since for $w,w'\in\overline W$ the inner product between the images for $X,w$ and $Y,w'$ is $\Tr(X^*Y)\langle w,w'\rangle/a$. It is equivariant by conjugation on $\mathcal D$ and invariance of $m$. Once again this embeds two independent fixed vectors in $V$, a contradiction.

Here the two fixed vectors are for the diagonal $H_1$ action.
Explicitly the map intertwines this action because
$g(X\otimes I)w=(a_gXa_g^*\otimes I)gw$ and the same formula
with $w=m$ describes the first input. Thus uniqueness is invoked
on $V$ at length one.
We conclude $k=a=b$. Matching Schmidt bases identifies $m$ with $I/\sqrt a$ in matrix coordinates. Each $a_g\otimes b_g$ fixes the corresponding maximally entangled vector on the two powers, so $b_g=\overline{a_g}$ in these coordinates. This proves \eqref{eq:adjoint25}. Here the bar on the entries of $a_g$ is ordinary coordinate
conjugation in the matched Schmidt bases, distinct from the
involution $\kappa$ on $V$. In particular the image of $E$
has not been identified with the Hermitian matrices.
\end{proof}
\section{Partial traces and the orbit of a padded vector}
\label{sec:contraction-orbit}

We summarize what is available here. In this appendix $A$ denotes the defining complex vector space of the matrix representation.
The following conditions have been proved.
\begin{enumerate}
\item Let $A=\C^a$ for $a\ge2$, $A_k=A^{\otimes k}$,
$V=\operatorname{End}(A)$ with the Hilbert--Schmidt metric,
$r=a^2$, $m=I/\sqrt a$, $V_k=V^{\otimes k}$ and $m_k=m^{\otimes k}$.
Let $E$ be a real form of $V$ containing $m$ on which the inner
product is real. For $k\ge1$ let $H_k\le\mathrm O(E^{\otimes k})$
be finite matrix groups. Each $g\in H_k$ acts on $V_k$ by
$g=\operatorname{Ad}_{U_g}$ with $U_g$ unitary on $A_k$, where
$\operatorname{Ad}_B(X)=BXB^*$. These groups contain slot
permutations and placements of all smaller groups. Their fixed
spaces on $V_k$ are $\C m_k$.
\item Each $H_k$ preserves a compact convex base $\Delta_k^E$ with
$\operatorname{span}_{\R}\Delta_k^E=E^{\otimes k}$ and
$m_k^*x=1$ for every $x\in\Delta_k^E$.
For $t\ge1$ and $g\in H_{k+t}$
the ordinary, unnormalized matrix partial trace $\Tr_{V_t} g$
maps $C_k=\R_+\Delta_k^E$ into itself.
\item The only commutative unital $*$-subalgebra of
$\operatorname{End}(V)$ normalized in tensor powers by all $H_k$
is $\C I$.
\end{enumerate}

We also have $E=F_0\otimes F_0$ as real spaces, with original positions admitting the projections and conditioning of Appendix~\ref{app:product}. We use finiteness of the vertex set only on $\Lambda$.

The second input follows from the circuit contraction after
Theorem~\ref{thm:tilt22}. Its trace is taken in a basis of the
complexification of the real space, with the same basis change
on input and output. In particular, passing to matrix coordinates
does not require identifying $E$ with the Hermitian real form.
The third input is Lemma~\ref{lem:elementaryperm25}, independent of
the matrix classification.
\paragraph{Three contractions.}
For $g=\operatorname{Ad}_U\in H_{k+t}$ and $s=a^t$, write
$U=\sum_{\alpha,\beta=1}^s U_{\alpha\beta}\otimes
|\alpha\rangle\langle\beta|$. With $J_{k,t}X=X\otimes I_s/\sqrt{s}$
the three formulas are
\[
\begin{aligned}
 B&=\Tr_{A_t}U=\sum_\alpha U_{\alpha\alpha}
                     &&\in\operatorname{End}(A_k),\\
 (\Tr_{V_t}g)(X)&=BXB^* &&\in V_k,\\
 (J_{k,t}^*gJ_{k,t})(X)&=s^{-1}\sum_{\alpha,\beta}
                   U_{\alpha\beta}XU_{\alpha\beta}^* &&\in V_k .
\end{aligned}
\]
Only the first object depends on the phase of $U$. The second
uses an unnormalized trace on an $s^2$-dimensional space.
The third inserts the unit vector $m_t$ and takes its metric
adjoint at the output, giving the two factors $s^{-1/2}$.
For $k=t=1$ and the swap implementer, $B=I$, so the second map
is the identity while the third is $X\mapsto\Tr(X)I/a$.
These are identities of the auxiliary representation. Positivity
on the original cone must still be justified.

\begin{lemma}[Isolation of the identity under partial trace]
\label{lem:trace-isolation}
For $k\ge1$ put
\[
 \mathcal S_k=\overline{\left\{
  c\,\Tr_{A_t} U_g:
   t\ge0,\ g\in H_{k+t},\ c\in\C
 \right\}},
\]
with $A_0=\C$. There is a neighborhood of $I_{A_k}$ in which
every member of $\mathcal S_k$ is scalar.
\end{lemma}
\begin{proof}
\emph{Operations on the sets $\mathcal S_k$.}
A placement, product or permutation of group elements has as
implementer the corresponding placement, product or permutation
of unitaries up to phase. Indeed their conjugations agree on
the entire matrix space. The scalar $c$ absorbs this phase.
The sets are consequently stable under tensor products,
adjoints, permutations and further partial traces. At fixed $k$
they are also stable under multiplication. For instance, for
$U$ on $A_k\otimes A_s$ and $W$ on $A_k\otimes A_t$, put their
spectators on disjoint slots. Then
\[
 (\Tr_{A_s}U)(\Tr_{A_t}W)
 =\Tr_{A_s\otimes A_t}(U_{12}W_{13}).
\]
All these properties persist under closure on fixed spaces. In particular the multiplication argument uses a separate
discarded register for each factor. It would be invalid to
multiply two partial traces by taking a trace of the product
on a shared discarded register.

For every $B\in\mathcal S_k$, the map $\operatorname{Ad}_B$
preserves $C_k$. To see this for $B=\Tr_{A_t}U_g$, take the
matrix partial trace of $g$ on the last $t$ positions of $V_{k+t}$.
The entries in matrix-unit coordinates are
\[
 \sum_{\alpha,\beta}(U_g)_{i\alpha,p\alpha}
       \overline{(U_g)_{j\beta,q\beta}}
       =B_{ip}\overline{B_{jq}} .
\]
This contraction preserves the cone by the partial trace hypothesis. Scalar multiplication of $B$
changes the map by a nonnegative factor, and $C_k$ is closed.

\emph{Commutation of first-order directions.}
Call a traceless matrix $D$ a direction at length $k$ if
$B_j=I+\epsilon_jD+o(\epsilon_j)$ belongs to $\mathcal S_k$ for
some $\epsilon_j>0$ tending to zero. If isolation fails, rescale
nonscalar matrices tending to the identity to have trace $a^k$,
divide their differences from the identity by the norms of those
differences, and take a convergent subsequence. This gives a
nonzero direction. Directions are stable under adjoint,
identity padding, slot permutations and conjugation by $U_h$.

The average of $U_h D U_h^*$ over $h\in H_k$ is zero, since
the only fixed vectors of $H_k$ on $V_k$ are scalar matrices.
Thus the product, in any fixed order, of $U_h B_j U_h^*$ over
$h\ne 1$ equals $I-\epsilon_jD+o(\epsilon_j)$. It belongs to
$\mathcal S_k$. We now have sequences with both signs, without assuming closure
under inverses. The congruences of these sequences preserve $C_k$
and have expansions $I\pm\epsilon_j L_D+o(\epsilon_j)$, where
$L_D(X)=DX+XD^*$. In particular $L_D$ preserves the real form
by spanning and passage to differences.

Fix one of the $2k$ original positions. Insert normalized product
vectors $q$ from $\Lambda$ on the others and contract them at the
output against product rows $h$ from strictly positive spanning
outcomes (mix spanning tests with discard). These slices divided by
$h(q)>0$ preserve $\R_+\Lambda$. Indeed insertion maps into $C_k$
by product inclusion. Conditioning gives a vector of the original
local cone which is also in $F_0$, hence in its image cone under
$Q_0$ by idempotence. The two expansions on the selected position are
\[
 I\pm\epsilon_j B+o(\epsilon_j),\qquad
 B=(I\otimes h)L_D(I\otimes q)/h(q).
\]
For any extreme ray generator $x$ of $\R_+\Lambda$ and any facet
row $l$ vanishing on $x$, positivity for both signs implies
$l(Bx)=0$. The common kernel of the active facets is $\R x$.
Indeed any vector in that kernel permits small perturbations
of $x$ in both directions, since there are only finitely many
other facets. Extremality makes such a vector collinear with $x$.
Thus every slice is diagonal in a fixed basis of independent
extreme rays. Preparations and rows span independently, so all
operator slices are diagonal. Every off-diagonal tensor entry
differs at some position and is detected by such a slice.
All $L_D$ therefore commute on the real space and on its
complexification.
Now $[L_D,L_F]=L_{[D,F]}$. If $L_M=0$, taking
$X=I$ makes $M$ skew-adjoint and then $M$ commutes with every
matrix. Hence $[D,F]$ is scalar, and its trace makes it zero.

\emph{A local commutative algebra.}
Let $\mathcal B\subseteq\operatorname{End}(A)$ be the unital
$*$-algebra generated by all single-position slices of directions
of all lengths. A slice contracts all other matrix factors against
an arbitrary complex linear functional. Place two directions so
that only the selected position is shared. The padded directions
commute. Contracting their commutator on the disjoint remaining
slots proves that their slices commute. This includes adjoints.
Thus $\mathcal B$ is commutative. This slicing is on the defining matrix factors $A$, after
commutation has been proved on the whole complexification.
The preceding cone slices were on the original real positions
$F_0$. No tensor identification between these two kinds of
positions is required.

Every direction at length $l$ belongs to $\mathcal B^{\otimes l}$,
since its slices on each position belong to $\mathcal B$.
For a generator of $\mathcal B$ placed at one of $n$ positions,
place its parent direction on that position and fresh positions,
padding the other $n-1$ positions by identities. Conjugate by
$U_h$ on the first $n$ positions for $h\in H_n$. The resulting
direction is in the corresponding tensor power of $\mathcal B$.
Contracting the fresh positions shows that the conjugated
generator is in $\mathcal B^{\otimes n}$. Products of placed generators span the tensor algebra. Applying inverses gives
$U_h\mathcal B^{\otimes n}U_h^*=\mathcal B^{\otimes n}$.
Left multiplication by $\mathcal B$ on $V$ therefore gives a
commutative unital $*$-algebra normalized in all tensor powers
by $H_n$. The algebra hypothesis forces it to be scalar.
Every direction is then scalar and traceless, hence zero.
\end{proof}

\begin{lemma}[Isolation of the constant response]\label{lem:response-isolation}
Let $J_n x=x\otimes m^{\otimes(n-1)}$ and let
$\mathcal R$ be the closure of all $R=J_n^*gJ_n$ for $g\in H_n$
and $n\ge1$. The set $\mathcal R$ is a compact semigroup of
contractions closed under adjoints. The mean projection
$P=mm^*$ is isolated in $\mathcal R$.
\end{lemma}
\begin{proof}
Each response is a contraction since $J_n$ is isometric. Composition
uses disjoint sets of fresh mean positions for the two actions,
discarding both sets at the end. Taking the adjoint replaces $g$
by $g^{-1}$. These properties persist under closure in finite
dimension. Both $R$ and $R^*$ fix $m$. To see that $R$ preserves
the base, for $t=n-1\ge1$ use the group average
\[
 m_t m_t^*=\frac{1}{|H_t|}\sum_{h\in H_t}h,\qquad
 J_n^*gJ_n
 =\frac{1}{|H_t|}\sum_{h\in H_t}
             \Tr_{V_t}\!\left[g(I_V\otimes h)\right].
\]
Each summand in the second average preserves $C_1$ by placement
and partial trace positivity. The unit row is preserved by $R$,
so $R$ maps $\Delta_1^E$ into itself. The case $n=1$ is immediate,
and the conclusion passes to limits.

The swap of two slots gives $P$. In the matrix coordinates
$P(X)=\Tr(X)I/a$ and
\[
 R(X)=a^{-(n-1)}\Tr_{A_{n-1}}
       \big[U_g(X\otimes I_{A_{n-1}})U_g^*\big].
\]
Use just one copy of this dilation. For $Z\in\mathcal S_2$
let $\widetilde U$ act on the first retained slot and the
$n-1$ fresh slots and leave the second retained slot idle. Then
\[
 (R\otimes\id)(Z)=a^{-(n-1)}
 \Tr_{A_{n-1}}\big[\widetilde U(Z\otimes I)\widetilde U^*\big]
 \in\mathcal S_2 .
\]
This uses padding, multiplication and further trace from
Lemma~\ref{lem:trace-isolation}. Membership passes to limits
in the fixed two-slot space, even for unbounded dilation sizes.

Let $S$ be the swap on $A\otimes A$. Its conjugation exchanges
the two $V$ slots, so $S\in\mathcal S_2$. For matrix units $E_{ij}$,
\[
 \Psi(R)=(R\otimes\id)(S)=\sum_{i,j}R(E_{ij})\otimes E_{ji},
 \qquad \Psi(P)=I_{A_2}/a .
\]
Reading the coefficients in the second factor recovers every
$R(E_{ij})$. In particular $\Psi(R)=cI_{A_2}$ forces
$R(X)=c\Tr(X)I$, and $R(I)=I$ gives $c=1/a$. A sequence of
responses different from $P$ tending to $P$ would now give
nonscalar elements $a\Psi(R)$ of $\mathcal S_2$ tending to the
identity. This contradicts Lemma~\ref{lem:trace-isolation}.
No identification of $E$ with Hermitian matrices enters this test.
\end{proof}

\begin{theorem}[A padded vector with a small orbit]
\label{thm:response-orbit}
In this setting there are
a nonzero real $x\perp m$ and a constant $M$ with
\[
               |H_n J_n x|\le M r^n\qquad(n\ge1).
\]
\end{theorem}
\begin{proof}
Work on the real space $E_{\perp}=E\cap m^\perp$ and restrict the
responses of Lemma~\ref{lem:response-isolation} to $E_{\perp}$.
The restriction determines the whole response by its action
on $m$. Thus we have a compact semigroup $\mathcal C$ of
contractions closed under adjoint, containing the identity and
an isolated zero.

\emph{A projection of least positive rank in the corner.}
The inverse of the restriction map on the response set sends $T$
to $P+T$, with $T$ extended by zero on the mean line, since both
a response and its adjoint fix $m$. Thus convergence to zero on
the complement would give convergence to $P$ on the full space.
The zero is isolated by Lemma~\ref{lem:response-isolation}.

Minimizing over the whole semigroup would leave no reason for the normalized range to be polyhedral. We first compress to one original position. The response of exchanging the second original position with its counterpart in a fresh mean letter is $J=I_{F_0}\otimes m_0m_0^*$. Its restriction $J'$ to $E_{\perp}$ is nonzero since $\dim F_0>1$. Here $J$ is an orthogonal projection on $E$, distinct from
the isometric padding $J_n$. The original-slot exchange is available
in $\Gamma_4$ and restricts to the stated exchange because
$Q_E=Q_0\otimes Q_0$. Work in $J'\mathcal C J'$, a compact adjoint-closed semigroup with isolated zero.
Write $\mathcal C_0=J'\mathcal C J'$. Choose among the nonzero orthogonal projections in $\mathcal C_0$
one of least rank $b$, denoted $Q$, and put $W=\operatorname{im}Q$.
There is at least one candidate, $J'$. For $T'\in\mathcal C$ put
$B=QT'Q$. This belongs to $\mathcal C_0$. If $B\ne0$, the powers
of $B^*B$ are all nonzero. As $B$ is a contraction, their limit is
the orthogonal projection onto the $1$-eigenspace of $B^*B$.
It belongs to the corner and is nonzero by isolation of zero.
It is dominated by $Q$, so minimality forces it to be $Q$.
Thus $B^*B=Q$ since $B$ vanishes on $W^\perp$, and $B|_W$
is orthogonal onto $W$.

These orthogonal restrictions form a finite group $\mathcal F_W$. They form
a group by multiplication and adjoints. Extend $Q$ by zero on
$\R m$. The response $P+Q$ maps the one-position base to the
set $(P+Q)\Delta_1^E$. This is a polytope because $(P+Q)J=P+Q$ and $J\Delta_1^E=\Lambda\otimes m_0$ by marginalization and product inclusion. It spans $\R m\oplus W$.
Each nonzero compression, extended to fix $m$, and its inverse
preserve this polytope. Indeed, if $R$ induces $T'$ on $E_{\perp}$, then
$(P+Q)R(P+Q)=P+QT'Q$. The same formula with $R^*$ gives the
inverse on $\R m\oplus W$. The vertices form a finite spanning set, so only finitely many actions are possible.

\emph{Counting orbit points.}
For $g,h\in H_n$, the two isometries $gJ_n|_W,hJ_n|_W$
have overlap operator
\[
                QJ_n^*g^*hJ_n Q\big|_W .
\]
This is zero or belongs to $\mathcal F_W$. In the first case the image
spaces are orthogonal. In the second case the projection of
each vector in the second image onto the first preserves its
length, so the two images coincide. Hence there are at most
$r^n/b$ different image spaces. Within any one image space,
fix one of the isometries as reference. Each other isometry
differs from it by an element of $\mathcal F_W$ on the input. Indeed for the reference isometry $L$ and another isometry
$M$ into the same range, $M=L(L^*M)$. The subspace $W$ and
the group $\mathcal F_W$ were chosen from the closed semigroup
over all lengths and are independent of $n$. For any
nonzero $x\in W$ this gives
\[
                  |H_nJ_nx|\le |\mathcal F_W|r^n/b .
\]
\end{proof}

The count can also be read directly from a stabilizer. Let
$N_n$ stabilize $J_nW$ setwise in $H_n$. Distinct left cosets give
orthogonal $b$-planes in $m_n^\perp$, so $b[H_n:N_n]\le r^n-1$.
On $N_n$, compression by $J_n|_W$ is a group homomorphism to
$\mathcal F_W$, since the subspace is invariant there. Its kernel
fixes every $J_nx$ with $x\in W$. Thus the two factors in the
orbit--stabilizer count are bounded separately, with no homomorphism
assumed on all of $H_n$.
\begin{proof}[Completion of Theorem~\ref{prod}]
Extend $x^*$ from $E$ to the grouped letter by $f=x^*Q_E$.
It is nonzero and annihilates $m$, hence is nonconstant. Since
$Q_E m=m$ and $Q_E^{\otimes n}$ commutes with $G_n$, for
$g\in G_n$ with restriction $h\in H_n$ we have
\[
 (f\otimes u_X^{\otimes(n-1)})g=(h^*J_nx)^*Q_E^{\otimes n}.
\]
Here $u_X=m^*=m^*Q_E$, and the adjoint on $h$ comes from
dualizing a right action. Inversion permutes $H_n$. Restriction
maps onto $H_n$ and extension by $Q_E^{\otimes n}$
is injective on rows. Thus the orbit cardinalities agree exactly.
In particular $n$ in both estimates counts the same $n$ grouped
letters, or $2n$ original slots. The row $f$ is chosen once from
the single all-length corner, before letting $n$ grow.
The bounds of Lemma~\ref{grow} and Theorem~\ref{thm:response-orbit}
would imply $cn\log n\le n\log r+\log M$ for all large $n$,
an impossibility. Hence there is a grouped product direction.
\emph{Returning to the original slots.}
Take a nonconstant row on $X$ whose padded translates split across
the grouped letters. In every such translate, append a further
unit letter and exchange the second slot of a selected letter
with a slot of the new one. The result must still split across
letters. The flattening rank across the selected letter and its
complement is the two-slot rank of the selected factor before the
exchange. Thus every factor already splits into original slots.
This includes the initial row. Take one nonunit factor of it.
Any padded translate of that factor can be tested on the whole
row by leaving the other factor idle and adding unused units to
reach even length. Hence this factor satisfies the original-slot
conclusion of Theorem~\ref{prod} at every length.

\end{proof}

\section{A finite alphabet and simultaneous transport}\label{app:labels}
Return to the original positions $F$, $G_j$ now replaced by $\Gamma_j$. In this appendix $m=m_0$, $u=m^*$, and a register is a word of original positions. We prove Lemma~\ref{rep}. The repeatable directions and
monomial coordinates are related to \cite[Lemma~28 and
Theorem~29]{qr3}. The task here is to repeat an entire basis
on one common block using a single gate. The finite-field and
frame arguments below address this simultaneous requirement.

\subsection{Orthogonal rows}
Call a row line on a word admissible here if all its unit-padded translates, at every length, split into single-slot factors. The property is closed by the flattening minors. Every subproduct of factors of such a translate has the same property. To check it, act on the selected factors and fresh slots, leaving all other factors untouched. Theorem~\ref{prod} gives a nonunit admissible line.

The unit is isolated among the one-slot admissible lines. Otherwise normalize nearby representatives to value one at $m$ and take a limiting normalized secant to $u$. This gives a nonzero centered row whose translates with one extra unit have only additive terms, since the tangent to the simple tensors at $u\otimes u$ is the sum in Lemma~\ref{act}. This is impossible. Hence unit-norm representatives of the other admissible lines have absolute mean bounded by $\rho<1$ by compactness and strict Cauchy--Schwarz. Activating one such factor with a fresh unit produces two nonunit factors. Repeating gives arbitrarily many, and evaluation at the invariant product mean bounds the initial absolute mean by $\rho^t$ for arbitrarily large $t$. All nonunits are therefore centered. By compactness, some nonunit line $[b]$ has arbitrarily many factors in each neighborhood within single translates. Otherwise a finite subcover bounds the total count. Selecting subproducts and taking limits makes $[b^{\otimes i}]$ admissible for every $i$.

Use as generators all one-slot factors reached from any number of copies of $b$ and units. Any product of generators occurs as a subproduct by parallel placement, and its translates again split into generators. On the tensor powers of their one-slot span every conjugate of a placed unit projection therefore fixes or kills each generating product. They commute on these spans. The one-slot operator slices generate a commutative adjoint-closed algebra by placing two parents with only the selected slot shared. Each group normalizes the corresponding tensor power of this algebra. Indeed all parents belong to tensor powers of the slice algebra by expansion in a matrix basis, and products of placed slices span those powers. To see the normalization directly, for a slice of a parent on $l$ positions place its last $l-1$ positions beyond the $n$ acted-on positions. The conjugated parent is still a conjugate of a placed unit projection. Contracting the extra positions commutes with conjugation on the first $n$, so the conjugated slice lies in the claimed tensor algebra. Applying inverse gates gives equality. The unit projection itself belongs to the local algebra, so the unit line is a minimal block. A nonunit block of smallest dimension $s$, padded by a unit, is sent to a product of two nonunit blocks by activating one nonzero member. Indeed the minimal projections of a commutative adjoint-closed algebra project onto its simultaneous eigenspaces. On the square they are the pairwise products, permuted by conjugation. If either output block were the unit line, the translated member would be additive, contrary to Lemma~\ref{act}. Thus $s\ge s^2$ and $s=1$. A product of minimal blocks has dimension one exactly when all its factors have dimension one. Conjugation preserves dimension, so the rank-one blocks form a finite list closed under all padded actions on products. Choose a minimal subset containing the unit and at least one other line whose powers are preserved. Unitarity supplies the phases.

Write $D$ for the resulting minimal alphabet, label the unit by zero, and fix unit representatives $b_x$ with $b_0=u$. On a register $A$ of length $l$ put $D_A=D^l$ and $b_x=\bigotimes_i b_{x_i}$. Gates act on labels by pullback, with phases omitted. Concatenation gives the product rule. For each row let $\pi(b_x)=\max_{s\in\Delta_l}|b_x(s)|>0$, by compactness and spanning.
If $|b_x(r_A)|=\pi(b_x)$ at the marginal of a joint state $r$, then for every complementary row $h$,
\begin{equation}\label{eq:peak34}
          (b_x\otimes h)(r)=b_x(r_A)h(r_B).
\end{equation}
Indeed the normalized conditionals of positive probability for a binary test on $B$ must have the same value of $b_x$ by equality in the disk bound. These tests span. The same argument applies to a product of rows treated as one row on $A$.

\begin{lemma}[Positive invariant functions]\label{lem:min34}
Suppose $w_A:D_A^j\to(0,1]$ is one at the zero tuple, invariant under simultaneous gates and multiplicative on concatenation of tuples. Then $w_A=1$ everywhere.
\end{lemma}
\begin{proof}

The only pointed subfamilies closed under gates and respecting products are the zero family and the whole family by minimality. In particular all such subfamilies are determined on one original position.
For $j=1$ put $l_A=-\log w_A$. Its zero sets form a compatible pointed family. If these consist only of the units, minimize $l_A$ over the nonzero labels on a single original position $A$. By Lemma~\ref{act} a padded minimizing label can be sent to a label nonzero on two $A$ positions. Apply that lemma to a nonconstant real or imaginary part of the row. A unit factor would preclude the required joint term. Additivity and nonnegativity now bound the positive minimum below by twice itself.

For larger $j$, the restriction with the first argument zero is one by induction. Average over uniform independent labels in all but the first argument. This gives a positive multiplicative invariant function of one argument, equal to one at zero. Thus it is identically one, forcing every entry to be one.
\end{proof}

A \emph{compatible relation} of arity $j$ consists of subsets of $D_A^j$ containing zero, invariant under simultaneous gates, and equal on a composite to the Cartesian product of the relations on its factors after regrouping. The relation generated by given tuples is obtained by concatenating any finite list of them with repetitions, adjoining zeros, applying gates and taking any subword. Indeed intermediate selections can be deferred by leaving omitted slots idle. Regrouping the selected positions gives compatibility for every splitting.

\begin{lemma}[Addition forced by conditioning]\label{lem:add34}
The labels are elementary abelian groups of a common prime characteristic $p$. All gate permutations are additive, and addition on words is coordinatewise.
\end{lemma}
\begin{proof}
Generate the ternary relation $R$ by $(a,0,a)$ and $(0,b,b)$. We first show $R(0,0,c)\Rightarrow c=0$. Generate a proposed triple on a selected register $S$ using disjoint initial words $x,y$ and their union $z$. Keep any intermediate omissions idle. Suppose a gate $g$ sends the first two labels to zero on $S$ but leaves the third nonzero there.

Append a fresh copy $S'$ with unit labels and act on rows by $h=g\,\mathrm{swap}_{S,S'}\,g^{-1}$, extending $g$ by the identity. The first two translated rows have unit factors on both $S$ and $S'$ before the swap, so $b_x h=b_x$ and $b_y h=b_y$, including phases. On $b_z$ the swap moves a nonunit factor to $S'$, where $g^{-1}$ acts trivially.

Prepare a product $q$ maximizing the moduli of $b_x,b_y$ on their disjoint supports, with the mean on $S'$. Thus $b_z hq=0$ by the nonunit factor. Yet both maxima persist on $hq$, so conditioning on one support using \eqref{eq:peak34} gives
\[
 |b_z hq|=|b_x hq|\,|b_y hq|=\pi(b_x)\pi(b_y)>0.
\]
Here unit padding does not affect a maximum, by marginalization and product extension. This proves the claim without any normalization of the peak values.

Let $C(a,b)$ count the possible third entries. Then $C(a,0),C(0,a)\ge1$ with equality at zero. Their reciprocals satisfy Lemma~\ref{lem:min34}, so both counts equal one. The fraction of $b$ with $C(a,b)>0$ is positive, multiplicative, invariant and one at zero. Thus every pair occurs. Now $1/C(a,b)$ satisfies the same lemma and equals one. Write the unique entry as $a+b$. The axes give a two-sided identity and compatibility makes all gates preserve this operation.

The fraction of $b$ commuting with $a$ and the fraction of pairs $(b,c)$ for which $(a+b)+c=a+(b+c)$ both have the same properties, using zero for the other arguments to see positivity. Hence addition is commutative and associative. The reciprocal of the number of $b$ with $a+b=a$ has these properties too. There is no nonzero idempotent. The positive multiples of each element of a finite monoid contain an idempotent, since they are eventually periodic and one may take a sufficiently large multiple of the period. Thus a positive multiple is zero, giving inverses. Choose a prime $p$ dividing the order of a nonzero element. The $p$-torsion subgroups form a compatible family nontrivial somewhere, hence everywhere full.
\end{proof}

\begin{lemma}[The field and the relations]\label{lem:field34}
There is a finite field $k=\mathbb F_q$ of characteristic $p$ over which the $D_A$ are vector spaces and every gate is linear. Every compatible relation is given by a common system of homogeneous linear equations with coefficients in $k$.
\end{lemma}
\begin{proof}
Consider all additive families $T_A:D_A\to D_A$ respecting products and commuting with every gate. A nonzero family has zero kernel and full image by minimality, since both define compatible pointed subfamilies. Its inverses have the same properties. Evaluation at one fixed nontrivial type is injective, by applying the kernel assertion to differences. This finite division ring is a field by Wedderburn's little theorem \cite{wed34}. Denote it by $k$.

We prove the assertion on relations by induction, with the unary case given by minimality. Project away the last coordinate. The projected relation is compatible. By induction it admits a common linear parametrization by free coordinates, by row reduction over $k$. Pull the original relation back by this parametrization. Every fiber over a free tuple $v$ is nonempty. At zero the fiber is either always the whole alphabet or always $\{0\}$. In the first case the ratio of fiber size to alphabet size, and in the second the reciprocal of fiber size, are positive invariant functions of the free tuple as in Lemma~\ref{lem:min34}. With no free variables the zero fiber alone suffices. We obtain either no constraint or the graph of a compatible function $F$ with $F(0)=0$.

For a free index $i$ let $e_i a$ be the tuple supported there with value $a$. The fraction of $v$ satisfying
\[
 F(v+e_i a)=F(v)+F(e_i a)
\]
is positive since $v=0$ qualifies. It is invariant, multiplicative and one at $a=0$. Thus the identity always holds. This expresses $F$ as a sum of additive single-variable families, each in $k$ by definition. Substituting the free coordinates proves the assertion.
\end{proof}

\subsection{Which independent lists of labels can be moved together?}\label{sec:frames34}

Call a family of circle-valued functions on $D_A^j$ a \emph{weight} if its value at zero is one, it multiplies on concatenation and it is invariant under all simultaneous gates. We will refer to the values of unary and binary weights as charges. These functions concern the permutation of labels. They are distinct from the phases of the complex rows under pullback.

\paragraph{Which transport assertion is available here?}
The alphabet of Lemma~\ref{lem:elementaryperm25} was a transitive
set of cells on a grouped space under the temporary negation of a
product direction. Its transport assertion was at fixed length
for rows in distinct centralizer orbits. Lemma~\ref{lem:elementaryperm25}
and Theorem~\ref{thm:moment25} enter Theorem~\ref{thm:factor25};
the small orbit of Theorem~\ref{thm:response-orbit} then contradicts
Lemma~\ref{grow}, proving Theorem~\ref{prod}. Only the resulting
product direction passes to this appendix. Here zero is fixed,
the letters are row lines on original positions, independence is
linear over $k$, and zero padding is allowed. We use neither
transitivity on this alphabet nor cancellation at fixed length.
In particular the transport lemma below cannot be used to prove
the earlier orbit assertion.

\begin{lemma}[Only unary and pair data are needed]\label{lem:weights34}
Every weight is a product of unary weights and pair bicharacters, meaning weights that are characters separately in each of two arguments. For a unary weight $U$, the function $U(a+b)/(U(a)U(b))$ is an invariant bicharacter. Thus $U(a)^{2p}=1$ and every pair bicharacter takes values among the $p$th roots of unity.
\end{lemma}
\begin{proof}
Separate out weights on smaller subsets of the arguments, in increasing order of subset size. At each step divide by the current restriction with the remaining entries zero. Each factor thus extracted is one if any of its own arguments is zero. In detail, at a subset $S$ the divisor is the current residual evaluated on the tuple with all arguments outside $S$ set to zero. That divisor is a weight because gates preserve zero. Its restriction to each proper subset of $S$ is already one. Division therefore leaves all previously treated restrictions equal to one. It suffices to analyze such normalized factors $W$ of arity at least two.

For fixed $a$, the fraction of $z$ satisfying, for \emph{every} context $v$,
\[
               W(a+z,v)=W(a,v)W(z,v)
\]
is positive by $z=0$, is one at $a=0$, and is invariant and multiplicative. Here $v$ denotes all remaining arguments. On a product, the condition for all contexts implies each separate condition by setting the entire context on the other factor to zero, where normalization makes its ratio one. Conversely the separate conditions multiply. A test of equality for just a sampled context would allow two phases to cancel. Lemma~\ref{lem:min34} makes the fraction one. Repeating in each argument gives separate additivity in multiplicative notation. For arity at least three average $W(a,v)$ over $v$. Averaging one character first produces zero or one. Taking a different argument of $v$ zero makes the first character trivial. Hence the average is in $(0,1]$ and is one at $a=0$. More precisely, if there are $j\ge3$ arguments, the average equals
\[
 \Pr_{v_3,\ldots,v_j}
 \{z\mapsto W(a,z,v_3,\ldots,v_j)\text{ is trivial}\}
 \ \ge\ |D_A|^{-1}.
\]
Uniform averaging factors over registers and gates permute the summation variables. Lemma~\ref{lem:min34} thus makes the average identically one. Thus every higher factor is trivial. The polarization of $U$ is a normalized binary weight. Indeed gate additivity gives invariance, and the coordinatewise addition law gives multiplicativity. Writing the polarization as $B$, repeated addition gives $U(na)=U(a)^n B(a,a)^{n(n-1)/2}$ for every positive integer $n$ by induction. Iterating the addition formula $p$ times gives $1=U(a)^p[U(2a)/U(a)^2]^{\binom p2}$, proving the exponent bound. For odd $p$ the binomial coefficient is divisible by $p$. At $p=2$ the identity only gives $U(a)^4=1$ in general, which explains the use of $2p$ for repetition.
\end{proof}

Thus repeating each entry on $N\equiv1\pmod{2p}$ positions preserves all weights. We still have to prove that agreement of weights is sufficient for a single gate to transport an entire independent list.
\begin{lemma}[Transport of independent frames]\label{lem:frame34}
Let $(x_1,\ldots,x_j)$ and $(y_1,\ldots,y_j)$ be two ordered $k$-linearly independent lists of labels. There is a gate taking the first to the second after padding both with zeros if and only if they have matching unary weights at each entry and matching pair bicharacters at every pair. The lists can initially be on different registers.
\end{lemma}
\begin{proof}
Place both lists on a common word using separate positions if necessary. For a length-$l$ register write the frame as $l$ columns $c_i\in D^j$. Put
\[
 K_i=\{\alpha\in k^j:\textstyle\sum_{t=1}^j\alpha_t(c_i)_t=0\}.
\]
Independence says $\bigcap_iK_i=0$. Individual columns need not be independent. We use a commutative monoid of words, related to monoid-valued
invariants in reversible computation \cite{jer34}. For the
classification of reversible bit operations with ancillary bits,
see also \cite{ags14}. Here the alphabet may be a vector space
over a larger field, and the allowed padding consists of zeros. The argument below proves the padding and cancellation assertions needed here. In this proof $X$ denotes one original position.

Identify words when a gate takes one to the other after padding with zero columns on a common extension. This is an equivalence relation by exchange, composition and inversion. Word concatenation gives a commutative monoid $M$ with the all-zero class as identity. We may regroup a block as one column of composite type. Linear independence is a property of the class and persists under concatenation with anything.

\emph{Production of prescribed columns.}
For any independent word $w$ and any word $c$ we claim $w=c+r$ in $M$ for some remainder $r$. We first produce many disjoint independent subwords on copies of the original letter $X$. For each nonzero vector of coefficients in $k^j$ count the positions where the corresponding combination of the frame is nonzero. For a gate acting on one old position and fresh zero positions, a given combination on this block initially has support size zero or one. Linearity carries the combination to the combination of the outputs, and invertibility keeps each nonzero block nonzero. Hence no count decreases. This argument would not apply to a gate consuming several old positions. For a selected combination we can strictly increase its count by Lemma~\ref{act} on an active position, as in Lemma~\ref{lem:min34}. Thus bring every count above any prescribed integer $M_0$ in finitely many steps.
With $M_0=Nj$, extract $N$ disjoint independent subwords, each of at most $j$ positions of type $X$. At each extraction select successive columns strictly decreasing the common kernel in $k^j$ until it is zero. Fewer than $Nj$ columns have been removed before the last extraction. There are only finitely many independent patterns of these lengths on $X$. For any such pattern, its columns generate the full compatible relation of arity $j$ by Lemma~\ref{lem:field34}, since no nonzero common linear equation holds. Thus finitely many repetitions of the pattern can supply $c$ on selected output slots. More explicitly, each column of $c$ has a finite construction from the generated relation. For each occurrence of an input column in these constructions use a separate copy of the entire pattern, leaving its other columns idle. Intermediate outputs not used again remain on the register. This realizes all selected outputs simultaneously by a single composition of placed gates and permutations. To make the order of choices explicit, let $s$ be the number of possible independent patterns on at most $j$ positions. For the prescribed $c$ let $B\ge1$ bound the repetition counts for all these patterns. Both numbers are independent of the expanded word. Take $N=s(B-1)+1$ before increasing the support counts. Then one pattern occurs at least $B$ times. The generated relation allows taking subwords, but here every discarded output is kept in the remainder. No extra copies of a nonzero input may be supplied as padding. Apply the corresponding gates on the reserved subwords. Leaving all unused columns as the remainder proves the claim.

\emph{Cancellation restricted to independent words.}
Independent classes form a nonempty ideal $I$ of $M$. For $a,b\in I$, apply production with target $b+b$. Thus $a=b+b+r=b+t$ where $t=b+r\in I$. Both copies are outputs. Hence $b+I=I$. Choose $e\in I$ with $b+e=b$. Writing any other element as $b+t$ shows that $e$ is an identity on $I$. Surjectivity supplies inverses there. The map $m\mapsto m+e$ is a homomorphism onto this abelian group and fixes $I$.

Single columns generate $M$, so $I$ is a finitely generated
abelian group. Its circle characters separate points by cyclic
decomposition. Each character $\chi$ pulls back to the weight
$w\mapsto\chi([w]+e)$, equal to one on zero words since $e$ is
the group identity. By Lemma~\ref{lem:weights34} all these characters
agree on the two frames. Reversing a pair just exchanges arguments
of a bicharacter, and diagonal evaluation gives a unary weight.
As the retraction fixes $I$, the two padded classes coincide already
in $M$. This uses cancellation only on independent words.
Necessity follows from invariance.
\end{proof}

\begin{proof}[Completion of Lemma~\ref{rep}]
Choose a $k$-basis of $D$. Form a second frame by repeating each basis element on the same $M$ positions, for any $M\equiv1\pmod{2p}$. Both frames are independent. All unary and pair weights agree by their exponent bounds. Lemma~\ref{lem:frame34} gives a single gate after zero padding. Linearity gives the same repetition rule for every label, with no requirement on its row phase. Place further idle positions to enlarge the second block.
\end{proof}
\clearpage
\section{Proof dependencies and assumptions}\label{app:guide}
\noindent The diagram expands the arbitrary-dimensional branch of
Figure~\ref{fig:main}. Read downwards. The locality assumption remains in force
until the proof of Proposition~\ref{interact} returns to the original system.
The denial of a product direction is used inside
Theorem~\ref{prod} and discharged before Appendix~F. Within that denial, Lemma~19 uses an additional contradiction hypothesis discharged in Theorem~18.

\begin{figure}[h!]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node[keybox,text width=13.6cm] (p) at (0,0)
 {Section 2.2\quad Projected orbit, covariance and product metric (10)};
\node[box,text width=4.0cm] (a) at (-4.76,-1.7)
 {\textbf{11}\quad Activation\\Original positions};
\node[extra,text width=8.55cm] (b) at (2.27,-1.7)
 {Group positions in pairs and assume no product row\\Exclude additive rows};
\node[box,text width=3.75cm] (c) at (-.2,-3.42)
 {\textbf{13}\quad Large orbit\\$\exp(cn\log n)$};
\node[box,text width=4.6cm] (d) at (4.44,-3.42)
 {\textbf{14}\quad Positive projection\\Contractions and real form};
\node[box,text width=4.6cm] (e) at (4.44,-5.12)
 {\textbf{15} Real finiteness\\$\downarrow$ \textbf{16} Large constituents};
\node[box,text width=3.75cm] (f) at (-.2,-5.12)
 {\textbf{17}\quad No preserved\\commutative algebra};
\node[box,text width=4.6cm] (g) at (4.44,-6.95)
 {\textbf{19} Conditional matchings\\$\downarrow$ \textbf{18} Proper algebra};
\node[box,text width=3.75cm] (h) at (-.2,-6.95)
 {\textbf{20}\quad Auxiliary\\matrix action};
\node[box,text width=8.55cm] (j) at (2.27,-8.65)
 {\textbf{21} Isolation at $I$ $\to$ \textbf{22} Isolation at $P$\\
 $\downarrow$ \textbf{23} One fixed vector with orbit size at most $Mr^n$};
\node[keybox,text width=8.55cm] (k) at (2.27,-10.4)
 {\textbf{12}\quad Bounds 13 and 23 contradict each other\\A product direction exists on the original positions};
\node[route,text width=13.6cm] (l) at (0,-12.04)
 {From 11 and 12\quad Minimal alphabet $\ \longrightarrow\ $ \textbf{24} Positive weights
 $\ \longrightarrow\ $ \textbf{25} Addition};
\node[route,text width=5.9cm] (m) at (-3.55,-13.56)
 {\textbf{26}\quad Field and compatible relations};
\node[route,text width=5.9cm] (o) at (3.55,-13.56)
 {\textbf{27}\quad Unary and binary weights};
\node[keybox,text width=13.6cm] (q) at (0,-15.16)
 {\textbf{28} Transport of frames $\ \longrightarrow\ $ \textbf{4} Simultaneous repetition
 $\ \longrightarrow\ $ Section 2.2, lift to \textbf{3}};
\foreach \x in {a,b} \draw[flow] (p.south -| \x.north)--(\x.north);
\foreach \x in {c,d} \draw[flow] (b.south -| \x.north)--(\x.north);
\foreach \x/\y in {c/f,d/e,e/g,f/h,j/k} \draw[flow] (\x.south)--(\y.north);
\draw[flow] ([xshift=6mm]d.south west)--++(0,-.26)-|([xshift=-6mm]f.north east);
\draw[flow] (g.west)--(h.east);
\draw[flow] (h.south)--(j.north -| h.south);
\draw[flow] (c.west)--(-2.95,-3.42)|-(k.west);
\foreach \x in {a,k} \draw[flow] (\x.south)--(l.north -| \x.south);
\foreach \x in {m,o}{
 \draw[flow] (l.south -| \x.north)--(\x.north);
 \draw[flow] (\x.south)--(q.north -| \x.south);}
\end{tikzpicture}
\caption{Proof of the finite-action step. Numbers refer to numbered
results. Arrows show the main inputs, with inherited hypotheses
listed on the next page. Lemma 17 uses transport on cells, proved there. Lemma 28 uses a
different alphabet on the original positions.}\label{fig:finite}
\end{figure}
\clearpage
\subsection*{Inputs to the numbered results}
\begingroup\small
Throughout we use Section~1.1. The table lists sufficient inputs
and links to statements. $P$ means coverage of pure products by
one orbit, $I$ infinitude, $C$ the covariance test and $D$ real
dimension four with a nonproduct in the orbit.
Write $A_*=\LT+P+I+C$, $B_*=\LT+P+I+D$ and $G$ for generation.
$\mathsf{Reg}_{A,B}$ denotes the respective register conclusions
from 3, 6--8, Section~\ref{sec:multi} and Section~4 through
page~\pageref{stage:power}. For changes of coordinates see also the inverse-channel argument on p.~\pageref{stage:inverse}. $T,E$ are transmission and extremality
of the identity ray on all types, $X$ the additional probe hypotheses
of Section~\ref{probe6}.

\smallskip
Under $A_*$, locality and $\dim F>1$, $F_*$ denotes the projected
data in Section~\ref{sec:finite}. Only the original one-position
base is known to be a polytope. $N$ adds the temporary denial of
a grouped product row and its additive obstruction. $M$ further
denies a proper nonscalar normalized algebra. $L$ denotes the
minimal alphabet from 11 and 12 after both denials are discharged.

\medskip
\renewcommand{\arraystretch}{1.13}
\setlength{\tabcolsep}{4pt}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rclll@{}}
\toprule
No. & p. & Setting & Inputs & Role\\
\midrule
\nav{general}{1} & \pageref{general} & $A_*+G$ & $\mathsf{Reg}_A$, padding & Support faces and CP inverses\\
\nav{reach6}{1A} & \pageref{reach6} & $A_*$ & $\mathsf{Reg}_A$, $T,E$ & Split the idempotent, remove blocks\\
\nav{probe6}{1B} & \pageref{probe6} & $A_*+X$ & $\mathsf{Reg}_A$, 6--8, 1A & Derive $T,E$ on words first\\
\nav{thm:infinite37}{2} & \pageref{thm:infinite37} & $B_*+G$ & $\mathsf{Reg}_B$, 9 & Full two-copy reversible closure\\
\midrule
\nav{interact}{3} & \pageref{interact} & $A_*$ or $B_*$ & 10, then 4 or 5 & Fixed space or rotation argument\\
\nav{rep}{4} & \pageref{rep} & $F_*$ & 11, 12, 24--28 & One gate for a basis\\
\nav{lem:binary37}{5} & \pageref{lem:binary37} & $\LT,P$ & 10, locality & Interval conditioning\\
\nav{lem:red17}{6} & \pageref{lem:red17} & $A_*$ or $B_*$ & Slice rule & Central rates, independent of 3\\
\nav{lem:match17}{7} & \pageref{lem:match17} & As in 6 & 6, slice rule & Classify possible links\\
\nav{lem:factor17}{8} & \pageref{lem:factor17} & As in 6 & 6, matrix ideal & Real form with multiplicity\\
\nav{lem:quadric37}{9} & \pageref{lem:quadric37} & $B_*$ & $\mathsf{Reg}_B$ & Exclude the symplectic case\\
\nav{lem:metric36}{10} & \pageref{lem:metric36} & $\LT$ & Product tests & Common metric without an orbit\\
\midrule
\nav{act}{11} & \pageref{act} & $F_*$ & Projected orbit & Activate on two original positions\\
\nav{prod}{12} & \pageref{prod} & $F_*$ & 13, 23 & Compare the same padded row\\
\nav{grow}{13} & \pageref{grow} & $N$ & Additive exclusion & Superexponential growth\\
\midrule
\nav{thm:tilt22}{14} & \pageref{thm:tilt22} & $N$ & Additive exclusion & Entropy and trace positivity\\
\nav{thm:additive22}{15} & \pageref{thm:additive22} & $N$ & 14 and its slices & Rigidity on the real space\\
\nav{thm:detpadding22}{16} & \pageref{thm:detpadding22} & $N$ & 15 & Large constituents\\
\nav{lem:elementaryperm25}{17} & \pageref{lem:elementaryperm25} & $N$ & 13, 14 & Suffix averages and prefix ranks\\
\nav{thm:moment25}{18} & \pageref{thm:moment25} & $N$ & 14--16, 19 & Exact counts discharge $M$\\
\nav{lem:matchmoment25}{19} & \pageref{lem:matchmoment25} & $M$ & 16, pair reduction & Pair reductions without 18\\
\nav{thm:factor25}{20} & \pageref{thm:factor25} & $N$ & 17, 18 & Auxiliary matrix factor\\
\nav{lem:trace-isolation}{21} & \pageref{lem:trace-isolation} & $N$ & 14, 17, 20 & Isolate a partial trace\\
\nav{lem:response-isolation}{22} & \pageref{lem:response-isolation} & $N$ & 14, 20, 21 & Separate response compression\\
\nav{thm:response-orbit}{23} & \pageref{thm:response-orbit} & $N$ & 14, 22 & Corner and exponential bound\\
\midrule
\nav{lem:min34}{24} & \pageref{lem:min34} & $L$ & 11, minimality & Activate a minimal label\\
\nav{lem:add34}{25} & \pageref{lem:add34} & $L$ & 24, peak identity & Addition and prime exponent\\
\nav{lem:field34}{26} & \pageref{lem:field34} & $L$ & 24, 25 & Field of compatible relations\\
\nav{lem:weights34}{27} & \pageref{lem:weights34} & $L$ & 24, 25 & Eliminate higher weights\\
\nav{lem:frame34}{28} & \pageref{lem:frame34} & $L$ & 11, 26, 27 & Transport independent frames\\
\bottomrule
\end{tabular*}
\endgroup

\smallskip
\noindent Theorem~2 uses unitary transitivity for (1) to (2).
In 1A, $T,E$ enter the sufficient direction only. No reconstruction
uses the completion condition in Section~\ref{sec:limits}.
\clearpage

\section*{Statements and Declarations}
\paragraph{Funding.}
This work was supported by the National Natural Science Foundation
of China (Grant No.~12571003).

\paragraph{Competing interests.}
The author has no relevant financial or non-financial interests to disclose.

\paragraph{Data availability.}
The results are theoretical and require no external datasets.

\paragraph{Use of AI tools.}
ChatGPT (OpenAI) assisted with proof development, checks of
intermediate arguments, literature searches, drafting and
\LaTeX{} preparation. These checks do not constitute independent
peer review or formal verification.

\end{document}